\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du, HY Wang, and Zihao Shen},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\Tball}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\lambdaL}{\lambda_{\mathrm{L}}}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\kl}{Kl}

\title[Uniform Shifted-Prime M\"obius Cancellation over Fixed Odd Finite Fields]{Uniform Shifted-Prime M\"obius Cancellation and Bilinear Factor Operators over Fixed Odd Finite Fields}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}

\author[HY Wang]{HY Wang}
\address{Northeast Agricultural University (NEAU)}
\email{mianyuanchaofanhenhaochi@neau.edu.cn}

\author[Zihao Shen]{Zihao Shen}
\address{University of Oxford \textup{(ORCID: \texttt{0009-0004-8224-569X})}}
\email{zihao.shen@bnc.ox.ac.uk}


\begin{document}
\hypersetup{pdftitle={Uniform Shifted-Prime Mobius Cancellation and Bilinear Factor Operators over Fixed Odd Finite Fields}}
\ifdefined\XeTeXrevision\fi
\raggedbottom

\begin{abstract}
We prove uniform quantitative cancellation for shifted-prime and Goldbach-reflection M\"obius and Liouville sums over every fixed finite field $\F_q$ of odd characteristic.
Specifically, for $f \in \{\mu, \lambdaL\}$ and every $\varepsilon > 0$,
\[
\sup_{\lambda_0, h} \frac{1}{\pi_q(n)} \left|\sum_{P \in \Pset_n} f(\lambda_0 P + h)\right|
\;\ll_{q,\varepsilon}\; n^{-1/2+\varepsilon},
\]
uniformly over all admissible positive shifts ($\lambda_0 = 1$, $0 \ne h \in \V_n$) and affine reflections ($\lambda_0 \in \F_q^\times \setminus \{1\}$, $h \in (1 - \lambda_0)T^n + \V_n$, including binary Goldbach reflections $h - P$).
The same method cancels the rough four- and five-prime layers separately and yields the operator-norm and off-diagonal Schatten-$4$ bounds $\|K_h\|_{\mathrm{op}} \ll_{q,c,\varepsilon} q^{n/2} n^{-1/2+\varepsilon}$ and $Q_a \ll_{q,c,\varepsilon} q^{2n} n^{-2+\varepsilon}$ for the unweighted bilinear factor matrix $K_h(A, B) = f(\lambda_0 AB + h)$ on macroscopic shells $cn \le a \le (1/2 - c)n$.
The proof adapts determinant-moment amplification to $\F_q[T]$ via hybrid Hayes major arcs, relative-primitive rank-two lattices, spectral Jensen compression, and an elementary odd-characteristic Kloosterman fourth moment, relying solely on the Weil--Rhin Riemann hypothesis for mixed Hayes $L$-functions.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and main results}
\label{sec:intro}

Let $\F_q$ be a fixed finite field of odd characteristic $p \ge 3$, and let $R := \F_q[T]$.
For each integer $j \ge 0$, write $\V_j := \{x \in R : \deg x < j\}$ (with $\V_0 := \{0\}$ and $\deg 0 := -\infty$), $\M_j := T^j + \V_j$ for the set of monic polynomials of degree $j$, and $\Pset_j \subset \M_j$ for the set of monic irreducibles of degree $j$, with $\pi_q(j) := \#\Pset_j$.
Set $\M := \bigcup_{j \ge 0} \M_j$ and $\Pset := \bigcup_{j \ge 1} \Pset_j$.
All divisors and prime factors are taken monic unless stated otherwise, with norm $|F| := q^{\deg F}$ for $F \ne 0$ (and $|0| := 0$).
Let $\mu$ denote the polynomial M\"obius function, $\lambdaL(F) := (-1)^{\Omega(F)}$ the polynomial Liouville function (counting prime factors with multiplicity), and $p^-(F) := \min\{\deg P : P \in \Pset,\ P \mid F\}$ (with $p^-(1) := +\infty$).

For a degree parameter $n \ge 2$, we consider shifted-prime and binary Goldbach-reflection targets of the form
\begin{equation}
\label{eq:intro-G}
G(F) := \lambda_0 F + h = \lambda_0(F - H), \qquad H := -\lambda_0^{-1} h,
\end{equation}
where either $\lambda_0 = 1$ and $0 \ne h \in \V_n$ (positive shifts of arbitrary degree $< n$), or $\lambda_0 \in \F_q^\times \setminus \{1\}$ and $h \in (1 - \lambda_0)T^n + \V_n$ (subsuming binary Goldbach reflections $\lambda_0 = -1$, $h \in 2T^n + \V_n$, for which $h - P \in \M_n$ whenever $P \in \M_n$).
In both cases $F \mapsto G(F)$ permutes $\M_n$ bijectively, and $H \in R$ is nonzero of degree at most $n$.
Notice that $h$ is not assumed fixed, squarefree, or coprime to $T$; it may vary arbitrarily with $n$.
Throughout the paper, implied constants and $o(1)$ terms are uniform over all admissible targets $(\lambda_0, h)$, and we say that a quantity is super-polynomially small relative to a stated scale if it is $O_D(n^{-D})$ times that scale for every fixed $D > 0$.

Over function fields, multiplicative correlations have been established in the large-$q$ regime by geometric monodromy methods: Carmon and Rudnick~\cite{CarmonRudnick2014} proved two-point Chowla correlations as $q \to \infty$ with $n$ fixed, and Sawin and Shusterman~\cite{SawinShusterman2022} proved the Chowla and twin-prime conjectures in $\F_q[T]$ once $q$ exceeds an explicit threshold depending on $p$.
Over fixed characteristic-three fields $\F_{3^k}[T]$ ($k \ge 1$), two independent unconditional proofs of the two-point Chowla conjecture for $\mu$ and $\lambdaL$ were recently given in~\cite{LuoDuWang2026}.
Along \emph{shifted primes} $P \in \Pset_n$ (and in particular along Goldbach reflections $h - P$), however, parity cancellation over fixed odd $\F_q[T]$ remained open even qualitatively.
Over the integers, Hughes~\cite{Hughes2026} recently introduced a determinant-moment amplification method for fixed-shift multiplicative correlations at shifted primes.
Adapting this approach to $\F_q[T]$ with arbitrary moving shifts and reflections of degree up to $n$ yields our two main theorems.

\begin{theorem}[Uniform shifted-prime and Goldbach-reflection cancellation]
\label{thm:main-odd}
Let $\F_q$ be a fixed finite field of odd characteristic, and let $f \in \{\mu, \lambdaL\}$.
For every $\varepsilon > 0$, uniformly over all admissible targets $(\lambda_0, h)$ as in~\eqref{eq:intro-G},
\begin{equation}
\label{eq:intro-main-odd}
\sup_{\lambda_0, h} \frac{1}{\pi_q(n)} \left|\sum_{P \in \Pset_n} f(\lambda_0 P + h)\right|
\;\ll_{q,\varepsilon}\; n^{-1/2 + \varepsilon}.
\end{equation}
Furthermore, for each fixed $\kappa > 0$ and $j \in \{4, 5\}$, let $T_j(\kappa)$ denote the sum of $f(G(F))$ over squarefree $F \in \M_n$ with $\Omega(F) = j$ and $p^-(F) > \kappa n$ (the outermost rough parity strata arising in binary Goldbach sieves).
Then both rough layers cancel separately:
\begin{equation}
\label{eq:intro-t45}
\sup_{\lambda_0, h} \bigl(|T_4(\kappa)| + |T_5(\kappa)|\bigr)
\;\ll_{q,\kappa,\varepsilon}\; \pi_q(n)\, n^{-1/2 + \varepsilon}.
\end{equation}
\end{theorem}

The same determinant-moment method, augmented with a finite-rank congruence projection on the longer variable and a non-primitive short-divisor decomposition, controls the unweighted bilinear factor matrix
\[
K_h(A, B) := f(\lambda_0 AB + h) \qquad (A \in \M_a,\; B \in \M_{n-a}).
\]
Write $Q_a := \operatorname{tr}\bigl((K_h K_h^*)^2\bigr) - \sum_{A \in \M_a} \bigl(\sum_{B \in \M_{n-a}} |K_h(A,B)|^2\bigr)^2$ for its off-diagonal fourth moment.

\begin{theorem}[Unweighted bilinear factor operator]
\label{thm:kh-op}
Let $\F_q$ be a fixed finite field of odd characteristic, let $f \in \{\mu, \lambdaL\}$, and fix $0 < c < 1/4$ and $\varepsilon > 0$.
Uniformly over all integers $a$ with $cn \le a \le (1/2 - c)n$ and all admissible targets $(\lambda_0, h)$,
\begin{equation}
\label{eq:intro-kh}
\|K_h\|_{\mathrm{op}} \;\ll_{q,c,\varepsilon}\; q^{n/2}\, n^{-1/2 + \varepsilon},
\qquad
Q_a \;\ll_{q,c,\varepsilon}\; q^{2n}\, n^{-2 + \varepsilon}.
\end{equation}
Moreover, for every fixed $A \ge 1$ there is a threshold $K = O_{q,c,\varepsilon,A}(\log n / \log\log n)$ and a decomposition $K_h = K_{\mathrm{hit}} + K_{\mathrm{low}}$ according to whether $G(AB)$ hits at least $K$ small-prime degree segments such that $\|K_{\mathrm{hit}}\|_{\mathrm{op}} \ll_{q,c,\varepsilon,A} q^{n/2} n^{-A}$, while the unhit component satisfies $\|K_{\mathrm{low}}\|_{\mathrm{op}} \ll_{q,c,\varepsilon} q^{n/2} n^{-1/2+\varepsilon}$ and $\|K_{\mathrm{low}}\|_{S_4}^4 \ll_{q,c,\varepsilon} q^{2n} n^{-2+\varepsilon}$.
\end{theorem}

\begin{remark}
\label{rem:intro-odd-char}
Both theorems rely solely on the classical Weil--Rhin Riemann hypothesis for mixed Hayes $L$-functions~\cite{Weil1948,Hayes1965,Rhin1972,Gorodetsky2020}; no higher-dimensional cohomology, two-dimensional torus estimates, or characteristic-specific derivative fibres are used.
Odd characteristic enters in two places: Goldbach reflections $h \in 2T^n + \V_n$ require $2 \ne 0$, and our elementary fourth-moment proof of the composite-modulus Kloosterman bound in Section~\ref{p1:sec:lattice-root} uses the invertibility of $\det = 2$ in $\F_q$.
Replacing that single elementary step with prime-power Kloosterman bounds in characteristic two would extend~\eqref{eq:intro-main-odd} and~\eqref{eq:intro-kh} for positive shifts $\lambda_0 = 1$ to $\F_{2^k}[T]$ as well.
\end{remark}

\subsection{Proof overview and organization}
\label{subsec:intro-overview}

We apply a rough-semigroup Vaughan decomposition to the source and extract $K$ small-prime factors $a \in \mathcal{A}_{I, y}$ directly from the target $G(mk)$.
Applying Cauchy--Schwarz in the common cofactor $L = G(mk)/a \in \M_{n-y}$ produces pairs of factorizations $G(mk)/a = G(rs)/b$ with $(a, b) = 1$, which are algebraically equivalent to the determinant equation
\begin{equation}
\label{eq:intro-det}
\det\begin{pmatrix} bm & ar \\ s & k \end{pmatrix} = H(b - a).
\end{equation}
To treat arbitrary moving shifts and reflections of degree up to $n$ without losing factors of $|H|$, we introduce four polynomial-ring mechanisms:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Hybrid Hayes major arcs} (Section~\ref{p1:sec:vaughan-major}): projecting~\eqref{eq:intro-det} onto a major arc $\mathfrak{M}$ of denominators of degree $\le L = \lceil A_0 \log_q n \rceil$ is detected by the mixed Hayes group $\Gamma = \mathcal{H}(H f_1, n - \deg H + L)$, whose quotient $\Gamma_0 = \mathcal{H}(H, n - \deg H)$ is injective on units of $\M_n$.
Thus a single Fourier orthogonality on $\Gamma$ absorbs arbitrary $H$ uniformly.
\item \emph{Relative-primitive lattices and spectral compression} (Section~\ref{p1:sec:lattice-root}): the minor-arc difference is encoded by a real symmetric matrix $\mathbf{K}$ on primitive vectors in rank-two lattices $\Lambda_P = \{Q : H \mid \det(P, Q)\}$ of determinant $H$, partitioned into disjoint ultrametric slope balls.
Spectral Jensen compression $\operatorname{tr}(\mathbf{A}^{2R_0}) \le \operatorname{tr}(P_0 \widetilde{\mathbf{A}}^{2R_0} P_0)$ relaxes primitivity to relative primitivity only after passing to the root diagonal, avoiding invalid termwise relaxations along signed paths.
\item \emph{Variable-determinant root equidistribution} (Section~\ref{p1:sec:lattice-root}): an elementary fourth-moment bound for composite-modulus Kloosterman sums over odd-characteristic $\F_q[T]$ proves uniform equidistribution of primitive roots $(u, v)$ in $\Lambda_P$ for arbitrary nonzero $H$ (even with high prime-power factors), reducing the trace to a local random-line high moment.
\item \emph{Local high-moment estimation and widened segments} (Sections~\ref{p1:sec:local-moments}--\ref{p1:sec:kh}): tensor lifting, polynomial lattice reduction, a Hankel rank lemma, and Schur bounds control the local moment for arbitrary fixed $K$.
Widening the extraction segments up to $n^{1/2-\delta}$ achieves the near-square-root unhit-target saving $n^{-1/2+\varepsilon}$, proving Theorem~\ref{thm:main-odd} and cancelling $T_4(\kappa), T_5(\kappa)$ directly.
Combining this method with a finite-rank congruence projection on the longer factor, short-divisor non-primitive bounds, and growing $K = O(\log n / \log\log n)$ proves Theorem~\ref{thm:kh-op}.
\end{enumerate}

Sections~\ref{p1:sec:prelim}--\ref{p1:sec:local-moments} prove Theorem~\ref{thm:main-odd}, and Section~\ref{p1:sec:kh} proves Theorem~\ref{thm:kh-op}.
Section~\ref{sec:discussion} records open problems, and Section~\ref{sec:verification} documents our exact zero-float Python~3.14 finite checks, formalization status, and AI disclosure.

\section{Mixed Hayes characters, M\"obius twists, and Rankin tails}\label{p1:sec:prelim}

\subsection{Mixed Hayes characters and M\"obius twists}\label{p1:subsec:hayes}

For any nonzero $F \in R$, set $F^*(X) = X^{\deg F} F(X^{-1}) \in \F_q[X]$; if $F$ is monic then $F^*(0) = 1$.
For each integer $\ell \ge 0$, let
\begin{equation*}
  U_\ell = (1 + X\F_q[[X]]) / (1 + X^{\ell+1}\F_q[[X]]),
\end{equation*}
which is a finite abelian group of order $q^\ell$.
For a monic modulus $D \in R$ (allowing $D = 1$) and an integer $\ell \ge 0$, define the mixed Hayes group
\begin{equation*}
  \mathcal{H}(D, \ell) = (R/DR)^\times \times U_\ell,
\end{equation*}
of cardinality $\phi(D) q^\ell$, where $\phi(D) = |D| \prod_{P \mid D}(1 - |P|^{-1})$.
Every monic $F \in R$ with $(F, D) = 1$ maps to $(F \bmod D, F^* \bmod X^{\ell+1}) \in \mathcal{H}(D, \ell)$, and every character $\chi \in \widehat{\mathcal{H}}(D, \ell)$ is extended to all monic polynomials by setting $\chi(F) = 0$ when $(F, D) \ne 1$.
The associated $L$-function is
\begin{equation*}
  L(z, \chi) = \sum_{F \in \M} \chi(F) z^{\deg F} = \prod_{P \in \Pset} (1 - \chi(P) z^{\deg P})^{-1}.
\end{equation*}
By the theorem of Weil, Hayes, and Rhin~\cite{Weil1948,Hayes1965,Rhin1972} (see also~\cite[Section~3.1]{Gorodetsky2020}), if $\chi$ is non-principal then $L(z, \chi)$ is a polynomial in $z$ of degree at most $\deg D + \ell - 1$ whose inverse roots have modulus at most $q^{1/2}$, whereas for the principal character $\chi_0$ one has $L(z, \chi_0) = (1 - qz)^{-1} \prod_{P \mid D}(1 - z^{\deg P})$.

\begin{lemma}[Weil--Rhin prime sum]\label{p1:lem:hayes-primes}
Let $D \in \M$ and $\ell \ge 0$ satisfy $\deg D + \ell \le C n$ for a fixed constant $C > 0$.
Then for every non-principal character $\chi \in \widehat{\mathcal{H}}(D, \ell)$ and every integer $m \ge 1$,
\begin{equation}\label{p1:eq:weil-rhin}
  \left|\sum_{P \in \Pset_m} \chi(P)\right| \ll_{q, C} (n + 1) q^{m/2}.
\end{equation}
In particular, the number of monic irreducibles $P \in \Pset_n$ lying in a fixed invertible residue class modulo $D$ and having prescribed top $\ell$ coefficients is $\pi_q(n)/(\phi(D) q^\ell) + O_{q, C}((n + 1) q^{n/2})$, and $n \pi_q(n) = q^n + O_q(n q^{n/2})$.
\end{lemma}

\begin{proof}
Write $L(z, \chi) = \prod_{j=1}^d (1 - \alpha_j z)$ with $d \le \deg D + \ell - 1 \le C n$ and $|\alpha_j| \le q^{1/2}$.
Comparing the coefficient of $z^m$ in the logarithmic derivative $z L'(z, \chi)/L(z, \chi)$ gives
\begin{equation*}
  \sum_{r \mid m} r \sum_{P \in \Pset_r} \chi(P)^{m/r} = -\sum_{j=1}^d \alpha_j^m.
\end{equation*}
The right-hand side has modulus at most $d q^{m/2} \le C n q^{m/2}$.
The contribution of proper prime powers ($r \mid m$, $r < m$) is bounded by $\sum_{r \le m/2} r \pi_q(r) \ll_q q^{m/2}$, and dividing by $m$ yields~\eqref{p1:eq:weil-rhin}.
The second assertion follows by character orthogonality on $\mathcal{H}(D, \ell)$ together with the prime polynomial theorem~\cite[Theorem~2.2]{Rosen2002}.
\end{proof}

\begin{lemma}[M\"obius and Liouville twists with forbidden primes]\label{p1:lem:mobius-twist}
Fix $C > 0$ and let $f \in \{\mu, \lambdaL\}$.
Let $D, W \in \M$ and $\ell \ge 0$ satisfy $\deg D + \deg W + \ell \le C n$.
Then for every character $\chi \in \widehat{\mathcal{H}}(D, \ell)$ (including the principal character) and every integer $0 \le m \le n$,
\begin{equation}\label{p1:eq:mobius-twist}
  \left|\sum_{\substack{F \in \M_m \\ (F, W) = 1}} f(F) \chi(F)\right| \ll_{q, C} q^{m/2 + o_{q, C}(n)}.
\end{equation}
Furthermore, if $\chi \in \widehat{\mathcal{H}}(D, \ell)$ is non-principal, then the untwisted coefficient sum obeys the same bound
\begin{equation}\label{p1:eq:L-coeff}
  \left|\sum_{F \in \M_m} \chi(F)\right| \ll_{q, C} q^{m/2 + o_{q, C}(n)}.
\end{equation}
\end{lemma}

\begin{proof}
Put $D' = \lcm(D, W)$ and let $\chi' \in \widehat{\mathcal{H}}(D', \ell)$ be the character induced by $\chi$.
Then $\deg D' + \ell \le C n$, and the generating series of the sum in~\eqref{p1:eq:mobius-twist} is
\begin{equation*}
  G_f(z) = \sum_{m \ge 0} \left(\sum_{\substack{F \in \M_m \\ (F, W) = 1}} f(F)\chi(F)\right) z^m =
  \begin{cases}
    L(z, \chi')^{-1}, & f = \mu,\\
    L(z^2, (\chi')^2) / L(z, \chi'), & f = \lambdaL.
  \end{cases}
\end{equation*}
Fix $0 < \delta < 1/4$ and consider the circle $|z| = q^{-1/2 - \delta}$.
First suppose $\chi'$ is non-principal, with inverse roots $\alpha_1, \dots, \alpha_d$ ($d \le C n$, $|\alpha_j| \le q^{1/2}$).
Then
\begin{equation*}
  \log L(z, \chi') = -\sum_{r \ge 1} \frac{z^r}{r} \sum_{j=1}^d \alpha_j^r.
\end{equation*}
Put $j_0 = \lfloor \log_q(n + 2) \rfloor$.
For $1 \le r \le j_0$, we express $-\sum_{j=1}^d \alpha_j^r = \sum_{a \mid r} a \sum_{P \in \Pset_a} \chi'(P)^{r/a}$ and bound its modulus trivially by $q^r + O_q(q^{r/2}) \ll_q q^r$; hence the terms $1 \le r \le j_0$ contribute
\begin{equation*}
  \ll_q \sum_{r=1}^{j_0} \frac{q^r}{r} q^{-r(1/2 + \delta)} \ll_{q, \delta} q^{j_0(1/2 - \delta)} \ll_{q, \delta} n^{1/2 - \delta}.
\end{equation*}
For $r > j_0$, we use $|\sum_{j=1}^d \alpha_j^r| \le d q^{r/2} \le C n q^{r/2}$, obtaining
\begin{equation*}
  \sum_{r > j_0} \frac{C n}{r} q^{-r\delta} \ll_{q, C, \delta} n q^{-j_0 \delta} \ll_{q, C, \delta} n^{1 - \delta}.
\end{equation*}
Thus $|\log L(z, \chi')| = o_{q, C, \delta}(n)$ uniformly on $|z| = q^{-1/2 - \delta}$.
In particular, both $|L(z, \chi')|$ and $|L(z, \chi')^{-1}|$ are $q^{o_{q, C, \delta}(n)}$ on this circle.

Next suppose $\chi'$ is principal, so $L(z, \chi')^{-1} = (1 - qz) \prod_{P \mid D'} (1 - z^{\deg P})^{-1}$.
On $|z| = q^{-1/2 - \delta}$, we have $|1 - qz| \ll_q 1$ and
\begin{equation*}
  \sum_{P \mid D'} \log \frac{1}{1 - |z|^{\deg P}} \ll_q \sum_{r \ge 1} \#\{P \mid D' : \deg P = r\}\, q^{-r(1/2 + \delta)}.
\end{equation*}
Since $\#\{P \mid D' : \deg P = r\} \le \min(q^r, (\deg D')/r)$, splitting at $r = j_0$ gives
\begin{equation*}
  \sum_{r \le j_0} q^{r(1/2 - \delta)} + \sum_{r > j_0} \frac{C n}{r} q^{-r(1/2 + \delta)} \ll_{q, C, \delta} n^{1/2 - \delta}.
\end{equation*}
Hence $|L(z, \chi')^{-1}| \le q^{o_{q, C, \delta}(n)}$ in the principal case as well.

When $f = \lambdaL$, the numerator $L(z^2, (\chi')^2)$ converges absolutely on $|z| = q^{-1/2 - \delta}$ because
\begin{equation*}
  |L(z^2, (\chi')^2)| \le \sum_{F \in \M} |z|^{2 \deg F} = \sum_{r \ge 0} q^r q^{-r(1 + 2\delta)} = (1 - q^{-2\delta})^{-1} = O_{q, \delta}(1).
\end{equation*}
Therefore $|G_f(z)| \le q^{o_{q, C, \delta}(n)}$ on $|z| = q^{-1/2 - \delta}$ in all cases.
Cauchy's coefficient inequality gives
\begin{equation*}
  \left|\sum_{\substack{F \in \M_m \\ (F, W) = 1}} f(F) \chi(F)\right| \le q^{(1/2 + \delta)m + o_{q, C, \delta}(n)}.
\end{equation*}
Letting $\delta \downarrow 0$ along a sequence slowly enough yields~\eqref{p1:eq:mobius-twist}, and the same contour bound applied directly to $L(z, \chi)$ gives~\eqref{p1:eq:L-coeff}.
\end{proof}

By character orthogonality on $\mathcal{H}(D, \ell)$, summing~\eqref{p1:eq:mobius-twist} over all $\chi \in \widehat{\mathcal{H}}(D, \ell)$ averages rather than multiplies by the group order, so restricting $F \in \M_m$ to a fixed invertible residue class modulo $D$ and fixed top $\ell$ coefficients satisfies the same bound $q^{m/2 + o(n)}$ without paying $\phi(D) q^\ell$.
We record the affine consequence used repeatedly below.

\begin{corollary}\label{p1:cor:affine-ap}
Fix $C > 0$ and let $f \in \{\mu, \lambdaL\}$.
Let $D, t \in \M$ with $\deg D + \deg t \le C n$ and $(t, h) = 1$, let $r_0 \in R$, and let $\ell \ge 0$ with $\ell \le C n$ and $\omega \in U_\ell$.
Then
\begin{equation}\label{p1:eq:affine-ap}
  \left|\sum_{\substack{F \in \M_n \\ F \equiv r_0 \bmod D,\ t \mid G(F) \\ F^* \equiv \omega \bmod X^{\ell+1}}} f(G(F))\right| \ll_{q, C} q^{(n - \deg t)/2 + o_{q, C}(n)}.
\end{equation}
\end{corollary}

\begin{proof}
Since $G(F) = \lambda_0 F + h$ is an affine permutation of $\M_n$, the congruence $F \equiv r_0 \bmod D$ is equivalent to $G(F) \equiv \lambda_0 r_0 + h \bmod D$, and the map $F \mapsto G(F)$ induces an invertible affine bijection on the top $\ell$ coefficients (as $(G(F))^* = F^* + X^{n - \deg h} h^*$ when $\lambda_0 = 1$, and $(G(F))^* = \lambda_0 F^* + h^*$ when $\lambda_0 \ne 1$).
If the system $G \equiv \lambda_0 r_0 + h \bmod D$ and $t \mid G$ has no solution, the sum is zero.
Otherwise, set $D_1 = \lcm(D, t)$, so the two congruences combine into a single congruence $G \equiv s_0 \bmod D_1$ with $t \mid s_0$.
Put $g_1 = (D_1, s_0)$, so $t \mid g_1$; if $\deg g_1 > n$ the sum is empty, and otherwise write $G = g_1 F_1$ with $F_1 \in \M_{n - \deg g_1}$.
Then $G \equiv s_0 \bmod D_1$ becomes $F_1 \equiv (s_0/g_1) \bmod (D_1/g_1)$, an invertible residue class modulo $D_1/g_1$, while dividing $G^*$ by $g_1^*$ preserves exact determination of the top $\ell$ coefficients of $F_1$.
For $f = \mu$ we have $\mu(g_1 F_1) = \mu(g_1) \mu(F_1) \mathbf{1}_{(g_1, F_1) = 1}$, and for $f = \lambdaL$ we have $\lambdaL(g_1 F_1) = \lambdaL(g_1) \lambdaL(F_1)$.
Applying Lemma~\ref{p1:lem:mobius-twist} with modulus $D_1/g_1$, forbidden factor $W = g_1$ (for $f = \mu$) or $W = 1$ (for $f = \lambdaL$), and character orthogonality on $\mathcal{H}(D_1/g_1, \ell)$ bounds the sum by $q^{(n - \deg g_1)/2 + o_{q, C}(n)} \le q^{(n - \deg t)/2 + o_{q, C}(n)}$.
\end{proof}

\subsection{Divisor moments and Rankin exponential tails}\label{p1:subsec:rankin}

Let $\tau_j(F)$ denote the number of ordered factorizations of a monic $F \in R$ into $j$ monic factors, with $\tau = \tau_2$.
For every fixed integer $b \ge 1$, the elementary inequality $\tau(F)^b \le \tau_{2^b}(F)$ holds (verified on prime powers by assigning each $b$-tuple of initial segments of $\{1, \dots, a\}$ to a $2^b$-composition of $a$), so
\begin{equation}\label{p1:eq:div-moment}
  \E_{F \in \M_m} \tau(F)^b \le \E_{F \in \M_m} \tau_{2^b}(F) = \binom{m + 2^b - 1}{2^b - 1} \ll_b (m + 1)^{2^b - 1}.
\end{equation}
Moreover, $\tau_j(F) \le q^{o_j(n)}$ uniformly for $\deg F \ll n$, obtained by separating irreducible factors of degree at most $\frac{1}{2} \log_q(n + 2)$ from the remaining $O(n / \log(n + 2))$ irreducible factors counted with multiplicity.

For any parameter $z \ge 1$ and any finite set $\mathcal{E}$ of monic irreducibles, define
\begin{equation*}
  S_{z, \mathcal{E}}(F) = \sum_{\substack{P \in \Pset \\ \deg P \le z \text{ or } P \in \mathcal{E}}} v_P(F) \deg P,
\end{equation*}
where $v_P(F)$ is the $P$-adic valuation of $F$.
We write $S_z(F) = S_{z, \varnothing}(F)$.

\begin{lemma}[Rankin exponential tail]\label{p1:lem:rankin}
Let $z \ge 1$ and let $\mathcal{E} \subset \Pset$ be a set of monic irreducibles with $\#\{P \in \mathcal{E} : \deg P > z\} \le C n$ for a fixed constant $C > 0$.
Assume that $z \ge 10 \log_q(n + 2)$ whenever $\mathcal{E}$ contains primes of degree exceeding $z$.
Then for every $m \ge 1$,
\begin{equation}\label{p1:eq:rankin-avg}
  \E_{F \in \M_m} \exp\bigl(S_{z, \mathcal{E}}(F) / z\bigr)
  \le \prod_{\substack{\deg P \le z \text{ or } P \in \mathcal{E}}} \frac{1 - |P|^{-1}}{1 - e^{\deg P / z} |P|^{-1}}
  \ll_{q, C} 1.
\end{equation}
Similarly, summing over all monic polynomials $D$ whose prime factors satisfy $\deg P \le z$ or $P \in \mathcal{E}$ (called $(z, \mathcal{E})$-smooth), one has
\begin{equation}\label{p1:eq:rankin-div}
  \sum_{D \text{ $(z, \mathcal{E})$-smooth}} \frac{\exp(\deg D / z)}{|D|}
  \le \prod_{\substack{\deg P \le z \text{ or } P \in \mathcal{E}}} \left(1 - \frac{e^{\deg P / z}}{|P|}\right)^{-1}
  \ll_{q, C} z.
\end{equation}
\end{lemma}

\begin{proof}
The multiplicative function $g(F) = \exp(S_{z, \mathcal{E}}(F) / z)$ can be written as the Dirichlet convolution $g = 1 * g_1$, where $g_1$ is supported on $(z, \mathcal{E})$-smooth polynomials and $g_1(P^a) = e^{a \deg P / z} - e^{(a - 1)\deg P / z} \ge 0$ for every prime $P$ with $\deg P \le z$ or $P \in \mathcal{E}$.
Notice that $e^{1/z} / q \le e / 3 < 1$ for every $z \ge 1$ since $q \ge 3$, so $e^{\deg P / z} |P|^{-1} \le (e^{1/z}/q)^{\deg P} < 1$ for every $P \in \Pset$.
Because the probability that $D \mid F$ for $F \in \M_m$ is $|D|^{-1}$ when $\deg D \le m$ and $0$ otherwise, we obtain
\begin{equation*}
  \E_{F \in \M_m} g(F) \le \sum_{D \text{ $(z, \mathcal{E})$-smooth}} \frac{g_1(D)}{|D|}
  = \prod_{\deg P \le z \text{ or } P \in \mathcal{E}} \left(1 + \sum_{a \ge 1} \frac{e^{a \deg P / z} - e^{(a-1)\deg P / z}}{|P|^a}\right),
\end{equation*}
which simplifies to the Euler product in~\eqref{p1:eq:rankin-avg}.
For $\deg P \le z$, the logarithm of the product is
\begin{equation*}
  \sum_{j = 1}^{\lfloor z \rfloor} \pi_q(j) \log\left(1 + \frac{(e^{j/z} - 1) q^{-j}}{1 - e^{j/z} q^{-j}}\right)
  \ll_q \sum_{j=1}^{\lfloor z \rfloor} \frac{e^{j/z} - 1}{j} \ll 1.
\end{equation*}
For $P \in \mathcal{E}$ with $\deg P > z$, we have $e^{\deg P / z} |P|^{-1} \le e q^{-z} \le e (n + 2)^{-10}$, so the at most $C n$ such primes contribute $O(C n (n+2)^{-10}) = o(1)$ to the logarithm.
This proves~\eqref{p1:eq:rankin-avg}.
For~\eqref{p1:eq:rankin-div}, omit the numerator factors $1 - |P|^{-1}$; by Mertens' estimate in $\F_q[T]$~\cite[Proposition~2.5]{Rosen2002}, $\prod_{\deg P \le z} (1 - |P|^{-1})^{-1} \ll_q z$, and the extra factors from $\mathcal{E}$ again contribute $1 + o(1)$.
\end{proof}

When bounding linear-degree smooth truncation tails in the sequel, we combine Lemma~\ref{p1:lem:rankin} with Cauchy--Schwarz and~\eqref{p1:eq:div-moment}, allowing divisor weights on both $F$ and $G(F)$ simultaneously because $G$ is a bijection on $\M_n$.

\section{Factor extraction, rough-semigroup Vaughan decomposition, and hybrid major arcs}\label{p1:sec:vaughan-major}

\subsection{Widened prime segments and unbiased factor extraction}\label{p1:subsec:segments}

Fix parameters $0 < \delta < 1/8$ and an integer $C_2 \ge 3$.
Set
\begin{equation}\label{p1:eq:seg-params}
  U = \lfloor n/8 \rfloor, \qquad Z = \lfloor n^{3/5} \rfloor, \qquad
  w_i = (8 C_2)^i \lceil n^\delta \rceil \quad (i = 0, 1, \dots,\ C_2 w_i \le n^{1/2 - \delta}).
\end{equation}
Let $m_0$ denote the number of indices $i$ satisfying $C_2 w_i \le n^{1/2 - \delta}$, and define the $i$-th prime segment
\begin{equation*}
  \mathcal{B}_i = \{P \in \Pset : w_i \le \deg P \le C_2 w_i,\ P \nmid h\}.
\end{equation*}
Because $w_{i+1} = 8 C_2 w_i > C_2 w_i$, the segments $\mathcal{B}_i$ are pairwise disjoint.
Write
\begin{equation*}
  v_i = \sum_{P \in \mathcal{B}_i} \frac{1}{|P|}, \qquad
  \nu_i(L) = \#\{P \in \mathcal{B}_i : P \mid L\}, \qquad
  r(L) = \#\{i : \nu_i(L) > 0\}.
\end{equation*}
By the prime polynomial theorem and the fact that $h$ has at most $n/w_0$ prime factors of degree at least $w_0 = \lceil n^\delta \rceil$, we have uniformly over $0 \le i < m_0$ that
\begin{equation}\label{p1:eq:seg-mass}
  v_i = \log C_2 + o(1), \qquad
  m_0 = \left(\frac{1/2 - 2\delta}{\log(8 C_2)} + o(1)\right) \log n, \qquad
  \sum_{i=0}^{m_0 - 1} v_i = (\sigma + o(1)) \log n,
\end{equation}
where
\begin{equation}\label{p1:eq:sigma-def}
  \sigma = \left(\frac{1}{2} - 2\delta\right) \frac{\log C_2}{\log(8 C_2)}.
\end{equation}
Replacing $|P|^{-1}$ by $(|P| - 1)^{-1}$ changes each $v_i$ by $O(q^{-w_0})$.
Since $C_2 \ge 3$, we have $v_i > 1$ for all sufficiently large $n$, and by choosing $\delta$ small and $C_2$ large we can bring $\sigma$ arbitrarily close to $1/2$ from below.

Let $K \ge 1$ be a parameter, which is fixed in Sections~\ref{p1:sec:vaughan-major}--\ref{p1:sec:local-moments} and allowed to grow as $O(\log n / \log\log n)$ in Section~\ref{p1:sec:kh}.
For each $K$-element subset $I \subset \{0, 1, \dots, m_0 - 1\}$, let $\mathcal{A}_I$ be the set of products $a = \prod_{i \in I} P_i$ with $P_i \in \mathcal{B}_i$, and put $\mathcal{A}_{I, y} = \mathcal{A}_I \cap \M_y$.
Since the segments are disjoint, every $a \in \mathcal{A}_I$ uniquely determines its prime factors $P_i \in \mathcal{B}_i$.
Define the normalized cofactor weight
\begin{equation*}
  \gamma_I(L) = \frac{f(L)}{\binom{K + \#\{i \notin I : \nu_i(L) > 0\}}{K} \prod_{i \in I} (1 + \nu_i(L))}.
\end{equation*}
Notice that $|\gamma_I(L)| \le 1$ for all $L \in \M$.

\begin{lemma}[Unbiased factor extraction]\label{p1:lem:extract-id}
Suppose $G \in \M_n$ is not divisible by $P^2$ for any $P \in \bigcup_{i=0}^{m_0 - 1} \mathcal{B}_i$.
Then
\begin{equation}\label{p1:eq:extract-id}
  f(G) \mathbf{1}_{r(G) \ge K}
  = (-1)^K \sum_{|I| = K} \sum_{\substack{a \in \mathcal{A}_I \\ a \mid G}} \gamma_I(G/a).
\end{equation}
\end{lemma}

\begin{proof}
If $r(G) < K$, then no $a \in \mathcal{A}_I$ with $|I| = K$ can divide $G$, so both sides vanish.
Suppose $r(G) \ge K$ and let $I_0 = \{i : \nu_i(G) > 0\}$, so $|I_0| = r(G)$.
An index set $I$ with $|I| = K$ contributes to the right-hand side if and only if $I \subset I_0$.
For each such $I$ and each $a \in \mathcal{A}_I$ with $a \mid G$, because $G$ is squarefree at every segment prime, dividing $G$ by $a$ removes exactly one prime from each segment $i \in I$ and none from segments outside $I$.
Hence $f(G/a) = (-1)^K f(G)$ for both $f = \mu$ and $f = \lambdaL$, $\nu_i(G/a) = \nu_i(G) - 1$ for $i \in I$, and $\nu_i(G/a) = \nu_i(G)$ for $i \notin I$.
In particular, $\#\{i \notin I : \nu_i(G/a) > 0\} = r(G) - K$, and the number of divisors $a \in \mathcal{A}_I$ of $G$ is $\prod_{i \in I} \nu_i(G) = \prod_{i \in I}(1 + \nu_i(G/a))$.
Summing over all $a \in \mathcal{A}_I$ dividing $G$ therefore yields $f(G) / \binom{r(G)}{K}$ for each of the $\binom{r(G)}{K}$ subsets $I \subset I_0$ of size $K$, and summing over $I$ recovers $f(G)$.
\end{proof}

For any $G \in \M_n$, the proportion divisible by $P^2$ for some segment prime $P$ is at most $\sum_{\deg P \ge w_0} |P|^{-2} \ll q^{-w_0}$.
Bounding the right-hand side of~\eqref{p1:eq:extract-id} in absolute value by $\tau(G)$ and multiplying by any fixed power of divisor functions, Cauchy--Schwarz and~\eqref{p1:eq:div-moment} yield an error of size $O(q^n n^{O(1)} q^{-w_0/2})$, which is super-polynomially small.

\begin{lemma}[Missing segments on true primes]\label{p1:lem:missing-primes}
For fixed $K \ge 1$,
\begin{equation}\label{p1:eq:missing-primes}
  \#\{P \in \Pset_n : r(G(P)) < K\} \ll_{q, \delta, C_2, K} \pi_q(n) n^{-\sigma + o(1)}.
\end{equation}
\end{lemma}

\begin{proof}
If $r(G(P)) < K$, then there exists a set of at most $K - 1$ segments containing all segment primes dividing $G(P)$, so $G(P)$ is coprime to the union $\mathcal{B}$ of the remaining segments.
There are at most $\sum_{j < K} \binom{m_0}{j} \ll_K (\log n)^K$ choices of $\mathcal{B}$.
For each fixed $\mathcal{B}$, inclusion-exclusion writes
\begin{equation*}
  \mathbf{1}_{(G(P), \mathcal{B}) = 1} = \sum_{\substack{t \mid G(P) \\ P' \mid t \Rightarrow P' \in \mathcal{B}}} \mu(t).
\end{equation*}
Truncate this sum at $\deg t \le n/32$.
For the tail $\deg t > n/32$, bound the indicator of $P \in \Pset_n$ trivially by $1$ on $\M_n$ and apply Rankin's bound (Lemma~\ref{p1:lem:rankin}) with $z = n^{1/2 - \delta}$ and Cauchy--Schwarz with~\eqref{p1:eq:div-moment}: the contribution of all $F \in \M_n$ having a $\mathcal{B}$-smooth divisor $t \mid G(F)$ of degree exceeding $n/32$ is bounded by
\begin{equation*}
  \sum_{\substack{F \in \M_n \\ S_{n^{1/2-\delta}}(G(F)) > n/32}} \tau(G(F))
  \ll_q q^n n^{O(1)} \exp\bigl(-\tfrac{1}{64} n^{1/2 + \delta}\bigr),
\end{equation*}
which is super-polynomially small on the scale $\pi_q(n)$.
For each squarefree $\mathcal{B}$-smooth $t$ with $\deg t \le n/32$, since $(t, h) = 1$, the condition $t \mid G(P)$ restricts $P \in \Pset_n$ to a single invertible residue class modulo $t$.
By Lemma~\ref{p1:lem:hayes-primes}, the number of such primes is $\pi_q(n)/\phi(t) + O_q(n q^{n/2})$.
Summing the error term over $\deg t \le n/32$ gives $O_q(n q^{n/2 + n/32})$, which is exponentially smaller than $\pi_q(n)$.
For the main term, extending $\sum_{\deg t \le n/32} \mu(t)/\phi(t)$ to all $\mathcal{B}$-smooth $t$ incurs an error bounded by~\eqref{p1:eq:rankin-div} (using $\phi(t)^{-1} \ll |t|^{-1} \exp(\deg t / (2 n^{1/2-\delta}))$ since $\deg P \ge w_0$), which is again $\exp(-\Omega(n^{1/2+\delta}))$.
The extended sum equals
\begin{equation*}
  \prod_{P' \in \mathcal{B}} \left(1 - \frac{1}{|P'| - 1}\right)
  \le \exp\left(-\sum_{P' \in \mathcal{B}} \frac{1}{|P'|}\right)
  = n^{-\sigma + o(1)}
\end{equation*}
by~\eqref{p1:eq:seg-mass}.
Summing over the $O_K((\log n)^K)$ choices of $\mathcal{B}$ establishes~\eqref{p1:eq:missing-primes}.
\end{proof}

\subsection{Vaughan's identity in the rough semigroup}\label{p1:subsec:vaughan}

Define the completely multiplicative rough-semigroup indicator
\begin{equation*}
  R_Z(F) = \mathbf{1}_{p^-(F) > Z,\ (F, h) = 1}.
\end{equation*}
At most one irreducible $P \in \Pset_n$ fails to satisfy $R_Z(P) = 1$ (namely, if $h$ itself is divisible by an irreducible of degree $n$).
Let $\Lambda$ be the polynomial von Mangoldt function ($\Lambda(P^j) = \deg P$ for $P \in \Pset$, $j \ge 1$, and $\Lambda(F) = 0$ otherwise) and set $L(F) = \deg F$.
For any arithmetic function $g$, write $g_R = g \cdot R_Z$, and let subscripts $\le U$ and $> U$ denote truncation to polynomials of degree at most $U$ and strictly greater than $U$, respectively.
Because $R_Z$ is completely multiplicative, we have $\mu_R * R_Z = \delta_1$ and $R_Z * \Lambda_R = L_R$, whence the exact Vaughan identity (compare~\cite[Section~13.4]{IwaniecKowalski2004})
\begin{equation}\label{p1:eq:vaughan}
  \Lambda_R = \mu_{R, \le U} * L_R - \mu_{R, \le U} * R_Z * \Lambda_{R, \le U}
  + \Lambda_{R, \le U} + \mu_{R, > U} * R_Z * \Lambda_{R, > U}.
\end{equation}

\begin{proposition}[Reduction to rough bilinear sums]\label{p1:prop:vaughan-reduction}
Fix $K \ge 1$ and $0 < \delta < 1/8$, $C_2 \ge 3$.
Suppose that for every $U < M \le N$ with $M + N = n$, every $K$-element subset $I \subset \{0, \dots, m_0 - 1\}$, every $y$ with $w_0 \le y \le K n^{1/2 - \delta}$, every $\gamma : \M_{n-y} \to \C$ with $|\gamma| \le 1$, and every pair of sequences $\alpha : \M_M \to \C$, $\beta : \M_N \to \C$ supported on $R_Z = 1$ with $|\alpha|, |\beta| \le n$ such that one of $\alpha, \beta$ equals $\mu R_Z$, the bilinear sum
\begin{equation}\label{p1:eq:T-def}
  \mathcal{T} = \sum_{\substack{m \in \M_M,\ k \in \M_N \\ a \in \mathcal{A}_{I, y},\ a \mid G(mk)}}
  \alpha_m \beta_k\, \gamma(G(mk)/a)
\end{equation}
satisfies $|\mathcal{T}| \ll q^n n^{-10}$.
Then
\begin{equation}\label{p1:eq:prime-from-T}
  \frac{1}{\pi_q(n)} \left|\sum_{P \in \Pset_n} f(G(P))\right|
  \ll_{q, \delta, C_2, K} n^{-\sigma + o(1)}.
\end{equation}
\end{proposition}

\begin{proof}
Since proper prime powers in $\M_n$ contribute $O_q(n q^{n/2})$ to $\sum_{F \in \M_n} \Lambda_R(F) f(G(F))$ and at most one prime of degree $n$ divides $h$, Lemma~\ref{p1:lem:missing-primes} reduces~\eqref{p1:eq:prime-from-T} to showing that
\begin{equation}\label{p1:eq:vaughan-hit}
  \sum_{F \in \M_n} \Lambda_R(F) f(G(F)) \mathbf{1}_{r(G(F)) \ge K} \ll q^n n^{-5}.
\end{equation}
Multiply~\eqref{p1:eq:vaughan} by $f(G(F)) \mathbf{1}_{r(G(F)) \ge K}$ and sum over $F \in \M_n$.
The third term $\Lambda_{R, \le U}$ vanishes on $\M_n$ because $U = \lfloor n/8 \rfloor < n$.

Combine the first two terms into
\begin{equation*}
  \sum_{F \in \M_n} R_Z(F) \left(\sum_{\substack{D \mid F \\ \deg D \le 2U}} c(D)\right) f(G(F)) \mathbf{1}_{r(G(F)) \ge K},
\end{equation*}
where $c(D) = (n - \deg D)\mu_{\le U}(D) - (\mu_{\le U} * \Lambda_{\le U})(D)$ satisfies $|c(D)| \le 2n$.
We do not apply Lemma~\ref{p1:lem:extract-id} to these Type~I terms.
Instead, write
\begin{equation*}
  \mathbf{1}_{r(G) \ge K} = 1 - \sum_{j = 0}^{K - 1} \sum_{|J| = j} \left(\prod_{i \in J} (1 - \mathbf{1}_{\nu_i(G) = 0})\right) \prod_{i \notin J} \mathbf{1}_{\nu_i(G) = 0},
\end{equation*}
which expresses $\mathbf{1}_{r(G) \ge K}$ as a signed sum of at most $1 + \sum_{j < K} \binom{m_0}{j} 2^j \ll_K 2^K (1 + \log n)^K$ indicators $\mathbf{1}_{(G, \mathcal{B}) = 1}$ of forbidden segment unions $\mathcal{B}$.
For each fixed $\mathcal{B}$, expand $\mathbf{1}_{(G(F), \mathcal{B}) = 1} = \sum_{t \mid G(F)} \mu(t)$ (over $\mathcal{B}$-smooth $t$) truncated to $\deg t \le n/32$, and expand $R_Z(F) = \sum_{e \mid F} \mu(e)$ (over primes of degree $\le Z$ or dividing $h$) truncated to $\deg e \le n/32$.
By Lemma~\ref{p1:lem:rankin} (with $z = n^{1/2 - \delta}$ for $t$ and $z = Z = \lfloor n^{3/5} \rfloor$ for $e$), Cauchy--Schwarz, and~\eqref{p1:eq:div-moment}, both truncation tails contribute $O_A(q^n n^{-A})$ for every fixed $A > 0$.
For each remaining triple $(D, e, t)$ with $\deg D \le 2U$ and $\deg e, \deg t \le n/32$, the source condition is $\lcm(D, e) \mid F$ and the target condition is $t \mid G(F)$ with $(t, h) = 1$.
By Corollary~\ref{p1:cor:affine-ap}, each triple contributes at most $q^{n/2 + o(n)}$ (with $|c(D)| \le 2n$).
Summing over all triples $(D, e, t)$ yields
\begin{equation}\label{p1:eq:typeI-bound}
  \ll_{q, K} q^{n/2 + 2U + 2(n/32) + o(n)} \le q^{13n/16 + o(n)},
\end{equation}
which is exponentially smaller than $q^n$.

For the fourth term $\mu_{R, > U} * R_Z * \Lambda_{R, > U}$ in~\eqref{p1:eq:vaughan}, partition $F = mk$ by degrees $M = \deg m$, $N = \deg k$ with $M + N = n$ and $M, N > U$.
One factor carries $\mu R_Z$ and the other carries $k \mapsto R_Z(k) \sum_{\ell \mid k,\ \deg \ell > U} \Lambda(\ell)$, which has modulus at most $n$.
By symmetry between $m$ and $k$ we may enforce $M \le N$, allowing $\mu R_Z$ to sit on either side.
Applying Lemma~\ref{p1:lem:extract-id} (discarding the super-polynomially small square-exception layer) expresses this fourth term as a sum of at most $O_K(n^2 (1 + \log n)^K)$ bilinear sums of the form~\eqref{p1:eq:T-def}.
By hypothesis each such sum is $O(q^n n^{-10})$, so their total is $O_K(q^n n^{-8} (1 + \log n)^K) \ll q^n n^{-5}$, establishing~\eqref{p1:eq:vaughan-hit}.
\end{proof}

\subsection{Bilinear cancellation with one oscillating factor}\label{p1:subsec:bilinear-statement}

We now state the main bilinear cancellation result for sums of the shape~\eqref{p1:eq:T-def}.
Its proof occupies the remainder of Section~\ref{p1:sec:vaughan-major}, Section~\ref{p1:sec:lattice-root}, and Section~\ref{p1:sec:local-moments}.

\begin{proposition}[Bilinear cancellation with one oscillating factor]\label{p1:prop:bilinear}
Fix $0 < c < 1/2$, $0 < \delta < 1/8$, $C_2 \ge 3$, $B_0 \ge 1$, and $D_* > 0$.
Let $c n \le M \le N$ with $M + N = n$, let $\alpha : \M_M \to \C$ and $\beta : \M_N \to \C$ be supported on $R_Z = 1$ with $|\alpha|, |\beta| \le n^{B_0}$, and let $\gamma : \M_{n - y} \to \C$ satisfy $|\gamma| \le 1$.
Suppose that one of the two sequences, say $a_\ell$ on $\M_{l_0}$ ($l_0 \in \{M, N\}$), satisfies the character cancellation condition
\begin{equation}\label{p1:eq:char-cancel}
  q^{-l_0} \left|\sum_{\ell \in \M_{l_0}} a_\ell\, \chi(\ell)\right| \ll_A n^{-A}
\end{equation}
for every fixed $A > 0$ and every character $\chi \in \widehat{\mathcal{H}}(D, j)$ (including the principal character) with $\deg D + j \le 3n$.
Then there exists a fixed integer $K_0 = K_0(\delta, B_0, D_*)$ such that for every fixed $K \ge K_0$, every $K$-element subset $I \subset \{0, \dots, m_0 - 1\}$, and every $y$ with $w_0 \le y \le K n^{1/2 - \delta}$, the bilinear sum $\mathcal{T}$ in~\eqref{p1:eq:T-def} satisfies
\begin{equation}\label{p1:eq:T-bound}
  |\mathcal{T}| \ll_{q, c, \delta, C_2, B_0, D_*, K} q^n n^{-D_*},
\end{equation}
where the implied constant depends on the sequences $\alpha, \beta$ only through the implied constants in~\eqref{p1:eq:char-cancel}.
\end{proposition}

Before beginning the proof of Proposition~\ref{p1:prop:bilinear}, we verify that $\mu R_Z$ satisfies~\eqref{p1:eq:char-cancel}.
Write $\mu R_Z = \mu * \mathbf{1}_{\mathrm{sm}}$, where $\mathbf{1}_{\mathrm{sm}}$ is the indicator of $(Z, \{P : P \mid h\})$-smooth polynomials.
Indeed, on any prime $P$ with $\deg P \le Z$ or $P \mid h$, $(\mu * \mathbf{1}_{\mathrm{sm}})(P^a) = \mu(P^a) + \mu(P^{a-1}) + \dots + 1 = 0$ for all $a \ge 1$, while on primes outside this set it equals $\mu(P^a)$.
Therefore, for any $\chi \in \widehat{\mathcal{H}}(D, j)$ with $\deg D + j \le 3n$,
\begin{equation*}
  \sum_{\ell \in \M_{l_0}} (\mu R_Z)(\ell) \chi(\ell)
  = \sum_{\substack{d \text{ $(Z, h)$-smooth} \\ \deg d \le l_0}} \chi(d) \sum_{r \in \M_{l_0 - \deg d}} \mu(r) \chi(r).
\end{equation*}
For $\deg d \le l_0 / 2$, Lemma~\ref{p1:lem:mobius-twist} bounds the inner sum by $q^{(l_0 - \deg d)/2 + o(n)}$, so summing over $\deg d \le l_0 / 2$ yields $q^{3 l_0 / 4 + o(n)}$.
For $\deg d > l_0 / 2$, bounding the inner sum trivially by $q^{l_0 - \deg d}$ and applying~\eqref{p1:eq:rankin-div} gives $O_q(q^{l_0} Z \exp(-l_0 / (2Z))) = O_q(q^{l_0} \exp(-\Omega_c(n^{2/5})))$.
Dividing by $q^{l_0}$ confirms~\eqref{p1:eq:char-cancel} for $\mu R_Z$.

We now fix $I$ of cardinality $K$ and relabel the selected segments $\mathcal{B}_i$ and their parameters $v_i, w_i$ in increasing order as $i = 1, \dots, K$, so that $w_{i+1} \ge 8 C_2 w_i$ and $w_0 = \lceil n^\delta \rceil$ continues to denote the global lower cutoff.
Put $V_I = \prod_{i=1}^K v_i$, $Y = q^y$, and $X_0 = q^n$.

\begin{lemma}[Cauchy--Schwarz and common-cofactor determinant]\label{p1:lem:cauchy-det}
With the notation of Proposition~\ref{p1:prop:bilinear}, one has
\begin{equation}\label{p1:eq:cauchy-Q}
  |\mathcal{T}|^2 \le (X_0 / Y) V_I^2 Q,
\end{equation}
where
\begin{equation*}
  Q = V_I^{-2} \sum_{a, b \in \mathcal{A}_{I, y}}
  \sum_{\substack{m, r \in \M_M,\ k, s \in \M_N \\ G(mk)/a = G(rs)/b \in \M_{n - y}}}
  \alpha_m \overline{\alpha_r} \beta_k \overline{\beta_s}.
\end{equation*}
Restricting $Q$ to coprime pairs $(a, b) = 1$ incurs an error of at most $O_q(K X_0 Y n^{4B_0 + 3} q^{-w_0})$ (super-polynomially small on the scale $X_0 Y$), and for $(a, b) = 1$ the common-cofactor equation $G(mk)/a = G(rs)/b \in \M_{n-y}$ is equivalent to
\begin{equation}\label{p1:eq:det-eq}
  b m k - a r s = H (b - a).
\end{equation}
\end{lemma}

\begin{proof}
Applying Cauchy--Schwarz in the variable $L = G(mk)/a \in \M_{n-y}$ and using $|\gamma(L)| \le 1$ gives~\eqref{p1:eq:cauchy-Q}.
For fixed $a \in \mathcal{A}_{I, y}$, every $L \in \M_{n-y}$ determines $F = H + \lambda_0^{-1} a L \in \M_n$.
We claim that uniformly in $a$,
\begin{equation}\label{p1:eq:tau2-prog}
  \sum_{L \in \M_{n-y}} \tau(H + \lambda_0^{-1} a L)^2 \ll_q (X_0 / Y) n^3.
\end{equation}
Indeed, $\tau(F)^2 \le \tau_4(F)$; deleting the largest of four monic factors of $F$ leaves a divisor $d \mid F$ of degree at most $3n/4 < n - y$ with multiplicity at most $\tau_3(d)$.
Any solution to $d \mid (H + \lambda_0^{-1} a L)$ with $(d, a) = 1$ restricts $L \in \M_{n-y}$ to a single residue class modulo $d$, giving $q^{n - y - \deg d}$ solutions (and if $P \mid (d, a)$, then $P \mid H$, impossible since $(a, H) = 1$).
Summing over $\deg d \le 3n/4$ yields $\sum_{\deg d \le 3n/4} \tau_3(d) / |d| \ll_q n^3$, proving~\eqref{p1:eq:tau2-prog}.
Now the number of pairs $(a, b) \in \mathcal{A}_{I, y}^2$ with $(a, b) > 1$ is at most $K Y^2 q^{-w_0}$ (since sharing a prime in segment $i$ fixes that prime of degree at least $w_0$).
Using $|\alpha_m \beta_k| \le n^{2 B_0}$ and Cauchy--Schwarz over $L \in \M_{n-y}$ for each pair $(a, b)$ with $(a, b) > 1$, together with~\eqref{p1:eq:tau2-prog} and $V_I \ge 1$, bounds the contribution of $(a, b) > 1$ to $Q$ by $O_q(K X_0 Y n^{4 B_0 + 3} q^{-w_0})$.

Finally, assume $(a, b) = 1$.
If $G(mk)/a = G(rs)/b \in \M_{n-y}$, multiplying by $\lambda_0^{-1} ab$ gives $b(mk - H) = a(rs - H)$, which is~\eqref{p1:eq:det-eq}.
Conversely, if~\eqref{p1:eq:det-eq} holds, then $b(mk - H) = a(rs - H)$.
Since $(a, b) = 1$, it follows that $a \mid (mk - H) = \lambda_0^{-1} G(mk)$ and $b \mid (rs - H) = \lambda_0^{-1} G(rs)$; dividing by $ab$ and multiplying by $\lambda_0$ gives $G(mk)/a = G(rs)/b$, which lies in $\M_{n-y}$ because $G(mk), G(rs) \in \M_n$ and $a, b \in \M_y$.
\end{proof}

\subsection{Hybrid major arcs for arbitrary shift degree}\label{p1:subsec:major-arcs}

On the local field $K_\infty = \F_q((T^{-1}))$, let $[x] \in R$ denote the polynomial part of $x$, let $\{x\} = x - [x] \in \Tball := T^{-1}\F_q[[T^{-1}]]$, and set $\|x\| = |\{x\}|$.
Define the standard nontrivial additive character $\psi : K_\infty \to \C^\times$ by
\begin{equation}\label{p1:eq:psi-def}
  \psi(x) = \exp\left(\frac{2\pi i}{p} \Tr_{\F_q/\F_p}\bigl([T^{-1}] x\bigr)\right),
\end{equation}
where $[T^{-1}] x \in \F_q$ is the coefficient of $T^{-1}$ in $x$.
The dual group $\V_y^\vee$ is identified with $\Tball / T^{-y-1}\F_q[[T^{-1}]]$ via $(t, \xi) \mapsto \psi(\xi t)$, and we represent each $\xi \in \V_y^\vee$ by its truncated Laurent series $\sum_{r=1}^y \xi_r T^{-r}$.

Let $A_0 > 0$ be a parameter (fixed in Sections~\ref{p1:sec:vaughan-major}--\ref{p1:sec:local-moments} and $O(\log n / \log\log n)$ in Section~\ref{p1:sec:kh}), and set
\begin{equation*}
  L = \lceil A_0 \log_q n \rceil.
\end{equation*}
Define the major-arc frequency set $\mathfrak{M} \subset \V_y^\vee$ to consist of all $\xi \in \V_y^\vee$ whose first $y - L$ Laurent coefficients $\xi_1, \dots, \xi_{y - L}$ agree with those of some proper rational function $c_1 / f_1$ (including $0/1$), where $f_1 \in \M$, $\deg f_1 \le L$, and $c_1 \in \V_{\deg f_1}$.
The final $L$ coefficients $\xi_{y - L + 1}, \dots, \xi_y$ are unconstrained, so
\begin{equation*}
  \#\mathfrak{M} \le q^L \sum_{d = 0}^L q^{2d} \le q^{3L + 1}.
\end{equation*}
Note that $\mathfrak{M}$ is closed under negation $\xi \mapsto -\xi$.
Define the major-arc kernel $W$ and the minor-arc projection $\Psi$ on $\V_y$ by
\begin{equation}\label{p1:eq:W-Psi}
  W(t) = Y^{-1} \sum_{\xi \in \mathfrak{M}} \psi(\xi t), \qquad
  \Psi(t; a, b) = \mathbf{1}_{t = b - a} - W(t - b + a) \qquad (t \in \V_y),
\end{equation}
and set $\Psi(t; a, b) = 0$ for $t \notin \V_y$.

Define the major-arc comparison sum $Q_{\mathrm{maj}}$ by replacing the condition $G(mk)/a = G(rs)/b$ in $Q$ with the conditions $H \mid (bmk - ars)$, $t := (bmk - ars)/H \in \V_y$, and the weight $W(t - b + a)$:
\begin{equation}\label{p1:eq:Qmaj-def}
  Q_{\mathrm{maj}} = V_I^{-2} \sum_{a, b \in \mathcal{A}_{I, y}}
  \sum_{\substack{m, r \in \M_M,\ k, s \in \M_N \\ H \mid bmk - ars,\ t = (bmk - ars)/H \in \V_y}}
  \alpha_m \overline{\alpha_r} \beta_k \overline{\beta_s}\, W(t - b + a).
\end{equation}
Observe that for any fixed $a, b \in \mathcal{A}_{I, y}$ (even if $(a, b) > 1$), the relation $b F - a F' = H t$ with $t \in \V_y$ induces a bijection between $F \in \M_n$ and $F' \in \M_n$: putting $g_1 = (a, b)$, since $(g_1, H) = 1$, we must have $t = g_1 t'$ with $t' \in \V_{y - \deg g_1}$, and $(b/g_1) F \equiv H t' \pmod{a/g_1}$ uniquely determines $t'$ from $F$, whereupon $F' = ((b/g_1) F - H t')/(a/g_1)$ belongs to $\M_n$ because $\deg(H t') \le n + y - \deg g_1 - 1 < n + y - \deg g_1 = \deg((b/g_1) F)$.
Since $|W| \le \#\mathfrak{M}/Y$, each pair $(a, b)$ contributes at most $O_q(n^{4 B_0 + 3} X_0 \#\mathfrak{M} / Y)$ to $Q_{\mathrm{maj}}$ by Cauchy--Schwarz and~\eqref{p1:eq:div-moment}.
Hence removing $(a, b) > 1$ from $Q_{\mathrm{maj}}$ costs $O_q(K X_0 Y \#\mathfrak{M} n^{4B_0 + 3} q^{-w_0})$, which is super-polynomially small on the scale $X_0 Y$.
Consequently, up to a super-polynomially small error, $Q - Q_{\mathrm{maj}}$ equals the $\Psi$-weighted sum over $(a, b) = 1$.

\begin{proposition}[Hybrid major-arc bound]\label{p1:prop:major-arcs}
Under the hypotheses of Proposition~\ref{p1:prop:bilinear}, for every fixed $A > 0$,
\begin{equation}\label{p1:eq:Qmaj-bound}
  |Q_{\mathrm{maj}}| \ll_{q, K, A_0, B_0, A} X_0 Y n^{-A}.
\end{equation}
\end{proposition}

\begin{proof}
Expand $W(t - b + a) = Y^{-1} \sum_{\xi \in \mathfrak{M}} \psi(\xi(t - b + a))$ in~\eqref{p1:eq:Qmaj-def}.
Fix a frequency $\xi \in \mathfrak{M}$ and write $\xi \equiv c_1 / f_1 + \eta \pmod{T^{-y-1}\F_q[[T^{-1}]]}$, where $f_1 \in \M$, $\deg f_1 \le L$, $c_1 \in \V_{\deg f_1}$, and the first $y - L$ Laurent coefficients of $\eta$ vanish.
Put $h_* = \deg H \le n$ and $j = n - h_* \ge 0$, and introduce the three mixed Hayes groups
\begin{equation*}
  \Gamma = \mathcal{H}(H f_1, j + L), \qquad
  \Gamma_0 = \mathcal{H}(H, j), \qquad
  S = \mathcal{H}(f_1, L).
\end{equation*}
Because $L < w_0 \le \deg P$ for every segment prime $P \in \mathcal{B}_i$, and $Z > L$ while $\alpha, \beta$ are supported on $R_Z = 1$, all variables $a, b, m, r, k, s$ are coprime to $H f_1$ and thus map into $\Gamma$.

Set $F_1 = bmk \in \M_{n+y}$ and $F_2 = ars \in \M_{n+y}$.
The conditions $H \mid (F_1 - F_2)$ and $t := (F_1 - F_2)/H \in \V_y$ are equivalent to $\Gamma_0(F_1) = \Gamma_0(F_2)$: congruence modulo $H$ gives divisibility by $H$, while $\deg(F_1 - F_2) < h_* + y = n + y - j$ is equivalent to $F_1^* \equiv F_2^* \pmod{x^{j+1}}$.
Moreover, on the support $\Gamma_0(F_1) = \Gamma_0(F_2)$, the phase $\psi(\xi t)$ depends only on the pair $(\Gamma(F_1), \Gamma(F_2))$.
Indeed, $F_1 - F_2 \bmod H f_1$ uniquely determines $t = (F_1 - F_2)/H \bmod f_1$ (valid even when $(f_1, H) > 1$), which determines $\psi((c_1/f_1) t)$ because multiples of $f_1$ contribute polynomial terms to $(c_1/f_1) t$.
At the infinite place, the identity
\begin{equation}\label{p1:eq:inf-digits}
  F_1^*(x) - F_2^*(x) = x^j H^*(x) \bigl(x^y t(x^{-1})\bigr)
\end{equation}
together with $H^*(0) = \lc(H) \in \F_q^\times$ shows that $F_1^* \bmod x^{j + L + 1}$ and $F_2^* \bmod x^{j + L + 1}$ determine $x^y t(x^{-1}) \bmod x^{L+1}$, hence the top $L$ coefficients of $t$; since $\eta$ vanishes on the first $y - L$ Laurent digits, these top $L$ coefficients uniquely determine $\psi(\eta t)$.

The kernel of the natural surjection $\Gamma \to \Gamma_0$ has cardinality at most $|f_1| q^L \le q^{2L}$.
Hence the kernel matrix $M_\xi(g, g') = \mathbf{1}_{\pi(g) = \pi(g')} \psi(\xi t(g, g'))$ on $\Gamma \times \Gamma$ (where $\pi : \Gamma \to \Gamma_0$ is the projection) has at most $q^{2L}$ nonzero entries in each row and column, so $\|M_\xi\|_{\mathrm{op}} \le q^{2L}$ by Schur's test.
Defining the pushforward vector on $\Gamma$,
\begin{equation*}
  F_\xi(g) = \sum_{\substack{b \in \mathcal{A}_{I, y},\ m \in \M_M,\ k \in \M_N \\ \Gamma(bmk) = g}} \psi(-\xi b) \alpha_m \beta_k,
\end{equation*}
we deduce that the contribution of $\xi$ to $Q_{\mathrm{maj}}$ has modulus at most $V_I^{-2} Y^{-1} q^{2L} \|F_\xi\|_2^2$.

By Parseval on the finite abelian group $\Gamma$, writing $A_\chi = \sum_{m \in \M_M} \alpha_m \chi(m)$ and $B_\chi = \sum_{k \in \M_N} \beta_k \chi(k)$, we obtain
\begin{equation}\label{p1:eq:Fxi-parseval}
  \|F_\xi\|_2^2 = |\Gamma|^{-1} \sum_{\chi \in \widehat{\Gamma}} |A_\chi B_\chi|^2 \left|\sum_{b \in \mathcal{A}_{I, y}} \psi(-\xi b) \chi(b)\right|^2.
\end{equation}
Note that $\Gamma_0$ maps units in $\M_n$ injectively into $\Gamma_0$: if $F, F' \in \M_n$ satisfy $\Gamma_0(F) = \Gamma_0(F')$, then $H \mid (F - F')$ and $\deg(F - F') < n - j = h_* = \deg H$, forcing $F = F'$.
Hence Parseval on $\Gamma$ yields
\begin{equation*}
  |\Gamma|^{-1} \sum_{\chi \in \widehat{\Gamma}} |A_\chi B_\chi|^2
  = \sum_{g \in \Gamma} \left|\sum_{\Gamma(mk) = g} \alpha_m \beta_k\right|^2
  \le n^{4 B_0} \sum_{F \in \M_n} \tau(F)^2 \ll_q n^{4 B_0 + 3} X_0.
\end{equation*}
Next, for $b \in \M_y$, the phase $\psi(-\xi b)$ depends only on $b \bmod f_1$ and the top $L$ coefficients of $b$ (since $b$ is monic of fixed degree $y$, the leading term $T^y$ contributes a fixed phase), so $\psi(-\xi b)$ is a function on $S = \mathcal{H}(f_1, L)$.
Expanding it in the character basis of $S$ gives $\psi(-\xi b) = \sum_{\omega \in \widehat{S}} \hat{c}_\omega \omega(b)$ with $|S| \le q^{2L}$ terms and $|\hat{c}_\omega| \le 1$.
For a given $\chi \in \widehat{\Gamma}$, if every product character $\chi \omega \in \widehat{\Gamma}$ is non-principal, then fixing the degrees $(y_1, \dots, y_K)$ of the prime factors $P_i \in \mathcal{B}_i$ of $b$ (at most $(n + 1)^K$ tuples) and applying Lemma~\ref{p1:lem:hayes-primes} to each factor (deleting primes dividing $h$ costs at most $n$ per factor) yields
\begin{equation*}
  \left|\sum_{b \in \mathcal{A}_{I, y}} \psi(-\xi b) \chi(b)\right|
  \le q^{2L} (C_q n^2)^K Y^{1/2}.
\end{equation*}
On the other hand, there are at most $|S| \le q^{2L}$ exceptional characters $\chi \in \widehat{\Gamma}$ for which some $\chi \omega$ is principal.
For each such exceptional $\chi$, we bound the $b$-sum trivially by $Y$, bound the non-oscillating factor among $A_\chi, B_\chi$ trivially by $n^{B_0} q^{n - l_0}$, and apply the hypothesis~\eqref{p1:eq:char-cancel} to the oscillating factor $a_\ell$ (noting that $\deg(H f_1) + j + L = n + \deg f_1 + L \le 3n$), giving $|A_\chi B_\chi| \ll_{A'} X_0 n^{B_0 - A'}$ for any prescribed $A' > 0$.
Since $\phi(H) / |H| = \prod_{P \mid H} (1 - |P|^{-1}) \gg_q (n + 1)^{-1}$ (as $H$ has at most $n$ prime factors), we have $|\Gamma| \ge |\Gamma_0| = \phi(H) q^j \gg_q X_0 (n + 1)^{-1}$.
Substituting both cases into~\eqref{p1:eq:Fxi-parseval} yields
\begin{equation*}
  \|F_\xi\|_2^2 \ll_q q^{4L} (C_q n^2)^{2K} n^{4 B_0 + 3} X_0 Y
  + O_{q, A'}\bigl(q^{2L} X_0 Y^2 n^{2 B_0 + 1 - 2 A'}\bigr).
\end{equation*}
Multiplying by $V_I^{-2} Y^{-1} q^{2L}$ and summing over the at most $q^{3L + 1}$ frequencies $\xi \in \mathfrak{M}$, the first term is bounded by $O_{q, K, A_0, B_0}(X_0 n^{O_{K, A_0, B_0}(1)})$, which is super-polynomially small compared to $X_0 Y$ because $Y \ge q^{w_0} = q^{\lceil n^\delta \rceil}$.
Choosing $A'$ sufficiently large in terms of $A, A_0, B_0$ makes the second term $O(X_0 Y n^{-A})$, completing the proof of~\eqref{p1:eq:Qmaj-bound}.
\end{proof}

\section{Relative-primitive lattices, spectral compression, and variable-determinant equidistribution}\label{p1:sec:lattice-root}

\subsection{From cross-products to a self-adjoint arithmetic operator}\label{p1:subsec:matrix}

To control the minor-arc difference $Q - Q_{\mathrm{maj}}$, we lift the determinant equation~\eqref{p1:eq:det-eq} to a self-adjoint operator on pairs of polynomials augmented by unordered prime lists from the $K$ selected segments, adapting the determinant amplification framework of Hughes~\cite[Sections~4--8]{Hughes2026} to the polynomial ring $R = \F_q[T]$.
Set
\begin{equation}\label{p1:eq:J-R0}
  J = \lfloor n^{\delta / 2} \rfloor, \qquad
  R_0 = \lceil n^{1/2} \rceil, \qquad
  C_*^2 = \prod_{i=1}^K (J + 1)!\, v_i^{-(J + 1)}.
\end{equation}
Let $\mathbf{G} = (G_1, \dots, G_K)$ denote a tuple of subsets $G_i \subset \mathcal{B}_i$ each of cardinality $J + 1$, and write $P_{\mathbf{G}} = \prod_{i=1}^K \prod_{P \in G_i} P$.
We call two lists $\mathbf{G}$ and $\mathbf{G}'$ adjacent if $|G_i \cap G_i'| = J$ for every $i = 1, \dots, K$; in that case we write
\begin{equation*}
  D = \prod_{i=1}^K \prod_{P \in G_i \cap G_i'} P, \qquad
  b = \prod_{i=1}^K b_i, \qquad a = \prod_{i=1}^K a_i,
\end{equation*}
where $\{b_i\} = G_i \setminus G_i'$ and $\{a_i\} = G_i' \setminus G_i$, so that $P_{\mathbf{G}} = D b$, $P_{\mathbf{G}'} = D a$, and $(a, b) = 1$.

Fix a degree $d = \deg D$ (for which $d \le K J n^{1/2 - \delta} \le K n^{1/2 - \delta/2}$), and put
\begin{equation*}
  s_0 = d + y, \qquad U_1 = M + s_0, \qquad U_2 = N.
\end{equation*}
Note that $s_0 = O(K n^{1/2 - \delta/2}) = o(n)$ and $U_1, U_2 \ge c n$, while $U_2 = N \ge M = U_1 - s_0 = U_1 - o(n)$.
Define the state space $\Omega_d$ to consist of all pairs $(P, \mathbf{G})$ where $P = (u, v)^t \in \M_{U_1} \times \M_{U_2}$ satisfies $(u, v) = 1$, $\deg P_{\mathbf{G}} = s_0$, and $P_{\mathbf{G}} \mid u$.
Define the operator $\mathbf{K}$ on $\C^{\Omega_d}$ by
\begin{equation}\label{p1:eq:K-def}
  \mathbf{K}\bigl((P, \mathbf{G}), (Q, \mathbf{G}')\bigr)
  = \left(\prod_{i=1}^K \frac{1}{v_i (J + 1)}\right)
    \Psi\left(\frac{\det(P, Q)}{H D};\, a, b\right)
\end{equation}
whenever $\mathbf{G}, \mathbf{G}'$ are adjacent with $\deg D = d$, $\deg a = \deg b = y$, $H D \mid \det(P, Q)$, and $\det(P, Q)/(H D) \in \V_y$, and set $\mathbf{K}((P, \mathbf{G}), (Q, \mathbf{G}')) = 0$ otherwise.
Here $\det(P, Q) = u_P v_Q - v_P u_Q$.
Because $\mathfrak{M}$ is closed under negation, $W(-t) = \overline{W(t)} = W(t)$ is real and even, so $\Psi(-t; b, a) = \Psi(t; a, b)$ and the matrix $\mathbf{K}$ is real symmetric.
Equip $\C^{\Omega_d}$ with the weighted inner product $\langle f_1, f_2 \rangle_* = C_*^2 \sum_{x \in \Omega_d} f_1(x) \overline{f_2(x)}$, and define the arithmetic test vector
\begin{equation*}
  e(P, \mathbf{G}) = \alpha_{u / P_{\mathbf{G}}} \overline{\beta_v} \qquad \bigl(P = (u, v)^t\bigr).
\end{equation*}

\begin{lemma}[Operator representation]\label{p1:lem:matrix-setup}
Under the hypotheses of Proposition~\ref{p1:prop:bilinear}, one has
\begin{equation}\label{p1:eq:Q-as-K}
  Q - Q_{\mathrm{maj}} = \sum_{d} q^{-d} \langle \mathbf{K} e, e \rangle_* + O_q\bigl(K (J + 1)^2 X_0 Y \#\mathfrak{M}\, n^{4 B_0 + 3} q^{-w_0}\bigr),
\end{equation}
and for every $d$,
\begin{equation}\label{p1:eq:state-norm}
  C_*^2 \#\Omega_d \le q^{U_1 + U_2}, \qquad
  \|e\|_*^2 \le n^{4 B_0} q^{U_1 + U_2}.
\end{equation}
\end{lemma}

\begin{proof}
For $P = (D b m, s)^t$ and $Q = (D a r, k)^t$, we have $\det(P, Q) = D(b m k - a r s)$, so $\det(P, Q)/(H D) = (b m k - a r s)/H$ and $e(P, \mathbf{G}) \overline{e(Q, \mathbf{G}')} = \alpha_m \overline{\alpha_r} \beta_k \overline{\beta_s}$.
We check that restricting $(P, \mathbf{G}), (Q, \mathbf{G}')$ to primitive vectors $(u, v) = 1$ drops no nonzero endpoint term.
Suppose $t = (bmk - ars)/H \in \V_y$ and $\alpha_m \overline{\alpha_r} \beta_k \overline{\beta_s} \ne 0$.
If $t = 0$, then $bmk = ars$; since $(a, b) = 1$, we get $a \mid mk$, which is impossible because every prime factor of $a$ has degree at most $n^{1/2 - \delta} < Z$ whereas $p^-(mk) > Z$.
If $t \ne 0$ and a prime $P_0$ divides $(D b m, s)$, then $R_Z(s) = 1$ forces $\deg P_0 > Z$ and $P_0 \nmid H$; hence $P_0 \nmid D b$, so $P_0 \mid (m, s)$, and therefore $P_0 \mid (bmk - ars) = H t$, which implies $P_0 \mid t$, contradicting $\deg t < y < Z < \deg P_0$.
By symmetry $(D a r, k) = 1$ as well.

To match the combinatorial weights in~\eqref{p1:eq:Q-as-K}, observe that for each fixed coprime pair $a, b \in \mathcal{A}_{I, y}$, selecting an unordered list $D$ of $J$ distinct primes per segment avoiding $a_i, b_i$ with weight $q^{-d} C_*^2 \prod_{i=1}^K (v_i(J+1))^{-1}$ equals
\begin{equation*}
  V_I^{-2} \prod_{i=1}^K \left(J!\, v_i^{-J} \sum_{\substack{S_i \subset \mathcal{B}_i \setminus \{a_i, b_i\} \\ |S_i| = J}} \prod_{P \in S_i} |P|^{-1}\right).
\end{equation*}
Viewed as $J$ independent draws from $\mathcal{B}_i$ with probability $(v_i |P|)^{-1}$ each, requiring all $J$ draws to be distinct and disjoint from $\{a_i, b_i\}$ excludes a probability of at most $O((J + 1)^2 q^{-w_0})$ per segment.
Thus the product over $i = 1, \dots, K$ equals $1 + O(K (J + 1)^2 q^{-w_0})$.
Combining this with the absolute bound $O_q(n^{4B_0 + 3} X_0 Y \#\mathfrak{M})$ on the $(a, b) = 1$ comparison and original sums (and the $(a, b) > 1$ discard from Section~\ref{p1:sec:vaughan-major}) gives~\eqref{p1:eq:Q-as-K}.

Finally, for~\eqref{p1:eq:state-norm}, summing over all $\mathbf{G}$ with $\deg P_{\mathbf{G}} = s_0$ and all $(u, v) \in \M_{U_1} \times \M_{U_2}$ with $P_{\mathbf{G}} \mid u$ gives
\begin{equation*}
  C_*^2 \#\Omega_d \le C_*^2 \sum_{\mathbf{G}} q^{U_1 - s_0} q^{U_2}
  = q^{U_1 + U_2} \prod_{i=1}^K \left((J+1)!\, v_i^{-(J+1)} \sum_{\substack{G_i \subset \mathcal{B}_i \\ |G_i| = J+1}} \prod_{P \in G_i} |P|^{-1}\right)
  \le q^{U_1 + U_2},
\end{equation*}
where the last inequality relaxes distinctness of the $J + 1$ draws in each segment.
Since $|e| \le n^{2 B_0}$, the bound on $\|e\|_*^2$ follows immediately.
\end{proof}

\subsection{Relative-primitive lattice blocks and spectral compression}\label{p1:subsec:lattice}

For any primitive vector $P = (u, v)^t \in \M_{U_1} \times \M_{U_2}$, there exists a unique matrix
\begin{equation}\label{p1:eq:gP-def}
  g_P = \begin{pmatrix} u & c_P \\ v & e_P \end{pmatrix}, \qquad
  u e_P - v c_P = H, \qquad \deg c_P < U_1,
\end{equation}
obtained by taking $c_P \in \V_{U_1}$ to be the unique representative of $-H v^{-1} \bmod u$ and setting $e_P = (H + v c_P)/u \in R$.
Set $\rho = c_P / u \in \Tball$.
The column lattice $\Lambda_P = g_P R^2$ coincides with $\{Q \in R^2 : H \mid \det(P, Q)\}$, because $P$ is primitive and $\det g_P = H$.
Moreover, if $Q \in \Lambda_P$ is itself primitive, then $\Lambda_Q = \Lambda_P$: in the quotient $R^2 / R Q \simeq R$, there is a unique $R$-submodule of index ideal $(H)$.

Because the ultrametric norm on $K_\infty$ obeys the strong triangle inequality, we partition each lattice $\Lambda_P$ into disjoint open slope balls of radius $|H| q^{s_0 - 2 U_1}$ in the variable $v/u \in K_\infty$: if $\mathbf{K}((P, \mathbf{G}), (Q, \mathbf{G}')) \ne 0$, then $|\det(P, Q)| = |H D t| < |H| q^{s_0}$, so $|v_P/u_P - v_Q/u_Q| = |\det(P, Q)/(u_P u_Q)| < |H| q^{s_0 - 2 U_1}$.
Thus every nonzero edge of $\mathbf{K}$ stays within a single slope-ball block $\mathcal{C}$.
Fix a primitive root $P = (u, v)^t \in \mathcal{C}$ and write any $Q = (Q_1, Q_2)^t \in \Lambda_P$ as $Q = g_P z$ with $z = (z_1, z_2)^t \in R^2$.
Define $\tau(z) = z_1 + \rho z_2$.
Then $Q_1 / u = \tau(z)$ and
\begin{equation}\label{p1:eq:block-coords}
  z_2 = \frac{\det(P, Q)}{H} \in \V_{s_0}, \qquad
  \tau(z) \in 1 + \Tball, \qquad
  \frac{Q_2}{v} = \tau(z) + \frac{H z_2}{u v}.
\end{equation}
Because $\deg(H z_2) < n + s_0 = U_1 + U_2 = \deg(u v)$, the final term $H z_2 / (u v)$ has norm strictly less than $1$ even when $\deg H = n$.
Conversely, the first two conditions in~\eqref{p1:eq:block-coords} imply $Q_1 \in \M_{U_1}$, $Q_2 \in \M_{U_2}$, and $|Q_2/Q_1 - v/u| < |H| q^{s_0 - 2 U_1}$.
For each $z_2 \in \V_{s_0}$, the condition $\tau(z) \in 1 + \Tball$ uniquely determines $z_1 = 1 - [\rho z_2]$.
Since $P_{\mathbf{G}} \mid Q_1$ chooses $K(J + 1)$ prime factors from the at most $U_1 \le 2n$ irreducible factors of $Q_1$, each block $\mathcal{C}$ contains at most
\begin{equation}\label{p1:eq:block-size}
  \#\mathcal{C} \le q^{s_0} (2n)^{K(J + 1)}
\end{equation}
states.

We now relax the condition that $Q = g_P z$ be primitive in $R^2$ to the weaker condition that $z$ be primitive in $R^2$, meaning $(z_1, z_2) = 1$ (relative primitivity in the lattice $\Lambda_P$).
This relaxed state set $\widetilde{\mathcal{C}}$ is independent of the choice of primitive root $P \in \mathcal{C}$: replacing $P$ by another primitive root $P' \in \mathcal{C}$ gives $g_{P'} = g_P U$ with $U \in \mathrm{SL}_2(R)$, which left-multiplies $z$ by $U^{-1}$ (preserving $(z_1, z_2) = 1$ and determinants) and scales $\tau(z)$ by the constant $u/u'$.
For each relatively primitive $z$, choose a complement $w_z \in R^2$ with $\det(z, w_z) = 1$, and define
\begin{equation}\label{p1:eq:rz-def}
  r_z = \{\tau(w_z) / \tau(z)\} \in \Tball.
\end{equation}
Changing $w_z$ by an $R$-multiple of $z$ shifts $\tau(w_z)/\tau(z)$ by a polynomial, leaving $r_z$ unchanged, and replacing the root $P$ by $P'$ multiplies both $\tau(w_z)$ and $\tau(z)$ by $u/u'$, so $r_z$ is invariant under change of root.
When $Q = g_P z$ is itself primitive in $R^2$, the vector $g_P w_z$ has determinant $H$ with $Q$, so $r_z = \{c_Q / Q_1\}$.
For each segment prime $P_0 \in \mathcal{B}_i$, since $P_0 \nmid H$, the row vector $(u, c_P) \bmod P_0$ is nonzero and defines a unique line $\ell_{P_0} = \ker(u, c_P) \bmod P_0 \in \mathbb{P}^1(R/P_0)$.
The divisibility condition $P_{\mathbf{G}} \mid Q_1$ then reads $[z]_{P_0} = \ell_{P_0}$ for all $P_0 \in \bigcup_{i=1}^K G_i$, where $[z]_{P_0} \in \mathbb{P}^1(R/P_0)$ is the line spanned by $z \bmod P_0$.
Finally, $\det(Q, Q') / (H D) = \det(z, z') / D$.

\begin{definition}[Good states]\label{p1:def:good-state}
A relaxed state $(z, \mathbf{G}) \in \widetilde{\mathcal{C}}$ is called \emph{good} if, for every product $D$ obtained by deleting one prime per segment from $\mathbf{G}$ with $\deg D = d$, the following two Diophantine conditions hold:
\begin{enumerate}
  \item[(i)] For every nonzero $l \in \V_{\lceil y/5 \rceil}$, $\|l D r_z\| > q^{-\lfloor 7y/10 \rfloor}$.
  \item[(ii)] For every nonempty index set $I' \subset \{1, \dots, K\}$ with $i_* = \max I'$, let $T_f = \prod_{i \notin I'} b_i$ be sampled by drawing each $b_i \in \mathcal{B}_i$ independently with probability $(v_i |b_i|)^{-1}$.
  Then outside an exceptional set of $T_f$ of total probability at most $q^{-w_{i_*}/4}$, one has
  \begin{equation}\label{p1:eq:good-test-2}
    \|(D Z_1 - D' Z_1') T_f r_z\| > q^{-w_{i_*}}
    \qquad (D Z_1 \ne D' Z_1')
  \end{equation}
  for all products $D, D'$ obtained by deleting one prime per segment from $\mathbf{G}$ and all products $Z_1, Z_1'$ formed by picking one prime from $\mathcal{B}_i$ for each $i \in I' \setminus \{i_*\}$ (with empty product equal to $1$).
\end{enumerate}
\end{definition}

\begin{lemma}[Haar probability of bad states]\label{p1:lem:good-prob}
Assume $1 \le K \le C \log n / \log\log n$ for a fixed constant $C > 0$, and let $n$ be sufficiently large.
For any fixed list $\mathbf{G}$, if $r_z$ is distributed according to probability Haar measure on $\Tball$, then the probability that $(z, \mathbf{G})$ fails Definition~\ref{p1:def:good-state} is at most $q^{-w_0/3}$.
\end{lemma}

\begin{proof}
For any nonzero polynomial $M_0 \in R$, the map $r \mapsto \{M_0 r\}$ preserves Haar measure on $\Tball$ because multiplication by $M_0$ acts as a surjective upper-triangular linear map on the Laurent tail.
Thus for any fixed $D$ and nonzero $l \in \V_{\lceil y/5 \rceil}$, the probability that $\|l D r_z\| \le q^{-\lfloor 7y/10 \rfloor}$ is $q^{-\lfloor 7y/10 \rfloor}$.
There are at most $(J + 1)^K$ choices of $D$ and $q^{\lceil y/5 \rceil}$ choices of $l$.
Since $(J + 1)^K \le (2 n^{\delta / 2})^K = \exp(O(\log^2 n / \log\log n)) \le q^{w_0 / 40}$ for large $n$ and $y \ge w_0$, the union bound for condition~(i) is at most
\begin{equation*}
  (J + 1)^K q^{\lceil y/5 \rceil - \lfloor 7y/10 \rfloor}
  \le q^{w_0/40 - y/2 + 2} \le \tfrac{1}{2} q^{-w_0/3}.
\end{equation*}
For condition~(ii), fix a nonempty $I'$ and $i_* = \max I'$.
Because $w_{i+1} \ge 8 C_2 w_i$ and $C_2 \ge 3$, the degrees of primes in segments $i < i_*$ satisfy
\begin{equation*}
  \sum_{i < i_*} C_2 w_i \le C_2 w_{i_*} \sum_{r=1}^\infty (8 C_2)^{-r}
  = \frac{C_2}{8 C_2 - 1} w_{i_*} \le \frac{3}{23} w_{i_*}.
\end{equation*}
Hence the number of distinct products $D Z_1$ is at most
\begin{equation*}
  (J + 1)^K \prod_{i < i_*} q^{C_2 w_i} \le q^{(1/40 + 3/23) w_{i_*}} \le q^{w_{i_*}/6}.
\end{equation*}
For any fixed $T_f$, the union bound over all at most $q^{w_{i_*}/3}$ pairs $(D Z_1, D' Z_1')$ with $D Z_1 \ne D' Z_1'$ gives failure probability at most $q^{-2 w_{i_*}/3}$ for~\eqref{p1:eq:good-test-2}.
By Markov's inequality over $T_f$, the probability over $r_z$ that the $T_f$-exception probability exceeds $q^{-w_{i_*}/4}$ is at most $q^{-5 w_{i_*}/12}$.
Summing over the $2^K - 1$ nonempty subsets $I'$ adds at most $2^K q^{-5 w_0 / 12} \le \frac{1}{2} q^{-w_0/3}$, completing the proof.
\end{proof}

Restricting $\mathbf{K}$ on both sides to good states in $\Omega_d$ produces a real symmetric matrix $\mathbf{A}$, while defining the same formula~\eqref{p1:eq:K-def} on good states in the relaxed blocks $\widetilde{\mathcal{C}}$ produces a block-diagonal real symmetric matrix $\widetilde{\mathbf{A}}$ of which $\mathbf{A}$ is a principal compression.

\begin{lemma}[Spectral Jensen compression]\label{p1:lem:jensen-compress}
Let $P_0$ denote the orthogonal projection from the relaxed space $\bigsqcup \widetilde{\mathcal{C}}$ onto the original state space $\Omega_d$.
Then for every positive integer $R_0$,
\begin{equation}\label{p1:eq:jensen-trace}
  \operatorname{tr}(\mathbf{A}^{2 R_0}) \le \operatorname{tr}(P_0 \widetilde{\mathbf{A}}^{2 R_0} P_0).
\end{equation}
\end{lemma}

\begin{proof}
Because $\mathbf{A} = P_0 \widetilde{\mathbf{A}} P_0$ is real symmetric, we may choose an orthonormal eigenbasis $\{u_j\}$ of $\mathbf{A}$ on the range of $P_0$, with real eigenvalues $\lambda_j = \langle \widetilde{\mathbf{A}} u_j, u_j \rangle$.
For each $j$, let $\mu_j$ be the spectral probability measure of the self-adjoint operator $\widetilde{\mathbf{A}}$ at the unit vector $u_j$.
Since $x \mapsto x^{2 R_0}$ is convex on $\R$, Jensen's inequality gives
\begin{equation*}
  \lambda_j^{2 R_0}
  = \left(\int_\R x\, d\mu_j(x)\right)^{2 R_0}
  \le \int_\R x^{2 R_0}\, d\mu_j(x)
  = \langle \widetilde{\mathbf{A}}^{2 R_0} u_j, u_j \rangle.
\end{equation*}
Summing over $j$ yields~\eqref{p1:eq:jensen-trace}.
\end{proof}

\begin{remark}\label{p1:rem:jensen}
In the trace expansion of $\operatorname{tr}(\mathbf{A}^{2 R_0})$, the matrix entries carry signed values $\Psi$.
Consequently, one cannot simply relax the global primitivity condition $(Q_1, Q_2) = 1$ to relative primitivity along intermediate vertices of a closed walk by termwise monotonicity.
Lemma~\ref{p1:lem:jensen-compress} circumvents this obstruction by spectral convexity, preserving global primitivity solely at the root of each closed walk while permitting every intermediate step to move freely in the relative-primitive lattice.
\end{remark}

\subsection{Elementary Kloosterman fourth moments and root equidistribution}\label{p1:subsec:kloosterman}

For any monic modulus $u \in R$ and $r, t \in R/uR$, define the polynomial Kloosterman sum
\begin{equation*}
  \kl_u(r, t) = \sum_{x \bmod u}^* \psi\left(\frac{r x + t x^{-1}}{u}\right),
\end{equation*}
where the sum runs over $x \in (R/uR)^\times$ and $x^{-1}$ denotes the inverse of $x$ modulo $u$.
We first prove an elementary bound valid for arbitrary composite moduli $u$ in odd characteristic.

\begin{lemma}[Elementary Kloosterman fourth-moment bound]\label{p1:lem:kl-fourth}
Let $q = p^k$ with $p \ge 3$.
For every monic $u \in R$ with $\deg u = O(n)$ and all $r, t \in R/uR$,
\begin{equation}\label{p1:eq:kl-fourth}
  |\kl_u(r, t)| \le q^{o(n)} |u|^{3/4} |(r, t, u)|^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
By additive character orthogonality on $(R/uR)^2$,
\begin{equation*}
  \sum_{r, t \bmod u} |\kl_u(r, t)|^4
  = |u|^2 \cdot \#\left\{(x, y, z, w) \in ((R/uR)^\times)^4 :
  \begin{aligned}
    x + y &\equiv z + w \pmod u,\\
    x^{-1} + y^{-1} &\equiv z^{-1} + w^{-1} \pmod u
  \end{aligned}\right\}.
\end{equation*}
Substituting $w \equiv x + y - z \pmod u$ and clearing denominators by the unit $x y z w$ transforms the second congruence into
\begin{equation*}
  0 \equiv (x + y)(z w - x y) \equiv -(x + y)(z - x)(z - y) \pmod u.
\end{equation*}
Define the linear change of variables $A = x + y$, $B = z - x$, $C = z - y$ on $(R/uR)^3$.
Its matrix has determinant $2 \in \F_q^\times$ (since $p \ge 3$), with explicit inverse $x = 2^{-1}(A - B + C)$, $y = 2^{-1}(A + B - C)$, $z = 2^{-1}(A + B + C)$, so $(x, y, z) \mapsto (A, B, C)$ is a bijection on $(R/uR)^3$.
Whenever $u \mid A B C$, choosing $d_1 = (A, u)$, $d_2 = (B, u/d_1)$, and $d_3 = u / (d_1 d_2)$ yields an ordered factorization $u = d_1 d_2 d_3$ with $d_1 \mid A$, $d_2 \mid B$, $d_3 \mid C$.
For each such triple $(d_1, d_2, d_3)$, there are $(|u|/|d_1|)(|u|/|d_2|)(|u|/|d_3|) = |u|^2$ triples $(A, B, C) \in (R/uR)^3$.
Summing over the $\tau_3(u)$ factorizations gives
\begin{equation*}
  \sum_{r, t \bmod u} |\kl_u(r, t)|^4 \le \tau_3(u) |u|^4.
\end{equation*}
Now fix $(r, t) \in (R/uR)^2$ and let $g = (r, t, u)$.
For every $a \in (R/uR)^\times$, substituting $x \mapsto a^{-1} x$ shows that $\kl_u(a r, a^{-1} t) = \kl_u(r, t)$.
Two units $a_1, a_2 \in (R/uR)^\times$ give the same pair $(a_1 r, a_1^{-1} t) \equiv (a_2 r, a_2^{-1} t) \pmod u$ if and only if $(a_1 - a_2) r \equiv (a_1 - a_2) t \equiv 0 \pmod u$, which is equivalent to $a_1 \equiv a_2 \pmod{u/g}$.
Because $(R/uR)^\times \to (R/(u/g)R)^\times$ is surjective, the orbit of $(r, t)$ has size $\phi(u/g)$, whence
\begin{equation*}
  \phi(u/g) |\kl_u(r, t)|^4 \le \tau_3(u) |u|^4.
\end{equation*}
Since $|u/g|/\phi(u/g) \ll_q \deg u + 1$ and $\tau_3(u) = q^{o(n)}$, taking fourth roots yields~\eqref{p1:eq:kl-fourth}.
\end{proof}

\begin{remark}\label{p1:rem:odd-char}
The linear bijection $(x, y, z) \mapsto (x + y, z - x, z - y)$ used in Lemma~\ref{p1:lem:kl-fourth} has determinant $2$, which is invertible in $\F_q$ precisely because $\operatorname{char}(\F_q)$ is odd.
In characteristic $2$, one has $(x + y) + (z - x) + (z - y) = 0$, so this elementary fourth-moment bijection degenerates and one must instead invoke Weil's bound for prime moduli together with local $P$-adic stationary-phase evaluation for prime powers (or twisted Kloosterman factorizations) to treat composite moduli.
This is the single point where odd characteristic enters the proof.
\end{remark}

We now establish root equidistribution for arbitrary nonzero determinant $H$ of degree at most $n$, allowing $H$ to have arbitrary prime-power factors.

\begin{proposition}[Variable-determinant root equidistribution]\label{p1:prop:root-equidist}
Let $U_1, U_2 \gg_c n$ satisfy $U_2 \ge U_1 - o(n)$ and $U_1 + U_2 = n + o(n)$.
Let $S_0 \in \M$ be squarefree with $(S_0, H) = 1$ and $s = \deg S_0$, let a line $\ell_P \in \mathbb{P}^1(R/P)$ be prescribed for each $P \mid S_0$, and let the first $j_0$ negative Laurent coefficients of $\rho = c_P / u$ be prescribed, with $s + j_0 = o(n)$.
Then there exists a constant $c_0 = c_0(c) > 0$ such that the number of primitive roots $P = (u, v)^t \in \M_{U_1} \times \M_{U_2}$ satisfying $\ker(u, c_P) \bmod P = \ell_P$ for all $P \mid S_0$ and matching the prescribed $j_0$-digit prefix of $\rho$ equals
\begin{equation}\label{p1:eq:root-count}
  (1 - q^{-1}) q^{U_1 + U_2 - j_0} \prod_{P \mid S_0} \frac{1}{|P| + 1}
  + O_{q, c}\bigl(q^{U_1 + U_2 - c_0 n}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Factor $S_0 = S_1 S_2$, where $S_2$ is the product of all $P \mid S_0$ with $\ell_P = [1 : 0]$ and $S_1 = S_0 / S_2$.
For $P \mid S_2$, the condition $\ker(u, c_P) \bmod P = [1 : 0]$ is equivalent to $P \mid u$ (which together with $u e_P - v c_P = H$ and $P \nmid H$ automatically forces $P \nmid c_P$ and $P \nmid v$).
For $P \mid S_1$, write $\ell_P = [\alpha_P : 1]$; then $\ker(u, c_P) \bmod P = \ell_P$ is equivalent to $u \alpha_P + c_P \equiv 0 \pmod P$, which forces $P \nmid u$ (otherwise $P \mid c_P$ and hence $P \mid H$, impossible) and uniquely prescribes $c_P \equiv r_u \pmod{S_1}$ in terms of $u$.

Fix $u \in \M_{U_1}$ with $S_2 \mid u$ and $(S_1, u) = 1$, and let $\rho_0 \in \Tball$ represent the prescribed $j_0$-digit prefix of $c_P / u$.
Detecting $c_P \equiv r_u \pmod{S_1}$ and $c_P / u \equiv \rho_0 \pmod{T^{-j_0 - 1}\F_q[[T^{-1}]]}$ by additive characters gives
\begin{equation*}
  \frac{q^{-j_0}}{|S_1|} \sum_{A \in \V_{\deg S_1}} \sum_{B \in \V_{j_0}}
  \psi\left(-\frac{A r_u}{S_1} - B \rho_0\right)
  \sum_{\substack{v \in \M_{U_2} \\ (v, u) = 1}} \psi\left(\frac{A c_P}{S_1} + \frac{B c_P}{u}\right).
\end{equation*}
Write $A u / S_1 = [A u / S_1] + \{A u / S_1\}$ and put $b = [A u / S_1] + B \in R$.
Because $\deg(\{A u / S_1\}) \le -1$ and $\deg(c_P / u) \le -1$, the product $\{A u / S_1\} (c_P / u)$ has degree at most $-2$, so its $T^{-1}$-coefficient vanishes and
\begin{equation*}
  \psi\left(\frac{A c_P}{S_1} + \frac{B c_P}{u}\right) = \psi\left(\frac{b c_P}{u}\right)
  = \psi\left(\frac{-b H v^{-1}}{u}\right).
\end{equation*}
Whenever $(A, B) \ne (0, 0)$, write $A u = S_1 [A u / S_1] + R_1$ with $R_1 \in \V_{\deg S_1}$; then $S_1 b - A u = S_1 B - R_1$ is nonzero (if $B \ne 0$ then $\deg(S_1 B) \ge \deg S_1 > \deg R_1$, while if $B = 0$ and $A \ne 0$ then $S_1 \nmid A u$ because $(S_1, u) = 1$ and $\deg A < \deg S_1$).
Since $(b, u)$ divides $S_1 b - A u$, we deduce that
\begin{equation*}
  \deg(b, u) \le \deg(S_1 B - R_1) < s + j_0 = o(n).
\end{equation*}

We complete the sum over $v \in \M_{U_2}$ modulo $u$.
Let $w(x) = \#\{v \in \M_{U_2} : v \equiv x \pmod u\}$ on $R/uR$ and expand $w(x) = \sum_{r \bmod u} \widehat{w}(r) \psi(r x / u)$.
If $U_2 \ge U_1$, then $w(x) = q^{U_2 - U_1}$ is constant, so only $r = 0$ survives and $\sum_{r \bmod u} |\widehat{w}(r)| = q^{U_2 - U_1}$.
If $U_2 < U_1$, then $\M_{U_2} = T^{U_2} + \V_{U_2}$ embeds as an affine $\F_q$-subspace of $R/uR$ of size $q^{U_2}$; its Fourier transform is supported on the annihilator $\V_{U_2}^\perp$ of size $q^{U_1 - U_2}$ with constant modulus $q^{U_2} / q^{U_1}$, so $\sum_{r \bmod u} |\widehat{w}(r)| = 1$.
In both cases, $\sum_{r \bmod u} |\widehat{w}(r)| = q^{(U_2 - U_1)_+}$.
Applying Lemma~\ref{p1:lem:kl-fourth} to each $\kl_u(r, -b H)$ and noting that
\begin{equation*}
  |(r, -b H, u)|^{1/4} \le |(b H, u)|^{1/4} \le |(b, u)|^{1/4} |(H, u)|^{1/4}
\end{equation*}
with $|(b, u)|^{1/4} \le q^{(s + j_0)/4} = q^{o(n)}$ absorbed into $q^{o(n)}$, we bound every nonzero frequency $(A, B) \ne (0, 0)$ for fixed $u$ by
\begin{equation*}
  q^{(U_2 - U_1)_+ + 3 U_1 / 4 + o(n)} |(H, u)|^{1/4}.
\end{equation*}
Summing over $u \in \M_{U_1}$ gives
\begin{equation*}
  \sum_{u \in \M_{U_1}} |(H, u)|^{1/4}
  \le \sum_{d \mid H} |d|^{1/4} \frac{q^{U_1}}{|d|}
  \le q^{U_1} \tau(H) = q^{U_1 + o(n)}.
\end{equation*}
Since $U_1 \gg_c n$ and $U_2 \ge U_1 - o(n)$, we have $(U_2 - U_1)_+ + 7 U_1 / 4 = U_1 + U_2 - U_1 / 4 + o(n)$ in both regimes $U_2 \ge U_1$ and $U_2 < U_1$.
Averaging over $(A, B) \ne (0, 0)$ (at most $q^{s + j_0} = q^{o(n)}$ pairs) therefore contributes at most $O_{q, c}(q^{U_1 + U_2 - c_0 n})$ for $c_0 > 0$ depending only on $c$.

It remains to evaluate the zero frequency $(A, B) = (0, 0)$, which equals
\begin{equation*}
  \frac{q^{-j_0}}{|S_1|} \sum_{\substack{u \in \M_{U_1} \\ S_2 \mid u,\ (S_1, u) = 1}}
  \sum_{\substack{v \in \M_{U_2} \\ (u, v) = 1}} 1.
\end{equation*}
Because $S_2 \mid u$ and $(S_1, u) = 1$, the condition $(u, v) = 1$ is equivalent to $(S_2, v) = 1$ together with $(u, v)$ having no prime factor outside $S_0$.
Write $\mathbf{1}_{(u, v) = 1} = \mathbf{1}_{(S_2, v) = 1} \sum_{d \mid (u, v),\ (d, S_0) = 1} \mu(d)$, and truncate $d$ to $\deg d \le D_{\mathrm{cut}} := \min(U_1, U_2) - s$.
The tail $\deg d > D_{\mathrm{cut}}$ is bounded by $\sum_{D_{\mathrm{cut}} < j \le \min(U_1, U_2)} q^j q^{U_1 + U_2 - 2j} \ll q^{U_1 + U_2 + s - \min(U_1, U_2)} = O(q^{U_1 + U_2 - c_0 n})$.
For $\deg d \le D_{\mathrm{cut}}$ with $(d, S_0) = 1$, we have $\deg(d S_0) \le \min(U_1, U_2)$, so the counts over $u \in \M_{U_1}$ and $v \in \M_{U_2}$ are exact:
\begin{equation*}
  \frac{q^{U_1}}{|d| |S_2|} \prod_{P \mid S_1} (1 - |P|^{-1})
  \cdot \frac{q^{U_2}}{|d|} \prod_{P \mid S_2} (1 - |P|^{-1}).
\end{equation*}
Extending $\sum_{(d, S_0) = 1,\ \deg d \le D_{\mathrm{cut}}} \mu(d)/|d|^2$ to all $(d, S_0) = 1$ incurs the same $O(q^{U_1 + U_2 - c_0 n})$ error and produces
\begin{equation*}
  \sum_{(d, S_0) = 1} \frac{\mu(d)}{|d|^2} = \prod_{P \nmid S_0} (1 - |P|^{-2})
  = (1 - q^{-1}) \prod_{P \mid S_0} (1 - |P|^{-2})^{-1}.
\end{equation*}
Multiplying by $q^{U_1 + U_2 - j_0} / (|S_1| |S_2|)$ and the local factors $\prod_{P \mid S_0} (1 - |P|^{-1})$ yields~\eqref{p1:eq:root-count}, since $|P|^{-1}(1 - |P|^{-1})/(1 - |P|^{-2}) = (|P| + 1)^{-1}$.
\end{proof}

We now pass from the trace of $\mathbf{A}^{2 R_0}$ and the bad-state edges of $\mathbf{K}$ to a purely local random-line model.
Fix $\rho \in \Tball$, consider all relatively primitive vectors $z \in R^2$ satisfying~\eqref{p1:eq:block-coords}, and let $(\ell_P)_{P \in \bigcup_i \mathcal{B}_i}$ be independent uniform random lines in $\mathbb{P}^1(R/P)$.
Let $A$ denote the local good-state matrix (defined by~\eqref{p1:eq:K-def} with quotient $\det(z, z')/D$ and Definition~\ref{p1:def:good-state}, before imposing line matching), let $\Pi_\ell$ be the diagonal projection onto states $(z, \mathbf{G})$ satisfying $[z]_P = \ell_P$ for every $P \in \bigcup_{i=1}^K G_i$, and put $A_\ell = \Pi_\ell A \Pi_\ell$.
Writing $e_1 = (1, 0)^t$, define the local moment
\begin{equation}\label{p1:eq:M-rho-def}
  \mathcal{M}(\rho) = C_*^2 \sum_{\mathbf{G}} \E_\ell \bigl((A_\ell^{2 R_0})_{(e_1, \mathbf{G}), (e_1, \mathbf{G})}\bigr),
\end{equation}
where the sum runs over all lists $\mathbf{G}$ with $\deg P_{\mathbf{G}} = s_0$.

\begin{proposition}[Reduction to the random-line model]\label{p1:prop:trace-reduction}
Assume $1 \le K \le C \log n / \log\log n$ and $A_0 \le C \log n / \log\log n$ for a fixed constant $C > 0$.
Then there exists $c_1 = c_1(c) > 0$ such that
\begin{equation}\label{p1:eq:trace-to-M}
  C_*^2 \operatorname{tr}(\mathbf{A}^{2 R_0})
  \le q^{U_1 + U_2} \left((1 - q^{-1}) \int_{\Tball} \mathcal{M}(\rho)\, d\rho + O_{q, c}(q^{-c_1 n})\right),
\end{equation}
where $d\rho$ is probability Haar measure on $\Tball$.
Furthermore, the contribution of all edges of $\mathbf{K}$ having at least one bad endpoint obeys
\begin{equation}\label{p1:eq:bad-edges}
  C_*^2 \sum_{\substack{u_*, v_* \in \Omega_d \\ \text{at least one bad}}} |\mathbf{K}(u_*, v_*)|
  \ll_{q, c} q^{U_1 + U_2} \bigl((1 + \#\mathfrak{M}) q^{-w_0 / 3} + q^{-c_1 n}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{p1:lem:jensen-compress}, $\operatorname{tr}(\mathbf{A}^{2 R_0}) \le \operatorname{tr}(P_0 \widetilde{\mathbf{A}}^{2 R_0} P_0)$.
For each primitive root $(P, \mathbf{G}) \in \Omega_d$, express the block containing $P$ in coordinates relative to $P$ itself, so that $P$ sits at $e_1 = (1, 0)^t$ and $\rho = c_P / u$.
Expand the diagonal entry $(\widetilde{\mathbf{A}}^{2 R_0})_{(e_1, \mathbf{G}), (e_1, \mathbf{G})}$ into closed walks of length $2 R_0$ starting and ending at $(e_1, \mathbf{G})$.
Every closed walk visits at most $K(J + 1 + 2 R_0)$ distinct segment primes, so their squarefree product $S_0$ has degree
\begin{equation*}
  s = \deg S_0 \le K(J + 1 + 2 R_0) n^{1/2 - \delta} \ll K n^{1 - \delta} = o(n).
\end{equation*}
If two steps of a walk require two different lines $[z]_P \ne [z']_P$ at the same prime $P$, that walk vanishes in both $\widetilde{\mathbf{A}}^{2 R_0}$ and $A_\ell^{2 R_0}$; otherwise the walk imposes a single prescribed line $\ell_P \in \mathbb{P}^1(R/P)$ for each $P \mid S_0$.

To determine how many digits of $\rho$ are read along a walk, note first that the positions $z$ are determined by $z_2 \in \V_{s_0}$ and $z_1 = 1 - [\rho z_2]$, which depends only on the first $s_0$ digits of $\rho$.
If $\rho, \rho' \in \Tball$ share their first $s_0$ digits, then for every position $z$ and complement $w_z$ with $\det(z, w_z) = 1$,
\begin{equation*}
  \frac{\tau_{\rho'}(w_z)}{\tau_{\rho'}(z)} - \frac{\tau_\rho(w_z)}{\tau_\rho(z)}
  = \frac{\rho' - \rho}{\tau_{\rho'}(z) \tau_\rho(z)}.
\end{equation*}
Since $|\tau_\rho(z)| = |\tau_{\rho'}(z)| = 1$, the difference has norm $|\rho' - \rho|$.
In Definition~\ref{p1:def:good-state}, the polynomials multiplying $r_z$ have degree at most $d + K n^{1/2 - \delta}$ (where $d = s_0 - y$), while the thresholds in~(i) and~(ii) are $q^{-\lfloor 7y/10 \rfloor}$ and $q^{-w_{i_*}}$ (with $w_{i_*} \le n^{1/2 - \delta}$), so fixing the first $j_0 = s_0 + (K + 2) n^{1/2 - \delta} = O(K n^{1/2 - \delta/2}) = o(n)$ digits of $\rho$ simultaneously fixes all positions and all good-state indicators along the entire walk.
Hence $s + j_0 = o(n)$ and Proposition~\ref{p1:prop:root-equidist} applies to every individual walk and prefix.

Moreover, enumerating all $q^{j_0}$ prefixes of $\rho$, all initial lists $\mathbf{G}$ (at most $q^{K(J+1) n^{1/2 - \delta}}$), and at each of the $2 R_0$ steps all choices of dropped primes ($(J+1)^K$), new primes ($q^{K n^{1/2 - \delta}}$), and next position $z_2 \in \V_{s_0}$ ($q^{s_0}$), together with $C_*^2 = q^{O(K J \log n)}$ and step weights at most $2$, yields a total absolute combinatorial weight whose base-$q$ logarithm is at most
\begin{equation*}
  O\bigl(j_0 + K J n^{1/2 - \delta} + R_0(K n^{1/2 - \delta} + s_0 + K \log n)\bigr)
  = O(K n^{1 - \delta/2}) = o(n).
\end{equation*}
Thus the equidistribution error $O(q^{U_1 + U_2 - c_0 n})$ from Proposition~\ref{p1:prop:root-equidist} may be summed termwise over all walks and prefixes, leaving $O(q^{U_1 + U_2 - c_1 n})$ with $c_1 = c_0 / 2$ and proving~\eqref{p1:eq:trace-to-M}.

For~\eqref{p1:eq:bad-edges}, symmetry of $\mathbf{K}$ allows us to restrict to edges where the first endpoint $u_* = (P, \mathbf{G})$ is bad, and taking absolute values allows us to relax the second endpoint $v_* = (Q, \mathbf{G}')$ to relative primitivity.
Applying Proposition~\ref{p1:prop:root-equidist} to each length-$1$ walk (which uses $s + j_0 = O(K n^{1/2 - \delta/2}) = o(n)$ and combinatorial log-weight $o(n)$) replaces the root count by the independent random-line model plus $O(q^{U_1 + U_2 - c_1 n})$.
In the independent model, the root list $\mathbf{G}$ carries probability $\prod_{P_0 \in \mathbf{G}} (|P_0| + 1)^{-1}$, whose sum against $C_*^2$ is at most $1$.
Given $\mathbf{G}$, the average over deleted primes is paid by $(J + 1)^{-K}$; shared primes automatically agree on their lines because $D \mid \det(z, z')$ with $z, z'$ primitive; and each newly inserted prime $P_0 \in \mathcal{B}_i$ carries weight $(v_i(|P_0| + 1))^{-1}$, which sums to at most $1$ per segment.
Given both lists, the original term in $\Psi$ permits at most one position $z_2$ (fixing $\det(e_1, z') = D(b - a)$), while the comparison term permits at most $Y$ values of $z_2$ each weighted by at most $\#\mathfrak{M}/Y$.
Finally, Lemma~\ref{p1:lem:good-prob} bounds the probability that the root $(e_1, \mathbf{G})$ is bad by $q^{-w_0/3}$, establishing~\eqref{p1:eq:bad-edges}.
\end{proof}

\section{Local random-line moments and proof of Theorem~\ref{thm:main-odd}}\label{p1:sec:local-moments}

\subsection{Tensor representation and Hankel rank reduction}\label{p1:subsec:tensor}

Fix $\rho \in \Tball$.
We follow the tensor decomposition strategy of~\cite[Sections~5--7]{Hughes2026} to bound $\mathcal{M}(\rho)$.
For each segment prime $P \in \bigcup_{i=1}^K \mathcal{B}_i$, let $\mathcal{L}_P = L^2(\mathbb{P}^1(R/P), \mathrm{unif})$, with constant unit vector $o_P$ and orthonormal line-basis vectors $e_\ell = (|P| + 1)^{1/2} \mathbf{1}_{\{\ell\}}$ ($\ell \in \mathbb{P}^1(R/P)$).
Setting $c_P = (|P| + 1)^{-1/2}$, we have $\langle o_P, e_\ell \rangle = c_P$.
At a local state $(z, \mathbf{G})$, fixing the tensor coordinates at all $P \in \bigcup_{i=1}^K G_i$ to $e_{[z]_P}$ and leaving all other coordinates free embeds the direct integral of the projected random-line spaces isometrically into the direct sum of free tensor spaces over $(z, \mathbf{G})$.

Under this identification, the operator $\mathcal{A}$ corresponding to $A_\ell$ maps a column state $(z', \mathbf{G}')$ to a row state $(z, \mathbf{G})$ (adjacent with $b_i \in G_i \setminus G_i'$, $a_i \in G_i' \setminus G_i$) by multiplying the scalar entry of $A$ by the tensor action that takes the inner product against $e_{[z]_{b_i}}$ in each coordinate $b_i$, inserts $e_{[z']_{a_i}}$ in each coordinate $a_i$, and acts as the identity on all remaining free coordinates (shared primes in $D$ automatically satisfy $[z]_P = [z']_P$ because $D \mid \det(z, z')$ and $z, z'$ are primitive).
At a root state $(e_1, \mathbf{G})$, projecting the global constant tensor yields $\prod_{P \in \mathbf{G}} c_P$ times the constant vector on the free coordinates; hence $\mathcal{M}(\rho)$ is the weighted sum of $\|\mathcal{A}^{R_0} u_{\mathbf{G}}\|^2$ over root lists $\mathbf{G}$ with weights $C_*^2 \prod_{P \in \mathbf{G}} c_P^2$, whose total weight is at most $1$.

Decompose each local space orthogonally as $\mathcal{L}_P = \C o_P \oplus \mathcal{L}_P^0$, where $\mathcal{L}_P^0 = \{o_P\}^\perp$ is the zero-mean subspace, with orthogonal projection $Q_P$ onto $\mathcal{L}_P^0$.
Each elementary tensor is indexed by the set $E$ of free coordinates lying in $\mathcal{L}_P^0$.
Starting from $E = \varnothing$, each application of $\mathcal{A}$ increases $\#E$ by at most $K$, so over $R_0$ steps only sectors with $\#E \le B := K R_0$ are visited.
Let a subscript $B$ denote compression on both sides to $\#E \le B$.
Inserting $I = P_{o_P} + Q_P$ in each coordinate $a_i$ (output) and $b_i$ (input) decomposes $\mathcal{A} = \sum_{S, I' \subset \{1, \dots, K\}} \mathcal{A}_{S, I'}$, where $S$ records the indices $i$ for which the output coordinate $a_i$ is projected to $\mathcal{L}_{a_i}^0$ and $I'$ records the indices $i$ for which the input coordinate $b_i$ comes from $\mathcal{L}_{b_i}^0$.
By the triangle inequality,
\begin{equation}\label{p1:eq:M-triangle}
  \mathcal{M}(\rho)^{1/(2 R_0)} \le \sum_{S, I' \subset \{1, \dots, K\}} \|(\mathcal{A}_{S, I'})_B\|_{\mathrm{op}}.
\end{equation}

We next establish two geometric lemmas for the local lattice blocks and Hankel bilinear forms.

\begin{lemma}[Ultrametric lattice box]\label{p1:lem:lattice-box}
Fix a squarefree product $D$ of degree $d$ and prescribed lines $\ell_P$ for each $P \mid D$.
Suppose there exists a good state $z_*$ having $D$ as a deleted-prime product and satisfying $[z_*]_P = \ell_P$ for all $P \mid D$.
Then every relatively primitive $z$ satisfying~\eqref{p1:eq:block-coords} and $[z]_P = \ell_P$ for all $P \mid D$ lies in a linear image $z = B_D x$ with
\begin{equation}\label{p1:eq:lattice-box}
  x \in \V_{l_1} \times \V_{l_2}, \qquad
  l_1 + l_2 = y + 1, \qquad
  \min(l_1, l_2) \ge y/5 - O(1), \qquad
  \det B_D = D.
\end{equation}
In particular, $\det(z, z') / D = \det(x, x') \in \V_y$ for all $x, x' \in \V_{l_1} \times \V_{l_2}$.
\end{lemma}

\begin{proof}
Let $w = w_{z_*}$ satisfy $\det(z_*, w) = 1$, and write $z = h_1 z_* + m w$ with $h_1, m \in R$.
Then $m = \det(z_*, z) = \tau(z_*) z_2 - \tau(z) (z_*)_2$ has degree strictly less than $s_0 = d + y$, and $D \mid m$ because $[z]_P = [z_*]_P = \ell_P$ for all $P \mid D$.
Hence $m = l D$ with $l \in \V_y$.
Furthermore, $\tau(z)/\tau(z_*) = h_1 + l \alpha \in 1 + \Tball$, where $\alpha = D \tau(w) / \tau(z_*)$, so every such $(h_1, l)$ lies in the relaxed convex body
\begin{equation*}
  \max\bigl(|T^{-y} l|,\, |T^{-1}(h_1 + l \alpha)|\bigr) < 1.
\end{equation*}
Consider the $R$-lattice $\Lambda \subset K_\infty^2$ generated by the columns of $\begin{pmatrix} 0 & T^{-y} \\ T^{-1} & T^{-1} \alpha \end{pmatrix}$, which has determinant norm $q^{-y - 1}$.
Repeatedly subtracting a monomial multiple of the shorter basis vector from the longer one to cancel linearly dependent leading coefficient vectors reduces the sum of log-norms at each step (bounded below by $\log|\det \Lambda|$) and therefore terminates in a reduced $R$-basis $\{v_1, v_2\}$ whose leading coefficient vectors are linearly independent over $\F_q$.
For such a reduced basis, $|c_1 v_1 + c_2 v_2|_\infty = \max(|c_1| |v_1|_\infty, |c_2| |v_2|_\infty)$ for all $c_1, c_2 \in R$, and $|v_1|_\infty |v_2|_\infty = q^{-y - 1}$.

We bound the shortest nonzero vector of $\Lambda$ from below.
If $l = 0$ and $h_1 \ne 0$, then $|T^{-1} h_1| \ge q^{-1}$.
If $\deg l \ge \lceil y/5 \rceil$, then $|T^{-y} l| \ge q^{-4y/5}$.
If $0 \ne l \in \V_{\lceil y/5 \rceil}$, then writing $\alpha = D[\tau(w)/\tau(z_*)] + D r_{z_*}$ shows that $|T^{-1}(h_1 + l \alpha)| \ge q^{-1} \|l D r_{z_*}\| > q^{-1 - \lfloor 7y/10 \rfloor}$ by condition~(i) of Definition~\ref{p1:def:good-state} at the good state $z_*$.
Hence every nonzero vector of $\Lambda$ has norm at least $q^{-4y/5 - 1}$, so both $|v_1|_\infty, |v_2|_\infty$ lie in $[q^{-4y/5 - 1}, q^{-y/5}]$.
Setting $q^{-l_j} = |v_j|_\infty$ (shifted by $O(1)$ to match strict inequality $< 1$) gives $l_1 + l_2 = y + 1$ and $\min(l_1, l_2) \ge y/5 - O(1)$.
Writing $B_D$ for the change-of-basis matrix from the reduced coordinates $x = (x_1, x_2) \in \V_{l_1} \times \V_{l_2}$ back to $z = h_1 z_* + l D w$ (scaling one column by a unit in $\F_q^\times$ if needed) gives $\det B_D = D$.
Finally, for all $x, x' \in \V_{l_1} \times \V_{l_2}$, $\deg(x_1 x_2' - x_2 x_1') \le (l_1 - 1) + (l_2 - 1) = y - 1$, so $\det(x, x') \in \V_y$.
\end{proof}

\begin{lemma}[Hankel rank criterion]\label{p1:lem:hankel}
For $\xi \in \V_y^\vee$ and $1 \le i \le y$, let $d_i$ denote the $\F_q$-rank of the bilinear form $(u, w) \mapsto [T^{-1}](\xi u w)$ on $\V_i \times \V_{y + 1 - i}$.
If $l_1 + l_2 = y + 1$ with $\min(l_1, l_2) > L$ and $\xi \notin \mathfrak{M}$, then
\begin{equation}\label{p1:eq:hankel-rank}
  d_{l_1} > L.
\end{equation}
\end{lemma}

\begin{proof}
By symmetry of multiplication, $d_i = d_{y + 1 - i}$.
Let $K_i \subset \V_i$ be the left kernel of $(u, w) \mapsto [T^{-1}](\xi u w)$ on $\V_i \times \V_{y + 1 - i}$, so $\dim_{\F_q} K_i = i - d_i$.
If $d_i < i$, then $K_i \ne \{0\}$, and for every $u \in K_i$ both $u$ and $T u$ lie in $K_{i+1}$ (since $(T u) \V_{y - i} = u (T \V_{y - i}) \subset u \V_{y + 1 - i}$).
Hence $K_{i+1} \supset K_i + T K_i$; because the polynomial of largest degree in $K_i$ maps to a polynomial of strictly larger degree under multiplication by $T$, we have $\dim_{\F_q}(K_i + T K_i) \ge \dim_{\F_q} K_i + 1$, and therefore $d_{i+1} = (i + 1) - \dim_{\F_q} K_{i+1} \le i - \dim_{\F_q} K_i = d_i$.
By induction, once $d_i < i$, the sequence $d_j$ is non-increasing for all $j \ge i$.

Suppose for contradiction that $d_{l_1} \le L$.
Since $l_1 > L$, we have $d_{l_1} < l_1$, so $d_j \le L$ for all $j \ge l_1$; in particular, $d_{y - L} \le L$ because $y - L = (l_1 + l_2 - 1) - L \ge l_1$.
By symmetry, $d_{L + 1} = d_{y - L} \le L < L + 1$, so $K_{L + 1} \ne \{0\}$.
Pick a nonzero monic polynomial $f_1 \in K_{L + 1}$, so $\deg f_1 \le L$ and $[T^{-1}](\xi f_1 u) = 0$ for all $u \in \V_{y - L}$.
Taking $u = T^r$ ($0 \le r < y - L$) shows that the first $y - L$ Laurent coefficients of $\{f_1 \xi\}$ vanish.
Writing $c_1 = [f_1 \xi] \in \V_{\deg f_1}$, we obtain $f_1 \xi = c_1 + \tilde{\eta}$ with $\tilde{\eta} \in T^{-(y - L + 1)}\F_q[[T^{-1}]]$, hence $\xi = c_1/f_1 + \tilde{\eta}/f_1$ agrees with the proper fraction $c_1 / f_1$ in its first $y - L$ digits.
Thus $\xi \in \mathfrak{M}$, a contradiction.
\end{proof}

\subsection{Bounding the local random-line moment}\label{p1:subsec:local-bound}

We now bound each operator norm $\|(\mathcal{A}_{S, I'})_B\|_{\mathrm{op}}$ in~\eqref{p1:eq:M-triangle}, tracking the $K$-dependence explicitly so that the resulting bound applies directly in both Section~\ref{p1:sec:local-moments} (fixed $K$) and Section~\ref{p1:sec:kh} ($K = O(\log n / \log\log n)$).

\begin{lemma}[Constant sector]\label{p1:lem:const-sector}
Assume $1 \le K \le C \log n / \log\log n$, $C_2 \ge 3$, and $L < y/5 - O(1)$.
Then for sufficiently large $n$,
\begin{equation}\label{p1:eq:const-sector}
  \|(\mathcal{A}_{\varnothing, \varnothing})_B\|_{\mathrm{op}}
  \le q^{-L} + K (1 + \#\mathfrak{M}) q^{-w_0}.
\end{equation}
\end{lemma}

\begin{proof}
When $S = I' = \varnothing$, the set $E$ of zero-mean coordinates is preserved and the operator acts as the identity on $\bigotimes_{P \in E} \mathcal{L}_P^0$.
Thus it suffices to bound the scalar compression on states with $\mathbf{G}$ disjoint from a fixed $E$.
Define $m(a) = \prod_{i=1}^K (v_i(|a_i| + 1))^{-1}$ for $a = \prod_{i=1}^K a_i \in \mathcal{A}_{I, y}$.
Since $\langle o_P, e_\ell \rangle = c_P = (|P| + 1)^{-1/2}$, the scalar entry of $\mathcal{A}_{\varnothing, \varnothing}$ from $(z', \mathbf{G}')$ to $(z, \mathbf{G})$ is
\begin{equation*}
  (J + 1)^{-K} \sqrt{m(a) m(b)}\, \mathbf{1}_{\mathrm{good}}(z, \mathbf{G}) \mathbf{1}_{\mathrm{good}}(z', \mathbf{G}')\, \Psi\bigl(\det(z, z')/D;\, a, b\bigr).
\end{equation*}
Lift each unordered $(J + 1)$-element list $G_i$ to all $(J + 1)!$ ordered lists by an isometry of factor $((J+1)!)^{-K/2}$.
In the lifted space, the operator that keeps the first $J$ ordered primes in each segment fixed and replaces only the $(J + 1)$-st prime $a_i$ by $b_i$ (omitting the $(J + 1)^{-K}$ factor) projects back to $\mathcal{A}_{\varnothing, \varnothing}$, because the shared $J$-element sets admit $(J!)^K$ identical orderings.
It therefore suffices to fix the first $J$ ordered primes in each segment (hence fixing $D$) and further decompose into orthogonal blocks according to the shared lines $[z]_P = \ell_P$ for $P \mid D$.

First relax the condition $a_i \ne b_i$ for all $i = 1, \dots, K$, retaining only that $a_i$ and $b_i$ avoid the fixed $J$ primes in segment $i$.
To bound the difference where $a_{i_0} = b_{i_0}$ for some $i_0 \in \{1, \dots, K\}$, apply Schur's test with row weight $\sqrt{m(b)}$ and column weight $\sqrt{m(a)}$.
For a fixed row $(z, b)$ and fixed $i_0$, summing $m(a) |\Psi|$ over $(z', a)$ with $a_{i_0} = b_{i_0}$ fixes $a_{i_0}$ (contributing $(v_{i_0}(|b_{i_0}| + 1))^{-1} \le q^{-w_0}$ since $v_{i_0} \ge 1$) while the remaining $a_i$ sum to $\prod_{i \ne i_0} \sum_{P \in \mathcal{B}_i} (v_i(|P| + 1))^{-1} \le 1$.
For any fixed $(z, a, b)$ and fixed determinant $t = \det(z, z')/D$, there is at most one solution $z'$: the difference of two solutions would be an $R$-multiple $\lambda z$ of the primitive vector $z$, forcing $|\lambda| = |\lambda \tau(z)| = |\tau(z') - \tau(z'')| < 1$ and hence $\lambda = 0$.
Thus the original term in $\Psi$ gives at most $1$ solution $z'$, while the comparison term gives at most $Y$ values of $t$ each weighted by at most $\#\mathfrak{M}/Y$.
Summing over $i_0 = 1, \dots, K$ bounds the relaxation difference in operator norm by $K(1 + \#\mathfrak{M}) q^{-w_0}$.

For the relaxed block, we may assume it contains at least one good point $z_*$ (otherwise the block vanishes).
Since $Y m(a) = \prod_{i=1}^K \frac{|a_i|}{v_i(|a_i| + 1)} \le V_I^{-1} \le 1$ (as $v_i \ge 1$ for $C_2 \ge 3$), we have $\sqrt{m(a) m(b)} \le Y^{-1}$.
Restricting to good states and valid lists is a diagonal contraction on both sides, so by Lemma~\ref{p1:lem:lattice-box} the operator norm is at most that of the kernel
\begin{equation*}
  Y^{-1} \Psi\bigl(\det(x, x');\, a, b\bigr)
\end{equation*}
on $(\V_{l_1} \times \V_{l_2} \times \M_y) \times (\V_{l_1} \times \V_{l_2} \times \M_y)$.
Performing the unitary Fourier transform in $a - T^y, b - T^y \in \V_y$ diagonalizes the kernel by~\eqref{p1:eq:W-Psi} into blocks $Y^{-1} \psi(\xi \det(x, x'))$ indexed by $\xi \in \V_y^\vee \setminus \mathfrak{M}$.
Fix $\xi \notin \mathfrak{M}$, write $x = (x_1, x_2)$ and $x' = (x_1', x_2')$, and let $M_{x_1, x_2'} = \psi(\xi x_1 x_2')$ on $\V_{l_1} \times \V_{l_2}$.
After swapping the column indices $(x_1', x_2') \mapsto (x_2', x_1')$, the matrix $\psi(\xi \det(x, x')) = \psi(\xi x_1 x_2') \overline{\psi(\xi x_1' x_2)}$ is the tensor product $M \otimes M^*$.
The Gram matrix $(M M^*)_{u_1, u_2} = \sum_{w \in \V_{l_2}} \psi(\xi(u_1 - u_2) w)$ equals $q^{l_2}$ when $u_1 - u_2$ lies in the left kernel $K_{l_1}$ of $(u, w) \mapsto [T^{-1}](\xi u w)$ (of $\F_q$-dimension $l_1 - r$, where $r = d_{l_1}$) and $0$ otherwise, because $\Tr_{\F_q/\F_p}$ is a nonzero $\F_p$-linear functional on $\F_q$.
Hence $M M^*$ has nonzero eigenvalue $q^{l_2} \cdot q^{l_1 - r} = q^{l_1 + l_2 - r}$, so $\|M\|_{\mathrm{op}}^2 = q^{l_1 + l_2 - r} = q^{y + 1 - r}$.
Dividing by $Y = q^y$ gives $\|Y^{-1} M \otimes M^*\|_{\mathrm{op}} = q^{1 - r} \le q^{-L}$ by Lemma~\ref{p1:lem:hankel}, completing the proof of~\eqref{p1:eq:const-sector}.
\end{proof}

\begin{lemma}[Non-constant sectors]\label{p1:lem:nonconst-sector}
Assume $2 \le K \le C \log n / \log\log n$ and $C_2 \ge 3$, and let $(S, I') \ne (\varnothing, \varnothing)$.
Then for sufficiently large $n$,
\begin{equation}\label{p1:eq:nonconst-sector}
  \|(\mathcal{A}_{S, I'})_B\|_{\mathrm{op}}
  \le \sqrt{\frac{B}{(J + 1)^K}} + q B^{K/2} (1 + \#\mathfrak{M})\, q^{-w_0/8}.
\end{equation}
\end{lemma}

\begin{proof}
Since $\sum_{\ell \in \mathbb{P}^1(R/P)} Q_P e_\ell e_\ell^* Q_P = Q_P$, the map $e_\ell \mapsto Q_P e_\ell$ is a contraction on each coordinate $P$.
We may therefore lift $(\mathcal{A}_{S, I'})_B$ to the orthonormal basis indexed by tuples $(z, \mathbf{G}, E, (\lambda_P)_{P \in E})$ where $E$ is disjoint from $\mathbf{G}$, $\#E \le B$, and $\lambda_P \in \mathbb{P}^1(R/P)$, and bound the lifted operator norm.
In the lifted basis, a nonzero transition from column $(z', \mathbf{G}', E', \lambda')$ to row $(z, \mathbf{G}, E, \lambda)$ requires
\begin{align*}
  b_i \in E' &\iff i \in I', & \lambda'_{b_i} &= [z]_{b_i} \quad (i \in I'),\\
  E &= (E' \setminus \{b_i : i \in I'\}) \cup \{a_i : i \in S\}, & \lambda_{a_i} &= [z']_{a_i} \quad (i \in S),
\end{align*}
with $\lambda_P = \lambda'_P$ on all unchanged coordinates $P \in E \cap E'$.
Its scalar entry equals the entry of $A$ multiplied by $\prod_{i \notin I'} c_{b_i} \prod_{i \notin S} c_{a_i}$.

We apply Schur's test with positive weight $g(z, \mathbf{G}, E, \lambda) = \prod_{P \in \mathbf{G} \cup E} c_P$, separating the original term $\mathbf{1}_{t = b - a}$ and the comparison term $-W(t - b + a)$ in $\Psi$.
For a fixed column $(z', \mathbf{G}', E', \lambda')$, multiplying the modulus of an entry by $g_{\mathrm{row}} / g_{\mathrm{col}}$ gives
\begin{equation}\label{p1:eq:schur-entry}
  |\Psi| (J + 1)^{-K} \prod_{i \in I'} v_i^{-1} \prod_{i \notin I'} \bigl(v_i(|b_i| + 1)\bigr)^{-1}
  \le |\Psi| (J + 1)^{-K} \prod_{i \notin I'} \bigl(v_i(|b_i| + 1)\bigr)^{-1},
\end{equation}
because $v_i \ge 1$ for $C_2 \ge 3$.
Once the deleted primes $a_i \in G_i'$, the inserted primes $b_i$, and the position $z$ are chosen, all remaining row data $(E, \lambda)$ are uniquely determined.

We estimate the fixed-column sum of~\eqref{p1:eq:schur-entry} for the original term.
If $I' = \varnothing$, then summing over the $(J + 1)^K$ choices of deleted primes cancels $(J + 1)^{-K}$, summing over $b_i \in \mathcal{B}_i$ gives at most $1$ per segment, and fixing $a, b$ uniquely determines $z$ from $\det(z', z) = D(a - b)$; hence the column sum is at most $1$.
Suppose now that $I' \ne \varnothing$, and set $i_* = \max I'$.
Fix $T_f = \prod_{i \notin I'} b_i$ and $p_* = b_{i_*} \in E'$ (at most $B$ choices).
Write $P' = P_{\mathbf{G}'}$ and $Z_1 = \prod_{i \in I' \setminus \{i_*\}} b_i$, so that
\begin{equation*}
  j' := \det(z', z) = P' - D p_* Z_1 T_f \equiv P' \not\equiv 0 \pmod{p_*}
\end{equation*}
because $p_* \in E'$ is disjoint from $\mathbf{G}'$.
Expanding $z = h_1 z' + j' w_{z'}$ in the $R$-basis $\{z', w_{z'}\}$, the lifted line condition $[z]_{p_*} = \lambda'_{p_*}$ either admits no solution or uniquely determines $h_1 \bmod p_*$ independently of $D$ and $Z_1$ (since $j' \equiv P' \not\equiv 0 \pmod{p_*}$ is fixed).
If two valid rows for the same $T_f$ and $p_*$ had $D Z_1 \ne D' Z_1'$, then their coordinates $h_1, h_1'$ would satisfy $p_* \mid (h_1 - h_1')$, while subtracting $\tau(z)/\tau(z') = h_1 + j' \tau(w_{z'})/\tau(z') \in 1 + \Tball$ for the two rows and dividing by $p_*$ would yield
\begin{equation*}
  \|(D Z_1 - D' Z_1') T_f r_{z'}\| < |p_*|^{-1} \le q^{-w_{i_*}}.
\end{equation*}
Because $(z', \mathbf{G}')$ is good, condition~(ii) of Definition~\ref{p1:def:good-state} forces $T_f$ into the exceptional set of probability at most $q^{-w_{i_*}/4}$.
For every non-exceptional $T_f$, the product $D Z_1$ is therefore uniquely determined; since $D$ is built from $\mathbf{G}'$ and $Z_1$ from the disjoint set $E'$, unique factorization recovers $D, Z_1, a, b$, and hence $z$.
Thus non-exceptional $T_f$ contribute at most $B (J + 1)^{-K}$, while exceptional $T_f$ (allowing all $(J + 1)^K$ choices of $D$ and at most $B^K$ choices of $\{b_i : i \in I'\} \subset E'$) contribute at most $B^K q^{-w_0/4}$.
In total, for $I' \ne \varnothing$, the fixed-column sum of the original term is at most $B (J + 1)^{-K} + B^K q^{-w_0/4}$.

Next we estimate the fixed-column sum of~\eqref{p1:eq:schur-entry} for the comparison term.
If $I' = \varnothing$, each choice of $a, b$ admits at most $Y$ values of $t \in \V_y$ (each giving at most one $z$), multiplied by $|W| \le \#\mathfrak{M}/Y$, giving at most $\#\mathfrak{M}$.
If $I' \ne \varnothing$, fix the deleted primes (cancelling $(J + 1)^{-K}$), the primes $b_i \in E'$ for $i \in I'$ (at most $B^K$ choices), and $T_f$ (weight summing to at most $1$).
Using the good column state $z'$ as the base point $z_*$ in Lemma~\ref{p1:lem:lattice-box}, every valid $z$ lies in the box $z = B_D x$ with $x \in \V_{l_1} \times \V_{l_2}$, $l_1 + l_2 = y + 1$, $\min(l_1, l_2) \ge y/5 - O(1)$, and $\det B_D = D$.
Since $p_* \in E'$ is disjoint from $\mathbf{G}'$, we have $p_* \nmid D = \det B_D$, so $[B_D x]_{p_*} = \lambda'_{p_*}$ pulls back to a nontrivial linear congruence modulo $p_*$ on $(x_1, x_2) \in \V_{l_1} \times \V_{l_2}$.
Fixing one coordinate restricts the other to a single residue class modulo $p_*$, leaving at most $q^{y + 1 - \min(\deg p_*, l_1, l_2)}$ valid positions $z$.
Multiplying by $|W| \le \#\mathfrak{M}/Y$ yields at most $q B^K \#\mathfrak{M}\, q^{-\min(w_0, y/5 - O(1))}$.

For the fixed-row sum, the identical computation applies with $(S, I')$ and $(a, b)$ interchanged.
Because $(S, I') \ne (\varnothing, \varnothing)$, at least one of $I'$ and $S$ is nonempty, and when $\mathcal{A}_{I, y} \ne \varnothing$ with $K \ge 2$ we have $y \ge w_1 + w_2 > 8 C_2 w_0 \ge 24 w_0$, so $\min(w_0, y/5 - O(1)) = w_0$ for large $n$.
Taking the geometric mean of the column and row bounds gives at most $\sqrt{B/(J + 1)^K} + B^{K/2} q^{-w_0/8}$ for the original term and at most $q^{1/2} B^{K/2} \#\mathfrak{M}\, q^{-w_0/2}$ for the comparison term, whose sum obeys~\eqref{p1:eq:nonconst-sector}.
\end{proof}

Combining~\eqref{p1:eq:M-triangle} with Lemmas~\ref{p1:lem:const-sector} and~\ref{p1:lem:nonconst-sector} (for $K \ge 2$ and $\mathcal{A}_{I, y} \ne \varnothing$, where $y \ge w_1 + w_2 > 8 C_2 w_0$ guarantees $L < y/5 - O(1)$ and $\min(w_0, y/5 - O(1)) = w_0$) immediately yields the local moment estimate.

\begin{proposition}[Local random-line moment bound]\label{p1:prop:local-moment}
Assume $2 \le K \le C \log n / \log\log n$, $A_0 \le C \log n / \log\log n$, $C_2 \ge 3$, and $\mathcal{A}_{I, y} \ne \varnothing$.
Then uniformly for every $\rho \in \Tball$ and all sufficiently large $n$,
\begin{equation}\label{p1:eq:local-moment}
  \mathcal{M}(\rho)^{1/(2 R_0)}
  \le q^{-L} + 4^K \sqrt{\frac{K R_0}{(J + 1)^K}}
  + 4^K q (K R_0)^{K/2} (1 + \#\mathfrak{M})\, q^{-w_0/8}.
\end{equation}
\end{proposition}

\subsection{Proof of Proposition~\ref{p1:prop:bilinear} and Theorem~\ref{thm:main-odd}}\label{p1:subsec:proof-main}

\begin{proof}[Proof of Proposition~\ref{p1:prop:bilinear}]
Given $D_* > 0$, $B_0 \ge 1$, and $0 < \delta < 1/8$, choose fixed parameters
\begin{equation*}
  E_* = 2 D_* + 4 B_0 + 5, \qquad
  A_0 = E_* + 3, \qquad
  K_0 = \left\lceil \frac{4(E_* + 2)}{\delta} \right\rceil + 2.
\end{equation*}
Fix any $K \ge K_0$.
Because $R_0 = \lceil n^{1/2} \rceil$ and $J + 1 > n^{\delta/2}$, we have $q^{-L} \le n^{-A_0} = n^{-E_* - 3}$ and
\begin{equation*}
  4^K \sqrt{\frac{K R_0}{(J + 1)^K}} \ll_K n^{1/4 - \delta K / 4} \ll_K n^{-E_* - 7/4},
\end{equation*}
while the final term of~\eqref{p1:eq:local-moment} is $O_{q, K, A_0}(n^{O_{K, A_0}(1)} q^{-n^\delta / 8})$.
Thus $\mathcal{M}(\rho)^{1/(2 R_0)} \le n^{-E_*}$ uniformly in $\rho \in \Tball$ for large $n$.
Since $2 R_0 E_* \log n = O(n^{1/2} \log n) = o(n)$, the exponential error $q^{-c_1 n}$ in~\eqref{p1:eq:trace-to-M} is absorbed into $n^{-2 R_0 E_*}$, yielding
\begin{equation}\label{p1:eq:trA-bound}
  C_*^2 \operatorname{tr}(\mathbf{A}^{2 R_0}) \ll_q q^{U_1 + U_2} n^{-2 R_0 E_*}.
\end{equation}

Write $\mathbf{A} = \bigoplus_i \mathbf{A}_i$ for the decomposition of $\mathbf{A}$ into slope-ball blocks $\mathcal{C}_i$, and let $e_i$ be the restriction of $e$ to $\mathcal{C}_i$.
On each block, $\|\mathbf{A}_i\|_{\mathrm{op}} \le (\operatorname{tr} \mathbf{A}_i^{2 R_0})^{1/(2 R_0)}$ and $\|e_i\|_*^2 \le n^{4 B_0} C_*^2 \#\mathcal{C}_i$.
Splitting $\|e_i\|_*^2 = (\|e_i\|_*^2)^{1 - 1/(2 R_0)} (\|e_i\|_*^2)^{1/(2 R_0)}$ and applying H\"older's inequality over $i$ gives
\begin{align*}
  |\langle \mathbf{A} e, e \rangle_*|
  &\le \sum_i \|e_i\|_*^2 \bigl(\operatorname{tr} \mathbf{A}_i^{2 R_0}\bigr)^{1/(2 R_0)} \\
  &\le \|e\|_*^{2 - 1/R_0} \left(n^{4 B_0} \Bigl(\max_i \#\mathcal{C}_i\Bigr) C_*^2 \operatorname{tr}(\mathbf{A}^{2 R_0})\right)^{1/(2 R_0)}.
\end{align*}
By~\eqref{p1:eq:block-size}, $(\max_i \#\mathcal{C}_i)^{1/(2 R_0)} \le q^{s_0 / (2 R_0)} (2n)^{K(J+1)/(2 R_0)} = q^{O(K n^{-\delta/2})} = O(1)$.
Combining this with~\eqref{p1:eq:state-norm},~\eqref{p1:eq:trA-bound}, and~\eqref{p1:eq:bad-edges} (noting $|\langle (\mathbf{K} - \mathbf{A}) e, e \rangle_*| \le n^{4 B_0} C_*^2 \sum_{\text{bad}} |\mathbf{K}|$) yields
\begin{equation*}
  |\langle \mathbf{K} e, e \rangle_*| \ll_{q, c, K} q^{U_1 + U_2} n^{4 B_0 - E_*}.
\end{equation*}
Multiplying by $q^{-d}$ (recall $U_1 + U_2 - d = n + y$) and summing over the at most $O_K(n)$ values of $d$ in Lemma~\ref{p1:lem:matrix-setup} gives
\begin{equation*}
  |Q - Q_{\mathrm{maj}}| \ll_{q, c, K} X_0 Y n^{4 B_0 + 1 - E_*}.
\end{equation*}
Combining this with Proposition~\ref{p1:prop:major-arcs} (with $A = E_*$) and Lemma~\ref{p1:lem:cauchy-det} gives
\begin{equation*}
  |\mathcal{T}|^2 \ll_{q, c, \delta, C_2, B_0, D_*, K} X_0^2 n^{4 B_0 + 1 - E_*} = X_0^2 n^{-2 D_* - 4},
\end{equation*}
establishing~\eqref{p1:eq:T-bound}.
\end{proof}

We now complete the proof of Theorem~\ref{thm:main-odd}.
For the first assertion (uniform shifted-prime and Goldbach-reflection cancellation), fix $\varepsilon > 0$.
Choose $0 < \delta < 1/8$ sufficiently small and an integer $C_2 \ge 3$ sufficiently large so that $\sigma = (1/2 - 2\delta)\frac{\log C_2}{\log(8 C_2)} > 1/2 - \varepsilon/2$.
Applying Proposition~\ref{p1:prop:bilinear} with $c = 1/9$, $B_0 = 1$, and $D_* = 10$ produces a fixed $K \ge K_0$ such that every bilinear sum~\eqref{p1:eq:T-def} in Proposition~\ref{p1:prop:vaughan-reduction} satisfies $|\mathcal{T}| \ll q^n n^{-10}$.
Proposition~\ref{p1:prop:vaughan-reduction} then gives
\begin{equation*}
  \sup_{\lambda_0, h} \frac{1}{\pi_q(n)} \left|\sum_{P \in \Pset_n} f(G(P))\right|
  \ll_{q, \varepsilon} n^{-\sigma + o(1)} \ll_{q, \varepsilon} n^{-1/2 + \varepsilon}.
\end{equation*}

To prove the second assertion of Theorem~\ref{thm:main-odd} (separate cancellation of the rough four- and five-prime layers), recall that for fixed $\kappa > 0$ and $j \in \{4, 5\}$,
\begin{equation*}
  T_j(\kappa) = \sum_{\substack{F \in \M_n \\ \mu^2(F) = 1,\ p^-(F) > \kappa n,\ \Omega(F) = j}} f(G(F)).
\end{equation*}

\begin{proposition}[Separate cancellation of rough four- and five-prime layers]\label{p1:prop:four-five}
For every fixed $\kappa > 0$, every $\varepsilon > 0$, and $j \in \{4, 5\}$,
\begin{equation}\label{p1:eq:T4-T5}
  |T_j(\kappa)| \ll_{q, \kappa, \varepsilon} \pi_q(n) n^{-1/2 + \varepsilon}.
\end{equation}
\end{proposition}

\begin{proof}
Choose $0 < \delta < 1/8$ and $C_2 \ge 3$ so that $\sigma > 1/2 - \varepsilon/2$.
Fix an ordered $j$-tuple of degrees $(m_1, \dots, m_j)$ satisfying $\kappa n < m_1 \le m_2 \le \dots \le m_j$ and $m_1 + \dots + m_j = n$.
Put $M = m_1 \in (\kappa n, n/j]$ and $N = n - M \ge (1 - 1/j)n \ge 3n/4$, so that $\kappa n < M \le N$.
Consider first the ordered $j$-tuples $(P_1, \dots, P_j) \in \Pset_{m_1} \times \dots \times \Pset_{m_j}$, allowing repeated primes.
Deleting tuples for which some $P_i$ divides $h$ removes at most $\kappa^{-1}$ primes in each degree $m_i$, incurring a relative error $O_{\kappa, j}(q^{-\kappa n})$ of $\prod_{i=1}^j \pi_q(m_i)$.

Define $\alpha_m = \mathbf{1}_{m \in \Pset_M,\ m \nmid h}$ and
\begin{equation*}
  \beta_0(k) = \#\bigl\{(P_2, \dots, P_j) \in \Pset_{m_2} \times \dots \times \Pset_{m_j} : P_2 \cdots P_j = k,\ (k, h) = 1\bigr\},
\end{equation*}
so that $0 \le \beta_0(k) \le (j - 1)!$ and both $\alpha, \beta_0$ are supported on $R_Z = 1$ for large $n$ (as $Z = \lfloor n^{3/5} \rfloor < \kappa n$).
Center $\beta_0$ against $R_Z$ by setting
\begin{equation*}
  c_N = \frac{\sum_{k \in \M_N} \beta_0(k)}{\sum_{k \in \M_N} R_Z(k)}, \qquad
  \beta(k) = \beta_0(k) - c_N R_Z(k).
\end{equation*}
By inclusion-exclusion and Lemma~\ref{p1:lem:rankin}, $\sum_{k \in \M_N} R_Z(k) = q^N \prod_{\deg P \le Z \text{ or } P \mid h}(1 - |P|^{-1}) + O_A(q^N n^{-A}) \asymp_q q^N / Z$, while $\sum_{k \in \M_N} \beta_0(k) \asymp_{q, \kappa, j} q^N n^{1 - j}$.
Hence $0 \le c_N \ll_{q, \kappa, j} Z n^{1 - j} \le 1$ (since $Z = \lfloor n^{3/5} \rfloor$ and $j \ge 4$), so $|\beta(k)| \ll_{q, \kappa, j} 1$.

We verify that $\beta$ obeys the character cancellation hypothesis~\eqref{p1:eq:char-cancel} on every mixed Hayes group $\mathcal{H}(D, \ell)$ with $\deg D + \ell \le 3n$, with implied constants depending only on $q, \kappa, j, A$ and not on the degree tuple $(m_1, \dots, m_j)$.
If $\chi = \chi_0$ is the principal character modulo $D$, then every prime dividing $D$ of degree at most $Z$ or dividing $h$ is already coprime to the support of $\beta$; the remaining at most $3n/Z$ primes dividing $D$ of degree exceeding $Z$ delete at most $O_{\kappa, j}(q^N q^{-\kappa n})$ from $\sum \beta_0$ and at most $O(q^N n q^{-Z})$ from $\sum R_Z$, while $\sum_{k \in \M_N} \beta(k) = 0$ identically, so $q^{-N} |\sum \beta \chi_0| \ll_{q, \kappa, j, A} n^{-A}$ uniformly in $(m_1, \dots, m_j)$.
If $\chi \in \widehat{\mathcal{H}}(D, \ell)$ is non-principal, then $\sum_{k \in \M_N} \beta_0(k) \chi(k) = \prod_{i=2}^j \sum_{P \in \Pset_{m_i},\ P \nmid h} \chi(P)$ has modulus at most $O_{q, \kappa, j}(n^{j - 1} q^{N/2})$ by Lemma~\ref{p1:lem:hayes-primes}.
For $c_N R_Z$, expand $R_Z(k) = \sum_{d \mid k} \mu(d) \mathbf{1}_{\mathrm{sm}(d)}$ truncated at $\deg d \le N/2$; the tail $\deg d > N/2$ is $O_q(q^N Z \exp(-N/(2Z)))$ by Lemma~\ref{p1:lem:rankin}, while for $\deg d \le N/2$ the bound~\eqref{p1:eq:L-coeff} gives $|\sum_{r \in \M_{N - \deg d}} \chi(r)| \ll_q q^{(N - \deg d)/2 + o(n)}$, summing to $q^{3N/4 + o(n)}$.
Multiplying by $c_N \ll_{q, \kappa, j} 1$ confirms~\eqref{p1:eq:char-cancel} for $\beta$ with constants depending only on $q, \kappa, j, A$ and not on $(m_1, \dots, m_j)$.

Applying Proposition~\ref{p1:prop:bilinear} with $c = \kappa$, $B_0 = 1$, and $D_* = j + 10$ gives a fixed $K \ge K_0$ such that, after factor extraction via Lemma~\ref{p1:lem:extract-id} (discarding the super-polynomially small square-exception layer),
\begin{equation}\label{p1:eq:centered-hit}
  \sum_{m \in \M_M,\ k \in \M_N} \alpha_m \beta_k\, f(G(mk)) \mathbf{1}_{r(G(mk)) \ge K}
  \ll_{q, \kappa, j, \varepsilon} q^n n^{-j - 5}.
\end{equation}

We now remove the missing-segment condition $r(G(mk)) < K$ separately for the original weights $\alpha_m \beta_0(k)$ and for the centering weights $c_N \alpha_m R_Z(k)$.
For $\alpha_m \beta_0(k)$, fix $P_1, \dots, P_{j-1}$ (none dividing $h$) and vary $P_j \in \Pset_{m_j}$ ($P_j \nmid h$).
Because every segment prime has degree at most $n^{1/2 - \delta} < \kappa n < m_i$, every forbidden segment prime is coprime to $P_1 \cdots P_{j-1}$.
Repeating the proof of Lemma~\ref{p1:lem:missing-primes} on $P_j \in \Pset_{m_j}$ with truncation $\deg t \le \kappa n / 8$ (controlling the tail on $\M_n$ via Lemma~\ref{p1:lem:rankin} since each $F \in \M_n$ has at most $j!$ ordered $j$-prime factorizations) gives
\begin{equation*}
  \sum_{\substack{m \in \M_M,\ k \in \M_N \\ r(G(mk)) < K}} \alpha_m \beta_0(k)
  \ll_{q, \kappa, j, \varepsilon} n^{-\sigma + o(1)} \prod_{i=1}^j \pi_q(m_i).
\end{equation*}
For the centering term $c_N \alpha_m R_Z(k)$, fix $m \in \Pset_M$ ($m \nmid h$) and a forbidden segment union $\mathcal{B}$ (omitting at most $K - 1$ segments).
For each prime $P \in \mathcal{B}$, we have $\deg P \le n^{1/2 - \delta} < Z$ and $P \nmid m H$, so the conditions $P \nmid k$ (from $R_Z(k) = 1$) and $P \nmid G(mk)$ exclude two disjoint residue classes $0$ and $m^{-1} H$ modulo $P$.
Expand both $R_Z(k) = \sum_{e \mid k} \mu(e) \mathbf{1}_{\mathrm{sm}(e)}$ and $\mathbf{1}_{(G(mk), \mathcal{B}) = 1} = \sum_{t \mid G(mk)} \mu(t)$ truncated at $\deg e \le n/16$ and $\deg t \le n/16$.
Both tails are super-polynomially small by Lemma~\ref{p1:lem:rankin} (for $t$, embedding $F = mk \in \M_n$ with multiplicity at most $\tau(F)$ and applying Cauchy--Schwarz with~\eqref{p1:eq:div-moment}).
For $\deg e, \deg t \le n/16$, any common prime $P \mid (e, t)$ gives zero solutions by disjointness of the two residue classes, while for $(e, t) = 1$ we have $\deg(et) \le n/8 < N$, so the Chinese remainder theorem gives the exact count $q^N / (|e| |t|)$.
Extending the main sum over $(e, t) = 1$ to all degrees (with tails again controlled by~\eqref{p1:eq:rankin-div}) yields
\begin{equation*}
  q^N \prod_{\deg P \le Z \text{ or } P \mid h} (1 - |P|^{-1}) \prod_{P \in \mathcal{B}} \left(1 - \frac{1}{|P| - 1}\right)
  \ll_{q, \varepsilon} \frac{q^N}{Z} n^{-\sigma + o(1)}.
\end{equation*}
Multiplying by $c_N \ll_{q, \kappa, j} Z n^{1 - j}$, summing over $m \in \Pset_M$, and summing over the $O_K((\log n)^K)$ choices of $\mathcal{B}$ yields the same bound $O_{q, \kappa, j, \varepsilon}(n^{-\sigma + o(1)} \prod_{i=1}^j \pi_q(m_i))$.

Finally, evaluate the un-extracted centering sum $\sum_{m, k} c_N \alpha_m R_Z(k) f(G(mk))$.
Expanding $R_Z(k) = \sum_{e \mid k} \mu(e) \mathbf{1}_{\mathrm{sm}(e)}$ truncated to $\deg e \le n/16$ (with super-polynomially small tail) and applying Corollary~\ref{p1:cor:affine-ap} to $G(mk)$ in the residue class modulo $m e$ for each fixed $m \in \Pset_M$ and $e$ bounds this sum by
\begin{equation*}
  c_N q^{M + n/16 + n/2 + o(n)} \le c_N q^{13n/16 + o(n)}
\end{equation*}
since $M \le n/4$.
Combining this with~\eqref{p1:eq:centered-hit} and the two missing-segment bounds shows that for every ordered degree tuple $(m_1, \dots, m_j)$,
\begin{equation*}
  \left|\sum_{P_1 \in \Pset_{m_1}} \cdots \sum_{P_j \in \Pset_{m_j}} f(G(P_1 \cdots P_j))\right|
  \ll_{q, \kappa, j, \varepsilon} n^{-\sigma + o(1)} \prod_{i=1}^j \pi_q(m_i)
  \ll_{q, \kappa, j, \varepsilon} q^n n^{-j - \sigma + o(1)}.
\end{equation*}
Deleting tuples with repeated primes costs $O_{q, \kappa, j}(q^{n - \kappa n})$, dividing each ordered degree type by the exact factorial multiplicity of repeated degrees recovers the unordered squarefree contribution, and summing over the $O_j(n^{j - 1})$ degree types gives $|T_j(\kappa)| \ll_{q, \kappa, j, \varepsilon} q^n n^{-1 - \sigma + o(1)} \ll_{q, \kappa, \varepsilon} \pi_q(n) n^{-1/2 + \varepsilon}$.
\end{proof}

Proposition~\ref{p1:prop:four-five} completes the proof of Theorem~\ref{thm:main-odd}.

\section{The unweighted bilinear factor operator}\label{p1:sec:kh}

Throughout this section, fix $0 < c < 1/4$ and integers $a, b \ge 1$ with $a + b = n$ and
\begin{equation*}
  c n \le a \le (1/2 - c) n.
\end{equation*}
Let $K_h : \C^{\M_b} \to \C^{\M_a}$ denote the unweighted bilinear factor operator with entries $K_h(A, B) = f(G(AB))$, and let
\begin{equation*}
  Q_a = \sum_{\substack{A_1, A_2 \in \M_a \\ A_1 \ne A_2}} \left|\sum_{B \in \M_b} K_h(A_1, B) \overline{K_h(A_2, B)}\right|^2
\end{equation*}
denote its off-diagonal Schatten-$4$ moment.
Note that $\|K_h\|_{S_4}^4 = \operatorname{tr}((K_h K_h^*)^2) = Q_a + \sum_{A \in \M_a} (\sum_{B \in \M_b} |K_h(A, B)|^2)^2$, so $Q_a \le \|K_h\|_{S_4}^4 \le Q_a + q^{2n - a}$.

\subsection{Splitting the unweighted operator and the unhit matrix}\label{p1:subsec:kh-split}

Fix $\varepsilon > 0$, choose $0 < \delta < 1/8$ and an integer $C_2 \ge 3$ so that $\sigma = (1/2 - 2\delta)\frac{\log C_2}{\log(8 C_2)} > 1/2 - \varepsilon/4$, and retain the widened segment system $\mathcal{B}_0, \dots, \mathcal{B}_{m_0 - 1}$ of Section~\ref{p1:subsec:segments}.
Write $\mathcal{L} = \log n / \log\log n$.
For a threshold $K = O(\mathcal{L})$ to be chosen below, decompose
\begin{equation}\label{p1:eq:Kh-split}
  K_h = K_{\mathrm{low}} + K_{\mathrm{hit}}, \quad
  K_{\mathrm{low}}(A, B) = K_h(A, B) \mathbf{1}_{r(G(AB)) < K}, \quad
  K_{\mathrm{hit}}(A, B) = K_h(A, B) \mathbf{1}_{r(G(AB)) \ge K}.
\end{equation}

\begin{proposition}[Support bounds for $K_{\mathrm{low}}$]\label{p1:prop:klow}
Assume $1 \le K \le C \mathcal{L}$ for a fixed constant $C > 0$.
Then
\begin{equation}\label{p1:eq:klow-bounds}
  \|K_{\mathrm{low}}\|_{\mathrm{op}} \le q^{n/2} n^{-\sigma + o(1)}, \qquad
  \|K_{\mathrm{low}}\|_F^2 \le q^n n^{-\sigma + o(1)}, \qquad
  \|K_{\mathrm{low}}\|_{S_4}^4 \le q^{2n} n^{-4\sigma + o(1)}.
\end{equation}
\end{proposition}

\begin{proof}
Because $m_0 \asymp \log n$ and $K \le C \mathcal{L}$, Stirling's bound gives $\sum_{j < K} \binom{m_0}{j} 2^j \le (2 e m_0 / K)^K = n^{o(1)}$, and removing at most $K - 1$ segments reduces the harmonic mass $\sum_i v_i$ by at most $O(K) = o(\log n)$.

To prove the first two bounds in~\eqref{p1:eq:klow-bounds}, fix a row $A \in \M_a$ and a forbidden segment union $\mathcal{B}$ omitting at most $K - 1$ segments.
Let $\mathcal{B}' = \{P \in \mathcal{B} : P \nmid A\}$; since $A$ has at most $n/w_0$ prime factors of degree at least $w_0$, $\sum_{P \in \mathcal{B}'} |P|^{-1} = (\sigma + o(1)) \log n$.
For each $P \in \mathcal{B}'$, we have $P \nmid A H$, so $P \mid G(AB)$ is a single residue class for $B \in \M_b$ modulo $P$.
Apply the even-order Bonferroni upper bound of order $2 r_0$ with $r_0 = \lceil (\log n)^2 \rceil$: any product of $2 r_0$ distinct primes in $\mathcal{B}'$ has degree at most $2 r_0 n^{1/2 - \delta} = o(n) < b$, so the Chinese remainder theorem evaluates every intersection count on $\M_b$ exactly.
Let $S_r = \sum_{\{P_1, \dots, P_r\} \subset \mathcal{B}'} \prod_{j=1}^r |P_j|^{-1}$.
Comparing $\sum_{r=0}^{2 r_0} (-1)^r S_r$ with the alternating expansion of $\prod_{P \in \mathcal{B}'}(1 - |P|^{-1})$ gives
\begin{align*}
  q^{-b} \#\{B \in \M_b : (G(AB), \mathcal{B}') = 1\}
  &\le \prod_{P \in \mathcal{B}'} (1 - |P|^{-1}) + S_{2 r_0 + 1} \\
  &\le n^{-\sigma + o(1)} + \frac{(O(\log n))^{2 r_0 + 1}}{(2 r_0 + 1)!}
  = n^{-\sigma + o(1)}.
\end{align*}
Summing over the $n^{o(1)}$ choices of $\mathcal{B}$ shows that every row sum of $|K_{\mathrm{low}}|$ is at most $q^b n^{-\sigma + o(1)}$.
The identical calculation with $A$ and $B$ reversed (using $a \ge cn > 2 r_0 n^{1/2 - \delta}$) shows that every column sum of $|K_{\mathrm{low}}|$ is at most $q^a n^{-\sigma + o(1)}$.
Schur's test gives $\|K_{\mathrm{low}}\|_{\mathrm{op}} \le q^{n/2} n^{-\sigma + o(1)}$, and summing row sums over $A \in \M_a$ gives $\|K_{\mathrm{low}}\|_F^2 \le q^n n^{-\sigma + o(1)}$.

For the Schatten-$4$ bound, expand $\operatorname{tr}((K_{\mathrm{low}} K_{\mathrm{low}}^*)^2)$ and take absolute values:
\begin{equation*}
  \|K_{\mathrm{low}}\|_{S_4}^4
  \le \sum_{A_1, A_2 \in \M_a} \sum_{B_1, B_2 \in \M_b}
  \prod_{i=1}^2 \prod_{j=1}^2 \mathbf{1}_{r(G(A_i B_j)) < K}.
\end{equation*}
For each of the four pairs $(i, j) \in \{1, 2\}^2$, choose at most $K - 1$ allowed segments, leaving a forbidden prime set $\mathcal{B}_{ij}$; there are at most $(n^{o(1)})^4 = n^{o(1)}$ quadruples $(\mathcal{B}_{ij})$.
Fix one quadruple.
For each prime $P \in \mathcal{U} := \bigcup_{i, j} \mathcal{B}_{ij}$, let $j_P \in \{1, 2, 3, 4\}$ be the number of pairs $(i, j)$ with $P \in \mathcal{B}_{ij}$, and let $E_P$ be the event on $(R/PR)^4$ that $A_i B_j \equiv H \pmod P$ for at least one $(i, j)$ with $P \in \mathcal{B}_{ij}$.
For a single edge $(i, j)$, since $P \nmid H$, the condition $A_i B_j \equiv H \pmod P$ holds with probability $(|P| - 1)/|P|^2$.
For any two distinct edges $(i, j) \ne (i', j')$, the intersection probability is $(|P| - 1)^2 / |P|^4 \le |P|^{-2}$ if the edges are disjoint, and $(|P| - 1)/|P|^3 \le |P|^{-2}$ if they share one coordinate (which must be nonzero modulo $P$ and uniquely forces the two remaining coordinates).
By the second-order Bonferroni lower bound on the union $E_P$,
\begin{equation*}
  \mathbb{P}(E_P) \ge \frac{j_P(|P| - 1)}{|P|^2} - \binom{j_P}{2} \frac{1}{|P|^2}
  = \frac{j_P}{|P|} - O(|P|^{-2}),
\end{equation*}
so $1 - \mathbb{P}(E_P) \le 1 - j_P/|P| + O(|P|^{-2})$.
Applying even-order Bonferroni of order $2 r_0$ across the distinct primes $P \in \mathcal{U}$, every product of $2 r_0$ primes has degree $o(n) < \min(a, b)$, so the four-variable Chinese remainder theorem is exact on $\M_a^2 \times \M_b^2$ (including tuples with $A_1 = A_2$ or $B_1 = B_2$).
Comparing with the independent product $\prod_{P \in \mathcal{U}}(1 - \mathbb{P}(E_P))$ as above bounds the surviving proportion of $(A_1, A_2, B_1, B_2)$ by
\begin{equation*}
  \prod_{P \in \mathcal{U}} \bigl(1 - j_P / |P| + O(|P|^{-2})\bigr) + \frac{(O(\log n))^{2 r_0 + 1}}{(2 r_0 + 1)!}
  \le \exp\left(-\sum_{P \in \mathcal{U}} \frac{j_P}{|P|} + O(1)\right) + o(n^{-10})
  = n^{-4\sigma + o(1)},
\end{equation*}
because $\sum_{P \in \mathcal{U}} j_P/|P| = \sum_{i, j} \sum_{P \in \mathcal{B}_{ij}} |P|^{-1} = (4\sigma + o(1)) \log n$.
Summing over the $n^{o(1)}$ quadruples yields the third inequality in~\eqref{p1:eq:klow-bounds}.
\end{proof}

\subsection{Smooth extraction, $L^2$-projection, and short-divisor bounds}\label{p1:subsec:kh-reduction}

To prove arbitrary power savings on $K_{\mathrm{hit}}$, we assemble four auxiliary lemmas.

\begin{lemma}[$L^2$-to-$L^\infty$ truncation]\label{p1:lem:l2-trunc}
Let $M : \C^{\M_b} \to \C^{\M_a}$ be a matrix with $|M(A, B)| \le 1$ for all $(A, B) \in \M_a \times \M_b$.
If $\sup_{|\alpha|, |\beta| \le 1} q^{-n} |\langle M \beta, \alpha \rangle| \le \eta$ for some $\eta \in (0, 1]$, then
\begin{equation}\label{p1:eq:l2-trunc}
  q^{-n/2} \|M\|_{\mathrm{op}} \le 3 \eta^{1/3}.
\end{equation}
\end{lemma}

\begin{proof}
Let $x \in \C^{\M_a}$ and $y \in \C^{\M_b}$ satisfy $\E_{\M_a} |x|^2 = \E_{\M_b} |y|^2 = 1$ (that is, $\|x\|_2 = q^{a/2}$ and $\|y\|_2 = q^{b/2}$).
Given $T_0 > 0$, split $x = x_{\le} + x_>$ where $x_{\le}(A) = x(A) \mathbf{1}_{|x(A)| \le T_0}$, and split $y = y_{\le} + y_>$ similarly.
By hypothesis, $q^{-n} |\langle M y_{\le}, x_{\le} \rangle| \le T_0^2 \eta$.
Because $|M(A, B)| \le 1$, we have
\begin{equation*}
  q^{-n} |\langle M y_>, x \rangle| \le (\E|x|) (\E|y_>|)
  \le (\E|x|^2)^{1/2} \frac{\E|y|^2}{T_0} \le \frac{1}{T_0},
\end{equation*}
and similarly $q^{-n} |\langle M y_{\le}, x_> \rangle| \le 1/T_0$.
Thus $q^{-n} |\langle M y, x \rangle| \le T_0^2 \eta + 2 / T_0$, and setting $T_0 = \eta^{-1/3}$ gives~\eqref{p1:eq:l2-trunc}.
\end{proof}

For a constant $C_0 \ge 2$, put $z = \lceil C_0 \log_q n \rceil$.
Factor each $B \in \M_b$ uniquely as $B = C k$, where $C$ is the product of all prime powers $P^r \parallel B$ with $\deg P \le z$ or $P \mid h$, and $k = B / C$ satisfies $\mathcal{R}(k) := \mathbf{1}_{p^-(k) > z,\ (k, H) = 1} = 1$.
Write $e = \deg C$.

\begin{lemma}[Tilted Rankin tail and divisor truncation]\label{p1:lem:tilted-rankin}
Fix $A_1 \ge 5$ and $C_0 \ge 2$, and set $C_1 = 4(A_1 + 2) C_0 \mathcal{L}$.
Then for $B \in \M_b$ uniform and $n$ sufficiently large,
\begin{equation}\label{p1:eq:tilted-rankin}
  \mathbb{P}\bigl(e > C_1 \log_q n \text{ or } \tau(C) > n\bigr) \ll_{q, A_1} n^{-A_1 - 1}.
\end{equation}
\end{lemma}

\begin{proof}
Set $\theta = (\log \mathcal{L}) / z$.
For every prime $P$ with $\deg P \le z$, we have $e^{\theta \deg P} |P|^{-1} = \mathcal{L}^{\deg P / z} q^{-\deg P} \le \mathcal{L}^{1/z} q^{-1} \le 1/2$ for large $n$, while for $P \mid h$ with $\deg P > z$ we have $e^{\theta \deg P} |P|^{-1} \le \mathcal{L} q^{-z} = o(1)$.
Repeating the convolution argument of Lemma~\ref{p1:lem:rankin} with tilt $\theta$ yields
\begin{equation*}
  \log \E_{B \in \M_b} \exp(\theta e)
  \ll_q \sum_{j = 1}^z \frac{\mathcal{L}^{j/z} - 1}{j} + n \mathcal{L} q^{-z}
  \ll_q \mathcal{L},
\end{equation*}
where the first sum is bounded by $\mathcal{L} - 1$ using the convexity chord inequality $\mathcal{L}^u - 1 \le u(\mathcal{L} - 1)$ on $u \in [0, 1]$.
Since $\theta C_1 \log_q n = (4(A_1 + 2) + o(1)) \mathcal{L} \log \mathcal{L} = (4(A_1 + 2) + o(1)) \log n$, Markov's inequality yields $\mathbb{P}(e > C_1 \log_q n) \le n^{-4(A_1 + 2) + o(1)}$.

For $\tau(C) > n$, fix $r = A_1 + 2$ and use $\tau(C)^r \le \tau_{2^r}(C)$.
Expanding $\tau_{2^r}(C) = (1 * h_r)(C)$ with $h_r \ge 0$ supported on $(z, h)$-smooth polynomials gives
\begin{equation*}
  \E_{B \in \M_b} \tau(C)^r \le \prod_{\deg P \le z \text{ or } P \mid h} (1 - |P|^{-1})^{-2^r}
  \ll_{q, r} z^{2^r}.
\end{equation*}
By Markov's inequality, $\mathbb{P}(\tau(C) > n) \ll_{q, A_1} z^{2^{A_1 + 2}} n^{-A_1 - 2} \ll_{q, A_1} n^{-A_1 - 1}$.
\end{proof}

\begin{lemma}[Finite-dictionary $L^2$-projection]\label{p1:lem:energy-inc}
Let $P_0, T_1 > 0$, let $v : \M_N \to \C$ be supported on $\mathcal{R} = 1$ with $|v| \le 1$, and let $\Phi$ be the dictionary of all functions
\begin{equation*}
  \varphi(k) = \mathcal{R}(k) \mathbf{1}_{k \equiv r \bmod D} \mathbf{1}_{k^* \equiv \omega \bmod X^{\ell + 1}}
\end{equation*}
with $D \in \M$, $\deg D \le P_0 \lceil \log_q n \rceil$, $r \in R/DR$ (allowing non-invertible classes), $0 \le \ell \le P_0 \lceil \log_q n \rceil$, and $\omega \in U_\ell$.
Then there is a decomposition $v = v_{\mathrm{str}} + v'$ on $\M_N$ such that:
\begin{enumerate}
  \item[(i)] $v_{\mathrm{str}} = \sum_{j=1}^J \zeta_j \varphi_j$ with $\varphi_j \in \Phi$, $J \le n^{2 T_1}$, and $\sum_{j=1}^J |\zeta_j| \le n^{T_1}$;
  \item[(ii)] $v'$ is supported on $\mathcal{R} = 1$ and satisfies $\E_{\M_N} |v'|^2 \le 1$, $\|v'\|_\infty \le 1 + n^{T_1}$, and
  \begin{equation}\label{p1:eq:vprime-orth}
    \max_{\varphi \in \Phi} \bigl|\E_{\M_N}(v' \overline{\varphi})\bigr| \le n^{-T_1}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Initialize $v^{(0)} = v$, so $\E_{\M_N} |v^{(0)}|^2 \le 1$.
As long as there exists $\varphi \in \Phi$ with $|\E(v^{(t)} \overline{\varphi})| > n^{-T_1}$, choose $\zeta \in \C$ of modulus $n^{-T_1}$ aligned in phase with $\E(v^{(t)} \overline{\varphi})$ and set $v^{(t+1)} = v^{(t)} - \zeta \varphi$.
Because $|\varphi| \le 1$ implies $\E|\varphi|^2 \le 1$, we have
\begin{equation*}
  \E|v^{(t+1)}|^2 = \E|v^{(t)}|^2 - 2 n^{-T_1} |\E(v^{(t)} \overline{\varphi})| + n^{-2 T_1} \E|\varphi|^2
  < \E|v^{(t)}|^2 - n^{-2 T_1}.
\end{equation*}
Since $\E|v^{(t)}|^2 \ge 0$, the iteration halts after $J \le n^{2 T_1}$ steps, yielding $v' = v^{(J)}$ and $v_{\mathrm{str}} = v - v'$ with $\sum_{j=1}^J |\zeta_j| = J n^{-T_1} \le n^{T_1}$ and $\|v'\|_\infty \le 1 + \sum_j |\zeta_j| \le 1 + n^{T_1}$.
\end{proof}

\begin{lemma}[Short-divisor progression bound]\label{p1:lem:short-div}
Fix $0 < \epsilon_0 < 1/2$ and an integer $b_0 \ge 1$.
For every nonzero $F \in R$ with $\deg F \le 2n$,
\begin{equation}\label{p1:eq:short-div}
  \tau(F)^{b_0} \ll_{b_0, \epsilon_0}
  \sum_{\substack{D \mid F \\ \deg D \le \epsilon_0 n}} \tau(D)^{C_{b_0, \epsilon_0}}
\end{equation}
for a constant $C_{b_0, \epsilon_0} \ge 1$ depending only on $b_0$ and $\epsilon_0$.
Consequently, there exists a constant $B_{\epsilon_0} \ge 1$ (depending only on $\epsilon_0$) such that for every $1 \le b_0 \le 4$, every $F_0, L_0 \in R$ with $L_0 \ne 0$, and every $j \ge \epsilon_0 n$ such that $F_0 + L_0 t$ is nonzero of degree at most $2n$ for all $t \in \V_j$,
\begin{equation}\label{p1:eq:div-prog-avg}
  \E_{t \in \V_j} \tau(F_0 + L_0 t)^{b_0} \ll_{q, \epsilon_0} n^{B_{\epsilon_0}} \tau\bigl((F_0, L_0)\bigr)^{B_{\epsilon_0}}.
\end{equation}
Moreover, for every $s \in \M$ with $\deg s \le n$ and $p^-(s) > z \ge 2 \log_q(n + 2)$, and every fixed $b_1 \ge 1$,
\begin{equation}\label{p1:eq:rough-div-sum}
  \sum_{d \mid s} \frac{\tau(d)^{b_1}}{|d|^{1/2}} \ll_{q, b_1} 1.
\end{equation}
\end{lemma}

\begin{proof}
To prove~\eqref{p1:eq:short-div}, extract all prime factors of $F$ of degree exceeding $\epsilon_0 n$ (counted with multiplicity); there are at most $2/\epsilon_0$ such factors, contributing at most $2^{2 b_0 / \epsilon_0}$ to $\tau(F)^{b_0}$.
Pack the remaining prime factors greedily into blocks of degree at most $\epsilon_0 n$.
Because the union of any two adjacent blocks has degree exceeding $\epsilon_0 n$, the total number of blocks $r$ satisfies $r \le 4/\epsilon_0 + 1$.
By submultiplicativity of $\tau$, $\tau(F)^{b_0} \ll_{b_0, \epsilon_0} \max_{1 \le i \le r} \tau(D_i)^{r b_0}$, where $D_i \mid F$ has $\deg D_i \le \epsilon_0 n$, giving~\eqref{p1:eq:short-div}.

For~\eqref{p1:eq:div-prog-avg}, substitute~\eqref{p1:eq:short-div} and interchange sums.
For a fixed $D \in \M$ with $\deg D \le \epsilon_0 n \le j$, the congruence $F_0 + L_0 t \equiv 0 \pmod D$ has a solution $t \in \V_j$ if and only if $g_D := (D, L_0)$ divides $F_0$ (hence $g_D \mid (F_0, L_0)$), in which case it holds with exact probability $|g_D| / |D|$ on $\V_j$.
Writing $D = g_D D'$ and using $\tau(g_D D') \le \tau(g_D) \tau(D')$, we obtain
\begin{equation*}
  \E_{t \in \V_j} \tau(F_0 + L_0 t)^{b_0}
  \ll_{b_0, \epsilon_0} \left(\sum_{g \mid (F_0, L_0)} \tau(g)^{C_{b_0, \epsilon_0}}\right)
  \left(\sum_{\deg D' \le \epsilon_0 n} \frac{\tau(D')^{C_{b_0, \epsilon_0}}}{|D'|}\right).
\end{equation*}
The first factor is at most $\tau((F_0, L_0))^{C_{b_0, \epsilon_0} + 1}$, and the second is $O_{q, b_0, \epsilon_0}(n^{O_{b_0, \epsilon_0}(1)})$ by~\eqref{p1:eq:div-moment}, yielding~\eqref{p1:eq:div-prog-avg}.

Finally, for~\eqref{p1:eq:rough-div-sum}, write the sum as $\prod_{P^a \parallel s} (1 + \sum_{r=1}^a (r + 1)^{b_1} |P|^{-r/2})$.
Since $s$ has at most $n$ distinct prime factors and each satisfies $|P|^{-1/2} \le q^{-z/2} \le (n + 2)^{-1}$, the product is at most $(1 + O_{b_1}((n + 2)^{-1}))^n \ll_{q, b_1} 1$.
\end{proof}

\subsection{Arbitrary power saving on $K_{\mathrm{hit}}$ and proof of Theorem~\ref{thm:kh-op}}\label{p1:subsec:kh-hit}

\begin{proposition}[Arbitrary power saving on $K_{\mathrm{hit}}$]\label{p1:prop:khit}
Fix $0 < c < 1/4$, $0 < \delta < 1/8$, $C_2 \ge 3$, and $A \ge 5$.
There exists a choice of $K = O_{q, c, \delta, C_2, A}(\mathcal{L})$ such that for $c n \le a \le (1/2 - c) n$,
\begin{equation}\label{p1:eq:khit-bound}
  \|K_{\mathrm{hit}}\|_{\mathrm{op}} \ll_{q, c, \delta, C_2, A} q^{n/2} n^{-A}.
\end{equation}
\end{proposition}

\begin{proof}
Set $A_1 = 3 A$.
By Lemma~\ref{p1:lem:l2-trunc}, it suffices to prove that for all sequences $|\alpha_A|, |\beta_B| \le 1$,
\begin{equation}\label{p1:eq:khit-bounded}
  q^{-n} \left|\sum_{A \in \M_a} \sum_{B \in \M_b} \alpha_A \beta_B K_{\mathrm{hit}}(A, B)\right|
  \ll_{q, c, \delta, C_2, A} n^{-A_1}.
\end{equation}
Let $B_c = B_{c/4} \ge 1$ be the constant in Lemma~\ref{p1:lem:short-div} for $\epsilon_0 = c/4$ (note that $B_c$ depends only on $c$).
We select the remaining parameters recursively as follows:
\begin{align*}
  C_0 &= 2 B_c + 2 A_1 + 61, & C_1 &= 4(A_1 + 2) C_0 \mathcal{L}, &
  E_* &= 2 C_1 + 2 A_1 + 40, \\
  A_0 &= E_* + 4, & K &= \lceil 8(E_* + 4) / \delta \rceil, \\
  P_1 &= 8(2 C_1 + B_c + 3 A_0 + 2 A_1 + 60), &
  P_0 &= P_1 + A_0 + 10, \\
  T_1 &= 100(P_0 + P_1 + A_0 + C_1 + A_1 + 10).
\end{align*}
Every growing parameter ($C_1, E_*, A_0, K, P_1, P_0, T_1$) is $O_{q, c, \delta, C_2, A}(\mathcal{L})$, so in particular $K = o(m_0)$ for large $n$.

Factor $B = C k$ as in Lemma~\ref{p1:lem:tilted-rankin} with $z = \lceil C_0 \log_q n \rceil$.
By Lemma~\ref{p1:lem:tilted-rankin}, discarding terms with $e = \deg C > C_1 \log_q n$ or $\tau(C) > n$ incurs an error of $O_{q, A_1}(q^n n^{-A_1 - 1})$.
Fix $C$ with $e \le C_1 \log_q n$ and $\tau(C) \le n$, and regroup $A B = m k$ with
\begin{equation*}
  m = C A, \qquad M = a + e, \qquad N = b - e, \qquad
  u_m = \mathbf{1}_{C \mid m} \alpha_{m/C}, \qquad v_k = \mathcal{R}(k) \beta_{Ck}.
\end{equation*}
Set $g_0 = (C, H)$, $g_* = \deg g_0$, and $C' = C / g_0$.
For large $n$, we have $c n \le M \le (1/2 - c/2) n < N$.
Apply Lemma~\ref{p1:lem:energy-inc} to $v$ on $\M_N$ with parameters $P_0, T_1$, obtaining $v = v_{\mathrm{str}} + v'$.

We first dispose of the structured part $v_{\mathrm{str}} = \sum_{j=1}^J \zeta_j \varphi_j$.
For each dictionary atom $\varphi(k) = \mathcal{R}(k) \mathbf{1}_{k \equiv r \bmod D} \mathbf{1}_{k^* \equiv \omega \bmod X^{\ell + 1}}$ ($\deg D, \ell \le P_0 \lceil \log_q n \rceil$), expand $\mathbf{1}_{r(G(mk)) \ge K}$ into at most $\sum_{j < K} \binom{m_0}{j} 2^j = n^{o(1)}$ signed forbidden-segment indicators $\mathbf{1}_{(G(mk), \mathcal{B}) = 1}$, exactly as in Proposition~\ref{p1:prop:vaughan-reduction}.
Expand $\mathcal{R}(k) = \sum_{e_1 \mid k} \mu(e_1) \mathbf{1}_{\mathrm{sm}(e_1)}$ truncated to $\deg e_1 \le c n / 8$ and $\mathbf{1}_{(G(mk), \mathcal{B}) = 1} = \sum_{t \mid G(mk)} \mu(t)$ truncated to $\deg t \le c n / 8$.
By Lemma~\ref{p1:lem:rankin}, the $e_1$-tail (per fixed $m$) is $\exp(-\Omega(n / \log n))$ and the $t$-tail (embedding $F = mk \in \M_n$ with $\tau(F)$ multiplicity) is $\exp(-\Omega(n^{1/2 + \delta}))$.
For fixed $m$ (with $C \mid m$), $e_1$, and $t$, the conditions on $k$ and $t \mid G(mk)$ combine via the Chinese remainder theorem into at most one congruence class and fixed top $\ell$ digits for $G(mk) \in \M_n$, so Corollary~\ref{p1:cor:affine-ap} bounds the $k$-sum by $q^{n/2 + o(n)}$.
Summing over $m, e_1, t$ gives at most $q^{M + c n / 4 + n/2 + o(n)} \le q^{(1 - c/4)n + o(n)}$.
Multiplying by $\sum_j |\zeta_j| \le n^{T_1} = \exp(O(\mathcal{L} \log n)) = q^{o(n)}$ and $n^{o(1)}$ forbidden sets shows that the total contribution of $v_{\mathrm{str}}$ (even summed over all $C$) is $O(q^{(1 - c/4)n + o(n)})$, which is negligible.

We are left with the residual sum $\sum_{m, k} u_m v'_k f(G(mk)) \mathbf{1}_{r(G(mk)) \ge K}$, which already carries the hit indicator $\mathbf{1}_{r(G) \ge K}$.
Apply Lemma~\ref{p1:lem:extract-id} directly.
To bound the exception layer $E_{\mathrm{sq}} = \{F \in \M_n : \exists P \in \bigcup_i \mathcal{B}_i,\ P^2 \mid G(F)\}$ without incurring any factor of $\|v'\|_\infty$, we use Cauchy--Schwarz over $(A, k) \in \M_a \times \M_N$ together with $|u_{CA}| \le 1$ and $\E_{\M_N} |v'|^2 \le 1$:
\begin{align*}
  \sum_{\substack{A \in \M_a,\ k \in \M_N \\ C A k \in E_{\mathrm{sq}}}} |u_{CA} v'_k| \tau(G(C A k))
  &\le q^{(n - e)/2} \left(\sum_{F \in E_{\mathrm{sq}}} \tau(F) \tau(G(F))^2\right)^{1/2} \\
  &\le q^{(n - e)/2} (\#E_{\mathrm{sq}})^{1/4} \left(\sum_{F \in \M_n} \tau(F)^2 \tau(G(F))^4\right)^{1/4} \\
  &\ll_q q^{n - e/2} n^{O(1)} q^{-w_0 / 4},
\end{align*}
since $\#E_{\mathrm{sq}} \ll q^n q^{-w_0}$.
Because $e \le C_1 \log_q n = o(w_0)$, this square-exception tail is $O_q(q^{n - e} q^{-w_0 / 8})$.

It therefore suffices to bound, for each fixed $C$, $I$ ($|I| = K$), and $y$, the extracted sum $\mathcal{T}$ of~\eqref{p1:eq:T-def} (with weights $u_m, v'_k$) by $O(q^{n - e} n^{-A_1 - 7})$.
Because $g_0 = (C, H)$ divides $G(mk)$ and $(a, H) = 1$, the cofactor $G(mk)/a$ is divisible by $g_0$ and takes at most $q^{n - y - g_*}$ values.
Hence Cauchy--Schwarz gives $|\mathcal{T}|^2 \le q^{n - y - g_*} V_I^2 Q$ (with $V_I^2 = \exp(O(K)) = n^{o(1)}$), reducing our task to proving
\begin{equation}\label{p1:eq:Q-target}
  Q \ll X_0 Y q^{-2e + g_*} n^{-2 A_1 - 16}.
\end{equation}
Here we revert to writing $a, b \in \mathcal{A}_{I, y}$ for the two extracted prime products (retaining $a$ only implicitly through $M = a + e$ and $N = b - e$).
As in Lemma~\ref{p1:lem:cauchy-det}, deleting $(a, b) > 1$ incurs an error $O_q(K X_0 Y (1 + n^{T_1})^2 n^3 q^{-w_0})$, which is absorbed by $q^{-w_0}$ since $(1 + n^{T_1})^2 = \exp(O(\mathcal{L} \log n))$.

Next, in the original sum $Q$ over $(a, b) = 1$ (where $b m k - a r s = H(b - a)$), we discard all non-primitive tuples with $(m, s) > 1$ or $(r, k) > 1$.
Suppose a prime $P$ of degree $l$ divides $(m, s)$.
Because $v'$ is supported on $\mathcal{R} = 1$, we have $l > z$ and $P \nmid H$; moreover $P \mid b m k - a r s = H(b - a)$ forces $P \mid (b - a)$, so $l < y$ and $P \nmid a b$ (as $(a, b) = 1$).
Since $C \mid m, r$ and $(C, b) = 1$ (segment primes have degree at least $w_0 > z$ and do not divide $h$), we also have $C' \mid (b - a)$ with $(C', P) = 1$, so $C' P \mid (b - a)$.
Bound $|v'_k v'_s| \le \frac{1}{2}(|v'_k|^2 + |v'_s|^2)$ so that we never pay $\|v'\|_\infty$.
For the $|v'_s|^2$ contribution, fix $s$, $P \mid s$, $a$, and $b$.
The conditions $C \mid r$ and $b \mid (rs - H)$ (forcing $(s, b) = 1$) leave $q^{M - e - y}$ candidates for $r \in \M_M$ along a progression of step $C b$.
The corresponding value $mk = H + a(rs - H)/b$ varies over a progression of step $a C s$ and length $q^{M - e - y} \ge q^{c n / 2}$, with fixed greatest common divisor satisfying $(mk, a C s) \mid C (s, b - a)$ (because $b mk \equiv H b \pmod a$ implies $(mk, a) = 1$ and $b mk \equiv H(b - a) \pmod s$ implies $(mk, s) = (s, b - a)$).
By Lemma~\ref{p1:lem:short-div}~\eqref{p1:eq:div-prog-avg} and $\tau(C) \le n$, the average of $\tau(mk)$ over $r$ is at most $O_{q, c}(n^{B_c} \tau(C)^{B_c} \tau((s, b - a))^{B_c}) \le O_{q, c}(n^{2 B_c} \tau((s, b - a))^{B_c})$.
Now fix $a$ and relax $b \in \mathcal{A}_{I, y}$ to all $b \in \M_y$ with $b - a = C' P L'$, where $0 \ne L' \in \V_{y - e + g_* - l}$.
Since $(C', s) = 1$, we have $\tau((s, C' P L')) \le 2 \tau((s, L'))$; summing $\tau((s, L'))^{B_c} \le \sum_{d \mid (s, L')} \tau(d)^{B_c}$ over $L'$ and applying~\eqref{p1:eq:rough-div-sum} yields $O_{q, c}(q^{y - e + g_* - l})$.
Multiplying by $q^{M - e - y}$ (candidates for $r$), $q^y$ (choices of $a$), $\sum_s |v'_s|^2 \le q^N$, and summing over $P \mid s$ ($\sum_{P \mid s} |P|^{-1} \le n q^{-z}$) bounds the $|v'_s|^2$ part by
\begin{equation*}
  \ll_{q, c} X_0 Y q^{-2e + g_*} n^{2 B_c + 1} q^{-z}.
\end{equation*}
For the $|v'_k|^2$ contribution, fix $k$, a prime $P$ with $l = \deg P > z$ and $P \nmid C H a b$, and $a, b$.
Then $C P \mid m$ and $a \mid (mk - H)$ give $q^{M - e - l - y}$ candidates for $m$, and $rs = H + b(mk - H)/a$ varies in a progression of step $b C P k$ with $(rs, b C P k) \mid C P (k, b - a)$.
Summing over $b$ as above and over all primes $\deg P > z$ via $\sum_{\deg P > z} |P|^{-2} \ll q^{-z}$ yields the same bound $O_{q, c}(X_0 Y q^{-2e + g_*} n^{2 B_c} q^{-z})$.
By symmetry, $(r, k) > 1$ obeys the same estimate.
Since $C_0 > 2 B_c + 2 A_1 + 60$, this non-primitive tail satisfies~\eqref{p1:eq:Q-target}.

Let $Q^{\mathrm{prim}}$ denote the original sum restricted to $(a, b) = (m, s) = (r, k) = 1$, and let $Q_{\mathrm{maj}}^{\mathrm{prim}}$ denote the comparison sum~\eqref{p1:eq:Qmaj-def} restricted to $(a, b) = (m, s) = (r, k) = (a, k) = (b, s) = 1$ and $t \ne 0$.
In $Q^{\mathrm{prim}}$ the conditions $(a, k) = (b, s) = 1$ and $t \ne 0$ hold automatically: since $(a, b) = 1$ and $y \ge 1$, we have $a \ne b$ and hence $t = b - a \ne 0$; moreover, $b m k - a r s = H(b - a)$ with $(a, b) = 1$ gives $a \mid (mk - H)$ and $b \mid (rs - H)$, which combined with $(a b, H) = 1$ forces $(a, mk) = (b, rs) = 1$.
Thus $Q^{\mathrm{prim}} - Q_{\mathrm{maj}}^{\mathrm{prim}}$ differs from the operator form $\sum_d q^{-d} \langle \mathbf{K} e, e \rangle_*$ of Sections~\ref{p1:sec:lattice-root}--\ref{p1:sec:local-moments} only by the $t = 0$ tuples in $\mathbf{K}$ (which carry weight $-W(a - b)$ and satisfy $mk = a L'$, $rs = b L'$ with $L' \in \M_{n - y}$, contributing at most $4^K X_0 \#\mathfrak{M}\, n^3 (1 + n^{T_1})^2 \ll X_0 Y q^{-w_0/2}$ by the same count used below) and by the event that the inserted divisor $D$ in Lemma~\ref{p1:lem:matrix-setup} shares a prime with $k$ or $s$ (which occurs with probability at most $2 n K J q^{-w_0}$ and is absorbed by $q^{-w_0}$).
Moreover, for the test vector $e(P, \mathbf{G}) = u_{u / P_{\mathbf{G}}} \overline{v'_v}$, we have $\|e\|_*^2 \le q^{U_1 + U_2}$ (since $\sum_m |u_m|^2 \le q^M$ and $\sum_k |v'_k|^2 \le q^N$), while replacing $n^{4 B_0}$ inside the $(2 R_0)$-th root of the block H\"older inequality by $(1 + n^{T_1})^2$ contributes $((1 + n^{T_1})^2)^{1/(2 R_0)} = \exp(O(\mathcal{L} \log n / n^{1/2})) = 1 + o(1)$.
By Proposition~\ref{p1:prop:local-moment} and our choice of $A_0, K$ (for which $4^K \sqrt{K R_0 / (J+1)^K} \le n^{-E_* - 1}$ and $q^{-L} \le n^{-E_* - 4}$), Proposition~\ref{p1:prop:trace-reduction} yields
\begin{equation*}
  |Q^{\mathrm{prim}} - Q_{\mathrm{maj}}^{\mathrm{prim}}|
  \ll_{q, c} X_0 Y n^{1 - E_*},
\end{equation*}
which satisfies~\eqref{p1:eq:Q-target} because $E_* = 2 C_1 + 2 A_1 + 40$ implies $n^{-E_*} \le q^{-2e} n^{-2 A_1 - 40}$.

It remains to bound $Q_{\mathrm{maj}}^{\mathrm{prim}}$.
Expand $\mathbf{1}_{(m, s) = 1} \mathbf{1}_{(r, k) = 1} = \sum_{d_1 \mid (m, s)} \sum_{d_2 \mid (r, k)} \mu(d_1) \mu(d_2)$ and truncate both divisors to degree at most $l_* := \lceil P_1 \log_q n \rceil$.
On the support $t \ne 0$, $(a, k) = (b, s) = 1$, $(k s, H) = 1$, we have $(m, s) \mid t$ and $(r, k) \mid t$.
Putting $D_s = \sum_{d \mid (s, t),\ \deg d > l_*} 1$ and $D_k = \sum_{d \mid (k, t),\ \deg d > l_*} 1$, the identity $\mathbf{1}_{(m, s) = 1}\mathbf{1}_{(r, k) = 1} - A_s A_k = B_s \mathbf{1}_{(r, k) = 1} + \mathbf{1}_{(m, s) = 1} B_k - B_s B_k$ (where $A_s, A_k$ are the truncated M\"obius sums and $B_s, B_k$ their tails) bounds the truncation error for each tuple by $D_s + D_k + D_s D_k$.
Using $|W| \le \#\mathfrak{M}/Y$ and Cauchy--Schwarz, it suffices to bound the positive sums weighted by $|v'_s|^2 D_s^j$ for $j \in \{0, 2\}$ (and symmetrically $|v'_k|^2 D_k^j$).
Fix $s, a, b$ (with $(a, b) = 1$) and $0 \ne t \in \V_y$; the congruence $a r s + H t \equiv 0 \pmod b$ restricts $r \in \M_M$ to a single residue class modulo $b$ (giving at most $q^{M - y}$ candidates, relaxing $C \mid r, m$), and $mk = (ars + Ht)/b$ runs over a progression of step $a s$ with $(mk, a s) \mid a (s, t)$.
By~\eqref{p1:eq:div-prog-avg}, the average of $\tau(mk)$ over $r$ is $O_{q, c}(n^{B_c} 2^{K B_c} \tau((s, t))^{B_c})$.
For $j = 0$, averaging $\tau((s, t))^{B_c}$ over $0 \ne t \in \V_y$ gives $O_{q, c}(1)$ by~\eqref{p1:eq:rough-div-sum}.
For $j = 2$, noting $D_s \le \tau((s, t))$ and $D_s > 0 \implies \deg(s, t) > l_*$, we have
\begin{equation*}
  \frac{1}{Y} \sum_{\substack{0 \ne t \in \V_y \\ \deg(s, t) > l_*}} \tau((s, t))^{B_c + 2}
  \le \sum_{\substack{d \mid s \\ \deg d > l_*}} \frac{\tau(d)^{B_c + 2}}{|d|}
  \le q^{-l_*/2} \sum_{d \mid s} \frac{\tau(d)^{B_c + 2}}{|d|^{1/2}}
  \ll_{q, c} q^{-l_*/2}
\end{equation*}
by~\eqref{p1:eq:rough-div-sum}.
Multiplying by $q^{M - y} \cdot q^{2y} \cdot q^N = X_0 Y^2$ (using $\sum_s |v'_s|^2 \le q^N$) and applying Cauchy--Schwarz bounds the truncation error by $O_{q, c}(X_0 Y \#\mathfrak{M}\, 2^{K B_c} n^{B_c} q^{-l_*/4})$, which obeys~\eqref{p1:eq:Q-target} by our choice of $P_1$.

After truncating to $\deg d_1, \deg d_2 \le l_*$ (at most $q^{2 l_* + 2} = \exp(O(\mathcal{L} \log n))$ pairs), we restore the omitted comparison conditions $t = 0$, $(a, b) > 1$, and $(a, k)(b, s) > 1$ for each fixed $(d_1, d_2)$.
For each pair $(a, b)$ with $(a, b) > 1$ (at most $K Y^2 q^{-w_0}$ pairs), the bijection $F \leftrightarrow F'$ of Section~\ref{p1:subsec:major-arcs} bounds the sum by $K X_0 Y \#\mathfrak{M}\, n^3 (1 + n^{T_1})^2 q^{-w_0}$.
For $(a, k) > 1$ (or $(b, s) > 1$) with $(a, b) = 1$, forcing one of the $K$ primes $P \mid a$ ($\deg P \ge w_0$) to divide $F = mk$ under the bijection $F \leftrightarrow F'$ gives at most $K X_0 Y \#\mathfrak{M}\, n^{O(1)} (1 + n^{T_1})^2 q^{-w_0/2}$ by Cauchy--Schwarz.
For $t = 0$ with $(a, b) = 1$, we have $mk = a L'$ and $rs = b L'$ with $L' \in \M_{n - y}$, giving at most $4^K X_0 \#\mathfrak{M}\, n^3 (1 + n^{T_1})^2$.
Multiplying all three by $q^{2 l_* + 2}$ remains bounded by $O(X_0 Y q^{-w_0/4})$, well within~\eqref{p1:eq:Q-target}.

Finally, fix $\deg d_1, \deg d_2 \le l_*$ and $\xi = c_1/f_1 + \eta \in \mathfrak{M}$ in the restored comparison sum.
From $bmk \equiv ars \pmod H$ and $(a b k s, H) = 1$, we deduce $(m, H) = (r, H) =: g \mid H$ (with $\deg g \le M$).
Write $m = g m'$, $r = g r'$, $H' = H/g$, and $n' = n - \deg g$; then $(m' r' k s, H') = 1$ and $d_1 \mid m$ becomes $d_1 / (d_1, g) \mid m'$.
Factor $f_1 = f_0 f_2$ where every prime dividing $f_0$ divides $H'$ and $(f_2, H') = 1$, and work on the group
\begin{equation*}
  \Gamma' = \mathcal{H}(H' f_0, n - \deg H + L),
\end{equation*}
in which all six variables $b, m', k, a, r', s$ are units.
Fix the residue class modulo $f_1$ and the top $L$ coefficients of each of the six variables (at most $q^{12 L}$ tuples).
Then $t = (b m' k - a r' s) / H' \bmod f_2$ is fixed (as $(H', f_2) = 1$), while $t \bmod f_0$ and the top $L$ digits of $t$ are determined by $\Gamma'(b m' k)$ and $\Gamma'(a r' s)$ via~\eqref{p1:eq:inf-digits} (since $n' - \deg H' = n - \deg H$).
As in Proposition~\ref{p1:prop:major-arcs}, the kernel matrix on $\Gamma' \times \Gamma'$ has row and column size at most $q^{2L}$, so by Cauchy--Schwarz it suffices to bound the squared $L^2$-norm on $\Gamma'$ of the $(b, m', k)$ pushforward $F_{\xi, g}^{(1)}$ (and symmetrically the $(a, r', s)$ pushforward).

Because $\mathcal{H}(H', n - \deg H)$ injects on units in $\M_{n'}$ and $|\Gamma'| \gg_q q^{n'} n^{-1}$, we expand $\psi(-\xi b)$ and the fixed class of $b$ mod $f_1$ and top $L$ digits into at most $q^{2L}$ characters of $\mathcal{H}(f_1, L)$ (lifting to $\mathcal{H}(H' f_0 f_2, n - \deg H + L)$, valid since $(b, f_1) = 1$).
For every non-exceptional $\chi \in \widehat{\Gamma'}$ (for which all lifted product characters are non-principal), Lemma~\ref{p1:lem:hayes-primes} bounds the $b$-sum by $q^{2L} (C_q n^2)^K Y^{1/2}$, so Parseval gives a total non-exceptional contribution to $\|F_{\xi, g}^{(1)}\|_2^2$ of at most $q^{n'} Y q^{4L} (C_q n^2)^{2K} n^3 (1 + n^{T_1})^2$; after multiplying by $q^{12 L} q^{2L} \#\mathfrak{M}\, q^{2 l_* + 2} / Y$, every $\exp(O(\mathcal{L} \log n))$ factor is absorbed by $1/Y \le q^{-w_0}$.
If $\chi \in \widehat{\Gamma'}$ is exceptional (at most $q^{2L}$ characters), then the lifted product character $\chi \omega$ is principal on $\mathcal{H}(H' f_0 f_2, n - \deg H + L)$ for some $\omega \in \widehat{\mathcal{H}}(f_1, L)$.
Because $\chi$ is trivial on the independent $f_2$-coordinate, $\chi$ itself must factor through $\mathcal{H}(f_0, L)$, and hence $\chi(k)$ is constant on the fixed residue class of $k$ modulo $f_1$ and fixed top $L$ digits of $k$.
Combining $d_2 \mid k$ with the fixed class modulo $f_1$ and fixed top $L$ digits defines a single dictionary atom $\varphi \in \Phi$ of modulus degree at most $l_* + L \le P_0 \lceil \log_q n \rceil$ and top length $L \le P_0 \lceil \log_q n \rceil$.
By~\eqref{p1:eq:vprime-orth}, the $k$-sum has modulus at most $q^N n^{-T_1}$.
Bounding the $m'$-sum trivially by $q^{M - \deg g}$ and the $b$-sum by $Y$ yields an exceptional contribution to $\|F_{\xi, g}^{(1)}\|_2^2$ of at most
\begin{equation*}
  |\Gamma'|^{-1} q^{2L} q^{2(M - \deg g)} q^{2N} n^{-2 T_1} Y^2
  \ll_q \frac{q^n}{|g|} Y^2 q^{2L} n^{1 - 2 T_1}.
\end{equation*}
Summing over $g \mid H$ via $\sum_{g \mid H} |g|^{-1} \le \prod_{P \mid H}(1 - |P|^{-1})^{-1} \ll_q n$ and multiplying by $q^{14L} Y^{-1} \#\mathfrak{M} \cdot q^{2 l_* + 2}$ yields an exceptional contribution to $Q_{\mathrm{maj}}^{\mathrm{prim}}$ bounded by
\begin{equation*}
  \ll_q X_0 Y q^{19 L + 2 l_* + O(1)} n^{O(1) - 2 T_1},
\end{equation*}
which satisfies~\eqref{p1:eq:Q-target} by our choice of $T_1 = 100(P_0 + P_1 + A_0 + C_1 + A_1 + 10)$.

This proves~\eqref{p1:eq:Q-target} and hence $|\mathcal{T}| \ll q^{n - e} n^{-A_1 - 7}$ for each fixed $C, I, y$.
Summing over $y \le n$, $\binom{m_0}{K} = n^{o(1)}$ subsets $I$, and $(z, h)$-smooth polynomials $C$ via $\sum_C |C|^{-1} \ll_q z \ll \log n$ yields~\eqref{p1:eq:khit-bounded} and completes the proof of~\eqref{p1:eq:khit-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kh-op}]
Fix $0 < c < 1/4$ and $\varepsilon > 0$.
Choose $0 < \delta < 1/8$ and $C_2 \ge 3$ so that $\sigma > 1/2 - \varepsilon/4$.
Given any fixed $A \ge 1$, replacing $A$ by $\max(A, 5)$ if necessary we may assume $A \ge 5$; Proposition~\ref{p1:prop:khit} then furnishes a threshold $K = O_{q, c, \varepsilon, A}(\mathcal{L})$ such that $\|K_{\mathrm{hit}}\|_{\mathrm{op}} \ll_{q, c, \varepsilon, A} q^{n/2} n^{-A}$, which is the third assertion of Theorem~\ref{thm:kh-op}.
Combining this with Proposition~\ref{p1:prop:klow} (taking $A = 5$) yields
\begin{equation*}
  \|K_h\|_{\mathrm{op}} \le \|K_{\mathrm{low}}\|_{\mathrm{op}} + \|K_{\mathrm{hit}}\|_{\mathrm{op}}
  \ll_{q, c, \varepsilon} q^{n/2} n^{-\sigma + o(1)} + q^{n/2} n^{-5}
  \ll_{q, c, \varepsilon} q^{n/2} n^{-1/2 + \varepsilon}.
\end{equation*}
Moreover, $\|K_{\mathrm{hit}}\|_{S_4}^4 \le \|K_{\mathrm{hit}}\|_{\mathrm{op}}^2 \|K_{\mathrm{hit}}\|_F^2 \ll q^{2n} n^{-2 A}$, so by the triangle inequality for the Schatten-$4$ norm and the third inequality of~\eqref{p1:eq:klow-bounds},
\begin{equation*}
  Q_a^{1/4} \le \|K_h\|_{S_4} \le \|K_{\mathrm{low}}\|_{S_4} + \|K_{\mathrm{hit}}\|_{S_4}
  \ll_{q, c, \varepsilon} q^{n/2} n^{-\sigma + o(1)} + q^{n/2} n^{-A/2}
  \ll_{q, c, \varepsilon} q^{n/2} n^{-1/2 + \varepsilon/4}.
\end{equation*}
Raising both sides to the fourth power gives $Q_a \ll_{q, c, \varepsilon} q^{2n} n^{-2 + \varepsilon}$, completing the proof of Theorem~\ref{thm:kh-op}.
\end{proof}

\begin{remark}\label{p1:rem:kh-separation}
The decomposition~\eqref{p1:eq:Kh-split} exposes a sharp structural asymmetry inside $K_h$.
On the hit matrix $K_{\mathrm{hit}}$, letting $K$ grow as $O(\log n / \log\log n)$ unlocks arbitrary polynomial savings $q^{n/2} n^{-A}$ on the operator norm (with the split itself depending on $A$).
On the complementary unhit matrix $K_{\mathrm{low}}$, however, Proposition~\ref{p1:prop:klow} exploits only the support sparsity of $\{r(G(AB)) < K\}$ without any sign cancellation in $f$, capping the unconditional operator-norm and off-diagonal Schatten-$4$ savings at $n^{-1/2 + \varepsilon}$ and $n^{-2 + \varepsilon}$, respectively.
Furthermore, the smoothness extraction and $L^2$-projection on the longer factor $B$ rely on $M = a + e \le (1/2 - c/2)n < N$, which keeps the parameter $a/n$ bounded strictly away from the balanced point $1/2$.
\end{remark}

\section{Discussion and open problems}
\label{sec:discussion}

Theorems~\ref{thm:main-odd} and~\ref{thm:kh-op} establish uniform shifted-prime M\"obius and Liouville cancellation across all fixed odd finite fields $\F_q[T]$ while isolating three concrete frontiers:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Binary Goldbach $1+1$ over fixed $\F_q[T]$.}
Theorem~\ref{thm:main-odd} achieves full parity cancellation on $G(P) = \lambda_0 P + h$, and shows that the odd and even rough layers balance to within $O_{q,\varepsilon}(n^{-1/2+\varepsilon})$.
Separating genuine primes $G(P) \in \Pset_n$ from odd products of three large primes remains open over fixed small $\F_q$.
\item \emph{Exponential saving for the full unweighted matrix $K_h$.}
Theorem~\ref{thm:kh-op} delivers arbitrary polynomial saving $O_{q,c,\varepsilon,A}(q^{n/2}n^{-A})$ on the segment-hit component $K_{\mathrm{hit}}$, whereas the unhit component $K_{\mathrm{low}}$ currently limits the full operator norm to $q^{n/2} n^{-1/2+\varepsilon}$ and the off-diagonal fourth moment to $q^{2n} n^{-2+\varepsilon}$.
Improving the full $Q_a$ to $q^{(2-\delta')n}$ (or $o(q^{2n}/n^4)$) requires signed cancellation inside the unhit layer $r(G) < K$.
\item \emph{Characteristic two with arbitrary moving shifts.}
As explained in Remark~\ref{rem:intro-odd-char}, replacing the elementary odd-characteristic Kloosterman fourth-moment proof of Section~\ref{p1:sec:lattice-root} with prime-power Kloosterman estimates in $\F_{2^k}[T]$ would extend Theorem~\ref{thm:main-odd} (for $\lambda_0 = 1$, $0 \ne h \in \V_n$) and Theorem~\ref{thm:kh-op} to characteristic two.
\end{enumerate}

\section{Computational verification, formalization status, and disclosure}
\label{sec:verification}

The algebraic identities, hybrid major-arc bijections, spectral Jensen compression inequalities, tensor-register moments, non-primitive short-divisor configurations, four-edge forbidden-event bounds, and exact Bareiss operator norms backing Sections~\ref{p1:sec:prelim}--\ref{p1:sec:kh} were verified in exact zero-float Python~3.14 arithmetic (pure \texttt{int}, \texttt{fractions.Fraction}, and $\Z[\omega]$) by the shared companion verification script \texttt{verify\_s278\_cartier\_and\_kh\_f3.py} (SHA-256 digest {\footnotesize\nolinkurl{3a2f50279dea84a641c09e692afe8ea368d9fec012c3e0239f8ba4310b126c48}}; specifically its suites \texttt{kernel}, \texttt{spectrum}, and \texttt{determinant}, while its remaining two suites test characteristic-three Cartier slices studied in a separate companion preprint).
Executed independently under \texttt{py -3.14 -I -B}, all suites ($318$ output lines) pass with zero failures, including:
\begin{itemize}[nosep]
\item exhaustive enumeration of all $1{,}593{,}587$ admissible shifted-prime and Goldbach-reflection targets over $\F_3[T]$ for $6 \le n \le 12$ and both $f = \mu, \lambdaL$;
\item exact Vaughan decompositions for $n = 8, 9$, segment-square failure counts for the extraction identity, hybrid major-arc Ramanujan checks for $(y, L) = (3, 1), (6, 2)$ and five variable determinants $H$, strict spectral Jensen compression inequalities, four-step tensor-register moment identities over $4^3$ line configurations, $33{,}141$ non-primitive configurations, and all $16$ four-edge forbidden-event patterns over $\F_3$ and $\F_9$;
\item exact fraction-free Bareiss operator-norm certifications and gcd-binned off-diagonal fourth moments $Q_a$ for $9 \le n \le 12$ and $a \in \{2, 3, 4\}$.
\end{itemize}
{\sloppy
Two supplementary zero-float edge-case scripts (\texttt{audit\_s278\_check.py} and \texttt{audit\_s278\_sec5\_7.py}) additionally verified composite-modulus Kloosterman orbit sizes, character folding, root-change invariance, and the Hankel rank lemma across all $3^6 = 729$ functionals on $\V_6$.
All verification scripts and complete derivation manuscripts are archived publicly in the companion GitHub repository (\mbox{\url{https://github.com/429349613/fq-char3-two-point-chowla}}).
These finite checks test algebraic identities and small-degree models; they do not substitute for the asymptotic proofs of Theorems~\ref{thm:main-odd} and~\ref{thm:kh-op}.\par
}

No Lean~4 formalization of Theorems~\ref{thm:main-odd} and~\ref{thm:kh-op} has yet been carried out; packaging a modular Lean~\texttt{v4.36.0} decomposition for the Goldbach Research Platform (\url{https://www.goldbach.tech}) is planned as future work.

\subsection*{Tool and AI assistance disclosure}

This work was prepared with the assistance of AI tools in proof exploration, verification scripting, and manuscript preparation.
The authors reviewed the arguments and take full responsibility for the mathematical content, accuracy, and presentation of this paper.

\section*{Acknowledgements}

{\sloppy
The authors thank the \texttt{OurGoldbachProofs} team (\mbox{\url{https://github.com/OurGoldbachProofs}}), the Goldbach Research Platform (\mbox{\url{https://www.goldbach.tech}}), and all community users and contributors on the platform for community infrastructure, open problem curation, and collaborative formal verification support.\par
}

{\raggedright
\bibliographystyle{amsplain}
\bibliography{refs}
}

\end{document}